\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in,top=1.02in,bottom=1.08in,headheight=15pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{xcolor,microtype,fancyhdr}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{
 pdftitle={The Steinitz Constant of the Real Cube Has Order √d},
 pdfauthor={Qian Peng and Peiwei Wu},bookmarksnumbered=true}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.06em:\kern.06em#1}}

\newcommand{\tr}{\mathrm{tr}}
\newcommand{\diag}{\mathrm{diag}}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\cE}{\mathcal E}
\newcommand{\cC}{\mathcal C}
\newcommand{\one}{\mathbf 1}
\newcommand{\norminf}[1]{\lVert #1\rVert_\infty}
\newcommand{\Sd}{S(\ell_\infty^d)}
\newcommand{\eqn}[1]{\eqref{eq:#1}}
\title{The Steinitz Constant of the Real Cube Has Order $\sqrt d$}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 24, 2026; expanded December 25, 2026}
\begin{document}
\maketitle
\begin{abstract}
Every finite zero-sum family in $[-1,1]^d$ can be ordered with
all partial sums in $[-C\sqrt d,C\sqrt d]^d$ for an absolute $C$,
matching B\'ar\'any's lower bound in order. For arbitrary total $v$,
we choose distinct times in $(0,1)$ so the sum by $t$ stays within
$C\sqrt d$ of $tv$ in maximum norm for all $t\in[0,1]$. A potential
on nested subspaces controls all subdivisions in one finite game.

For $n$ vectors, one cyclic order gives error $O(\min\{s,\sqrt{s\log(ed/s)}\})$
from $(k/n)v$ on every interval of $k$ terms, where $0<k<n$
and $s=\min\{k,n-k,d\}$. This is sharp even for arbitrary
$k$-subsets. One zero-sum family witnesses sharpness for all
$k$ if $n\le e^{cd}$, and any fixed lower constant forces $n\le e^{C d}$
for such a family. The subadditivity test length for integer boxes
is $d^{d/2}e^{O(d)}$.
\end{abstract}

\section{The tracking theorem}\label{sec:intro}
Permute the steps of a closed polygonal path starting at the origin,
each step in the unit cube. How small a cube about the origin can
contain the resulting path? For a path with distinct endpoints,
we choose the times of the steps to track the straight segment
between them.

\begin{theorem}\label{thm:main}
There is an absolute constant $C$ such that for every integer $d\ge1$
and every finite family $v_1,\ldots,v_n\in[-1,1]^d$ there are distinct
$t_1,\ldots,t_n\in(0,1)$ satisfying
\begin{equation}\label{eq:tracking}
 \sup_{0\le t\le 1}
 \left\|\sum_{j=1}^n(\mathbf{1}_{t_j\le t}-t)v_j\right\|_\infty
 \le C\sqrt d .
\end{equation}
\end{theorem}

Repeated vectors keep their indices. All coordinates may be real.
For a normed space $X$, the Steinitz constant $S(X)$ is the supremum,
over finite zero-sum families in its closed unit ball, of
$\min_\pi\max_{0\le k\le n}\|\sum_{j=1}^k v_{\pi(j)}\|_X$,
where $\pi$ runs through the permutations.

\begin{corollary}\label{cor:sharp}
There are absolute constants $c,C>0$ such that
$c\sqrt d\le \Sd\le C\sqrt d$. For $n>0$ and arbitrary totals,
there is an order in which every prefix of length $k$ differs from
$k/n$ times the total by at most $2C\sqrt d$ in maximum norm.
\end{corollary}

\begin{proof}
For zero total, sort the times in Theorem~\ref{thm:main}. For $n>0$
and mean $\bar v$, use this conclusion on $(v_j-\bar v)/2$.
Conversely, midpoint marks $(j-1/2)/n$ in a centered order
add at most $\norminf{\bar v}/2$ to its error, since the count
by $t$ differs from $nt$ by at most $1/2$.

For the lower bound we use B\'ar\'any's deleted-row Hadamard
construction~\cite[\S3]{Bar}. To cover every $d\ge1$, take the
largest power $m$ of two at most $d+1$.
The Sylvester matrices start at $(1)$ and pass from $H$ to
$\left(\begin{smallmatrix}H&H\\H&-H\end{smallmatrix}\right)$.
Inductively their first row is constant one and $H^\top H=HH^\top=mI$
at order $m$. Delete the first row. The columns now sum to zero,
and their Gram matrix is $mI-\one\one^\top$. Thus the sum over
\emph{every} set of $m/2$ columns has squared Euclidean norm $m^2/4$.
Its maximum norm is at least $m/(2\sqrt{m-1})$. Padding with zero
rows to dimension $d$ preserves this bound, and $m>(d+1)/2$.
In particular the lower bound is at least $\sqrt{d+1}/(2\sqrt2)$.
\end{proof}

\subsection{Scope and earlier work}
Steinitz proved finiteness in each dimension in his work on
rearrangements of series~\cite{St}. Grinberg and Sevast'yanov
\cite{GS} proved $S(X)\le d$ for every $d$-dimensional normed space.
The norm matters even in dimension two, as illustrated by
Banaszczyk's work on the planar constant~\cite{B87}. The connection
between arranging vectors and scheduling is surveyed in~\cite{Sev}.

For the cube $B_\infty^d=[-1,1]^d$, B\'ar\'any~\cite[\S3]{Bar}
posed the conjecture $S(B_\infty^d)=O(\sqrt d)$ and gave the
Hadamard example above. Ambrus and Heck~\cite[p.~3]{AH} also
record this expectation for the maximum norm immediately after
their Euclidean Conjecture~5. Our earlier bound~\cite{PW} was
$C\sqrt d\,\log^{3/2}(ed)$. Its treatment of multiplicities required
scheduling selected types of vectors before expanding them into the
original steps. Here we assign times to the original steps throughout.

Ambrus, B\'ar\'any and Grinberg~\cite{ABG} proved that for any
prescribed cardinality a zero-sum family in the cube has a subset
of that size with sum of maximum norm $O(\sqrt d)$. Their path
through such subsets permits deletions. As they point out in
Remark~4, an ordering requires an \emph{increasing} chain.
In Section~\ref{sec:intervals} one order controls all cyclic
intervals. One example gives matching lower bounds for all
subsets at exponentially many prescribed sizes.
Section~\ref{sec:box} treats subsums in the unit cube and
subadditivity on integer boxes. In both problems the number of
terms needed is $d^{d/2}e^{O(d)}$.

Bansal and Nikolov~\cite[\S1.4, Problem~3]{BN} ask for tight bounds
in both the dimension and the length for reordering and for signed
prefixes, in the cube and in Euclidean space.
Theorem~\ref{thm:intervals} answers the free-order cube part of
that question. The new ingredient for long lists is the uniform
upper bound of Theorem~\ref{thm:main}. For short intervals we
combine it with Spencer's discrepancy bound~\cite{Sp}.

In the prescribed-order problem one chooses signs $\epsilon_i$ to
control all sums $\sum_{i\le k}\epsilon_i v_i$ in the given order.
For any fixed $\eta>0$ and sufficiently large $d$, Altschuler and
Tikhomirov~\cite[Corollary~1.3]{AT} obtain maximum norm
$O_\eta(\sqrt d)$ for every fixed cube sequence of length at most
$\exp(c_\eta d/\log^{2+\eta}(ed))$. Hmadi~\cite[Corollary~3.6]{Hm}
extends the range to $\exp(cd/\log^2(ed))$ with absolute constants.
For a zero-sum family apply a successful signing to an order
minimizing the largest prefix norm. The signing-to-ordering
argument~\cite{Ch,BN} in Section~\ref{sec:split} gives the same
bound for reordering in this range. Our construction moves columns
between intervals and gives no reverse transfer to prescribed-order
signing. The Euclidean bounds of~\cite[Theorems~1.1 and~1.2]{Euclid}
use Euclidean unit inputs. Scaling a cube vector to meet that
hypothesis may cost a factor $\sqrt d$.

Several related ways of balancing vectors help locate the obstacle.
Banaszczyk's Gaussian measure theorem~\cite{B98} concerns a signed
endpoint for Euclidean inputs. His signed-series work~\cite{B12}
gives Euclidean prefix bounds of order $\sqrt d+\sqrt{\log(n+1)}$.
Nikolov~\cite{Nik} obtained constant one in the vector coloring
relaxation of the Koml\'os problem, in which unit vectors serve as
colors. We will use a stationary walk adapted to the output coordinates,
with a three-copy coupling from the online balancing method
of~\cite{Aden,AT}. We also adapt Banaszczyk's subdivision argument
for series in nuclear spaces~\cite{B90} to moving targets.
We prove the specialized estimates below, assuming standard
finite-dimensional linear algebra, probability and analysis,
including local Sobolev approximation in Section~\ref{sec:transport}.

\subsection{Why one game suffices}\label{sec:overview}
Consider a cut between two consecutive time intervals. Rounding the
columns at that cut changes all later sums if one keeps the new
error as part of the initial condition. Instead we first assign
columns to pieces \emph{centered} on the cuts. At one cut we split
only its piece. At the next cut both halves of the earlier piece
are present, so its rounding error disappears. This permits different
local tests at different cuts.

A second difficulty is the cost of combining the tests. For example,
a bound $C\sqrt{s_i}$ on the errors of independent groups of ranks
$s_i$ would still allow $\sum_i C\sqrt{s_i}$ to be much larger than
$\sqrt d$, even if $\sum_i s_i=d$. We test against a random signed
coordinate and track its conditional law. For nested spaces $K\subset H$
the local bound, in units of $1/\sqrt d$, involves the rank lost,
a difference of two values of a subspace potential, and the cost of
changing the conditional law. These quantities can be added along
a filtration. The first two depend only on the spaces and the law at entry.
Linear controls on later columns pay for the component in $K$.

One can see the role of the game already with two successive
quotients $H/K$ and $K/L$. A rounding on the first need only
supply a good representative modulo $K$. The difference between
the actual error and that representative lies in $K$. At the
intermediate stage, minimizing over a ball of corrections in $K$
subtracts its radius times the dual norm of the conditional test
there. This pays for the difference. The second rounding is then
tested with its original coefficient. Repeating this argument
requires a common choice of tests and an order in which their
conditional laws form a martingale.

\begin{itemize}
\item Sections~\ref{sec:games}--\ref{sec:short} establish the finite
game principle and the representative estimates. The analytic point
is that the curvature needed for coordinate bounds can be included
in the same minimization that estimates the drop of potential.
\item Sections~\ref{sec:profiles}--\ref{sec:periods} give the
assignment and coefficient constructions. Section~\ref{sec:prior}
uses them to track one reference law. This auxiliary estimate still
loses a factor exponential in an iterated logarithm.
\item Sections~\ref{sec:bands}--\ref{sec:small} isolate the small
total rank where that loss is affordable. A large band is ordered
locally. A small band passes its entire list to the next subdivision.
\item Sections~\ref{sec:joint}--\ref{sec:finish} expand all the
subdivisions in one payoff. A child enters with coefficient one.
The comparison at the boundaries uses a separate order of revealing
the time, without multiplying the estimates inside the child.
\end{itemize}

\noindent
All families and all games are finite. We write $|\,\cdot\,|_2$ for
Euclidean length, $\|\cdot\|_{p\to r}$ for an operator norm, and
$\preceq$ for the order of quadratic forms. A law is a probability
vector. All logarithms are natural unless a base is indicated.
Write $L_q=\lceil\log_2(2q)\rceil$ for $q\ge1$, and $\log^*q$ for
the number of successive binary logarithms required to reach a value
at most two. Constants $c,C$ may change from line to line. The very
large fixed powers in the construction are used only to separate
scales. No limiting assumption on the length accompanies them.

\clearpage
\tableofcontents

\section{Finite games and interpolation}\label{sec:games}
A control will be a vector-valued function specified at finitely many
nodes. The controller can use the answers to earlier rounding problems.
The useful rounding tests in turn depend on the law of the final test
against the controller. We first give a finite way to handle this
dependence.

\subsection{Separation and a choice of tests}\label{sec:separation}
Let $\Omega$ be a nonempty finite set of full reply histories with a terminal
test attached to each. The controller has a variable in a compact
convex set at each preceding history. We assume that their product
$B$ is nonempty. A complete choice $x\in B$ is a strategy. For fixed
$\omega\in\Omega$ the payoff $p_\omega(x)$ is affine and continuous.
For a probability vector $\rho$ on $\Omega$ put
$F(\rho)=\min_{x\in B}\sum_\omega\rho_\omega p_\omega(x)$.
This is continuous by compactness, and concave. For every nonempty
$D\subseteq\Omega$,
\begin{equation}\label{eq:separation}
 \min_{x\in B}\max_{\omega\in D}p_\omega(x)
      =\max_{\operatorname{supp}\rho\subseteq D}F(\rho).
\end{equation}
Indeed, for any number strictly below the left side, the closed lower
orthant with that vertex in every coordinate is disjoint from the
compact convex set of arrays of payoffs on $D$. A closest pair exists.
The difference from the orthant to the array strictly separates the
sets by differentiating squared distance along segments. Its entries
are nonnegative by downward closure. Normalizing their sum to one
gives the required law. The other inequality follows by averaging.

\begin{lemma}[Consistent tests]\label{lem:game}
Assume $\Omega$ and $B$ are nonempty. For each $\rho$ let
$D(\rho)$ be a nonempty subset of $\Omega$
chosen independently of $x$. Set
$K_\omega=\overline{\{\rho:\omega\in D(\rho)\}}$ in the simplex.
Suppose $F(\rho)\le R$ whenever
\begin{equation}\label{eq:consistent}
 \rho_\omega>0\quad\Longrightarrow\quad\rho\in K_\omega .
\end{equation}
For each $\delta>0$ there are $\rho$ and a strategy with
$p_\omega(x)\le R+\delta$ for every $\omega\in D(\rho)$.
\end{lemma}
\begin{proof}
The issue is that optimizing over the selected face can give a
discontinuous response to a change of law. We penalize distance to
admissibility before optimizing over the whole simplex.
Let $d_\omega$ be distance to $K_\omega$, taken to be one if it is
empty. For $n\ge1$ consider the map that sends $\rho$ to the maximizer
$\sigma$ of
\[
 F(\sigma)-n\sum_\omega\sigma_\omega d_\omega(\rho)
                  -n^{-1}\sum_\omega\sigma_\omega^2.
\]
It is continuous by compactness and strict concavity in $\sigma$.
At a fixed point $\rho_n$, comparison with a point mass in
$D(\rho_n)$ shows $\sum_\omega(\rho_n)_\omega d_\omega(\rho_n)=O(1/n)$.
Hence each limit point satisfies \eqn{consistent}. Comparison with
an arbitrary law supported on $D(\rho_n)$ gives
$F(\sigma)\le F(\rho_n)+1/n$ on that face. Use \eqn{separation}
and a convergent subsequence.

For completeness, the simplex fixed point follows by repeated
barycentric subdivision. Label each vertex $x$ by an index with
$x_j>f_j(x)$ for the continuous map $f$ unless already fixed.
Every face uses only its own vertex labels. In any such triangulation
the number of fully labeled top-dimensional simplices is odd.
Induct on dimension starting with a point. Count incidences of
facets carrying every label except the last, once for each
top-dimensional simplex containing them. Interior facets count
twice and the boundary count is odd by induction on the face
opposite the last vertex. A top simplex contributes one for a
full labeling, two for the case of one repeated label and the
last missing, and zero otherwise. In a barycentric subdivision
the vertices of each small simplex are the means of nested faces
(obtained by coning the subdivided boundary to the center).
In dimension $p>0$ their pairwise distances are at most $p/(p+1)$
times the old diameter by splitting the larger mean into the
smaller face and the extra vertices. Thus diameters tend to zero.
A convergent subsequence of fully labeled simplices gives
$x_j\ge f_j(x)$ for every $j$, hence equality.
\end{proof}

In our applications a prescription is a family of laws at specified
histories and nodes. It determines the reply tests, hence $D(\rho)$.
The conditions on a permissible reply will omit the actions.
We will separately show how to realize permissible replies against
any strategy. This distinction is needed in \eqn{separation}.

\subsection{Dyadic nodes and conditional laws}\label{sec:hats}
Use the circle $\R/\mathbb Z$, represented by $[0,1)$, for
interpolation. The actual marks lie strictly between zero and one.
For $h=2^{-j}$, $j\ge0$, the operator $I_h$ linearly interpolates
values on $0,h,\ldots,1-h$ periodically. Thus a point at fraction
$\theta$ of a cell selects the left or right node with probabilities
$1-\theta,\theta$. These are the hat weights. For $h=1$ select zero,
and set $I_0$ equal to the identity.
For any two such spacings,
\begin{equation}\label{eq:hats}
 I_h I_{h'}=I_{\max(h,h')}.
\end{equation}
A coarser interpolant is already affine on every finer cell, and
sampling a finer interpolant at coarser nodes preserves its values
there. This proves both orders of composition.

Given any terminal time $\tau$, set $J_0=\tau$ and draw nodes
$J_h$ successively from the finest positive spacing used to the
coarsest, with these transition weights, independently of the
other data conditional on $\tau$. Use just one draw at equal
spacings. By \eqn{hats}, given any finer point the coarser point
has the two bracketing nodes as its possible values, with a single
choice at a mesh point. All descendants lie within circular distance
$h$ of $J_h$. In particular a mark-free closed neighborhood at this
scale controls the change from that node to any descendant even
though the neighborhoods at consecutive scales need not be nested.

Suppose that the terminal test vector is the mean of a random
probability vector $\mu$ on $\{\pm e_j:1\le j\le d\}$, where $e_j$
are the coordinate unit vectors. This includes a random point mass.
Write $m(\mu)=\sum_z\mu(z)z$. At a given stage take
$\nu=\E[\mu\mid\text{preceding replies},J_h]$.
Along a list of stages with increasing histories and nonincreasing
spacings these laws form a martingale, even if we remember all
earlier samples in that list.
Indeed the older coarser nodes are generated from the present one
without further use of the original data. For stopping times on a
finite list this remains true by partitioning according to the value
of the stopping time and conditioning the same terminal law.

Let a control take values in a Euclidean ball of radius $P$ at each
node, contributing $A c(\tau)$ to the tested vector for a fixed
linear map $A$. Its minimum expected contribution is
\begin{equation}\label{eq:node}
 -P\,\E\,|A^\top m(\nu)|_2 .
\end{equation}
Indeed replace the evaluation by evaluation at $J_h$ in expectation,
then minimize separately at every history and node by Cauchy--Schwarz.
An enclosing interpolation replaces $h$ here by the maximum in
\eqn{hats}. The controller chooses all nodal values without observing
the samples.

If an interval has length at most $h/6$, the node nearest either
endpoint or its midpoint has weight at least $1/3$ throughout the
interval, since the distance is at most $h/2+h/6$. Break ties by a
fixed rule. At spacing one the weight is one. Conditional on the
original data and samples through a finer point of this interval,
a nonnegative quantity evaluated with a specified such node is
therefore bounded by three times its conditional expectation with
the sampled node. This comparison will be made separately on each
nonnegative term.

\section{A potential for nested subspaces}\label{sec:price}
The columns introduced later carry coefficients as well as the
$d$ coordinates we ultimately test. We first define a price in the
output space, then extend it to all the coefficients. Its drop on
a quotient estimates how much of a conditional mean can be tested
there. A bound on the second-order error of the price will let us
change the law between steps.

\subsection{Restricted inverses and the diagonal minimization}
For positive definite $B$ and a subspace $H$ with orthonormal
basis matrix $U$ set
\[
 P(H,B)=U(U^\top B U)^{-1}U^\top,\qquad P(0,B)=0.
\]
It decreases when $H$ shrinks or $B$ increases. It is convex in
$B$ in the positive semidefinite order since the quadratic form
on $x$ is $\max_{h\in H}(2x^\top h-h^\top B h)$.

Keep $d$ fixed. For a law $\nu$ on the signed coordinate vectors
write $m(\nu)$ for its mean, $p_j=\nu(+e_j)+\nu(-e_j)$ and put
\[
 u_j=2+d p_j,\quad g(x)=1+\log x,\quad
 a(x)=x/(1+(\log x)/4)^2,\quad w(x)=x^{5/4}.
\]
In calculations with independent variables $u_j$ allow
$u_j\ge1$. For a subspace $H\subseteq\mathbb R^d$ and a positive
semidefinite matrix $\Lambda$ put
\begin{equation}\label{eq:price}
 \begin{split}
  G_\Lambda(H,u)&=\dim H+
   \min_{t\ge0}\{\textstyle\sum_j t_j+
                       \mathrm{tr}(W P(H,B))\},\\
       W&=\mathrm{diag}(w(u_j)),\qquad
       B=\mathrm{diag}(a(u_j)+t_j)+d\Lambda .
 \end{split}
\end{equation}
The minimum exists by compactness on every bounded cost range. We also write
$\nu$ in place of $u$ in $G$. For $K\subseteq H$, abbreviate
$\Delta_\Lambda(H,K;\nu)=G_\Lambda(H,\nu)-G_\Lambda(K,\nu)$.
At a law, $\sum u_j=3d$, and
\begin{equation}\label{eq:pricemax}
 0\le\dim H-\dim K\le \Delta_\Lambda(H,K;\nu)
                     \le G_\Lambda(H,\nu)\le C d.
\end{equation}
Indeed $P$ decreases on smaller spaces. Use $t=0$ and
$w(x)/a(x)\le C x$ for the upper bound. Every minimizer satisfies
$\sum t_j\le C d$. Increasing $\Lambda$ by a positive form
vanishing on $K$ can only decrease $\Delta_\Lambda(H,K;\nu)$.
This last assertion uses the price at the \emph{same} law at the
two ends.

Let $\phi(1)=\phi'(1)=0$ and
$\phi''(x)=1/(x g(x)^2)$ for $x\ge1$. Denote by
$D_\phi(x,y)=\phi(y)-\phi(x)-\phi'(x)(y-x)$ the tangent
remainder. Use
\[
 \mathcal E(\nu,\mu)=\sum_{j,\pm}
   D_\phi(2+d\nu(\pm e_j),\,2+d\mu(\pm e_j)).
\]
It is nonnegative, convex in $\mu$, and at most $C d$ since
$0\le\phi'\le1$. The unsigned sum $\sum_j D_\phi(u_j,u'_j)$
for $u'$ from $\mu$ is at most $2\mathcal E(\nu,\mu)$.
In fact at every point of the line segment the unsigned second
derivative coefficient is at most either signed one, and
$(b+c)^2\le2b^2+2c^2$.

\subsection{Two-sided control by the tangent remainder}\label{sec:tangent}
\begin{lemma}[Variation of the price]\label{lem:variation}
The function $G=G_\Lambda(H,\cdot)$ is continuously differentiable
on $u_j>1$ and, uniformly in the subspace and matrix,
\begin{equation}\label{eq:tangent}
 \begin{split}
 |\partial_j G|&\le C/g(u_j)^2,\\
 |G(v)-G(u)-\nabla G(u)\cdot(v-u)|
                &\le C\sum_j D_\phi(u_j,v_j) \qquad(u,v\ge2).
 \end{split}
\end{equation}
The remainder estimate also holds down to $v_j=1$. In particular
$\Delta_\Lambda(H,K;\mu)\le C(\Delta_\Lambda(H,K;\nu)+\cE(\nu,\mu))$.
The reverse comparison uses the same forward remainder, namely
$\Delta_\Lambda(H,K;\nu)\le C(\Delta_\Lambda(H,K;\mu)+\cE(\nu,\mu))$.
This direction will allow $K$ to be chosen at the end of a
stopped interval.
\end{lemma}
\begin{proof}
For a minimizer let $P=P(H,B)$. Differentiating the inverse
on the subspace gives $P'=-P B'P$. The one-sided first-order
conditions in $t$ give $(P W P)_{jj}\le1$. The compression of
$B$ to $H$ is the same for all minimizers. Indeed if it varied
along a segment between two, the second derivative
$2\mathrm{tr}(W P B' P B' P)$ would be positive there by
$W>0$ and invertibility on $H$. Hence $P$ is unique. Local
uniform compactness and comparison at either minimizer give
continuous differentiability with
\[
 \partial_j G=w'(u_j)P_{jj}-a'(u_j)(P W P)_{jj}.
\]
More explicitly, bound the difference of minima by taking
each of the two minimizers as competitor at the opposite
point. Each limiting gradient is the same by uniqueness of
$P$. Use $P_{jj}\le1/a(u_j)$ and the first-order bound for
the derivative estimate.

Along a line in $(u,t)$, the second derivative before minimizing
is
\[
 \mathrm{tr}(W''P)-\mathrm{tr}(W P B''P)
      -2\mathrm{tr}(W'P B'P)+2\mathrm{tr}(W P B'P B'P).
\]
Primes here include the velocities along the line.
The first two terms are nonnegative by $w''\ge0$, $a''\le0$
on $[1,\infty)$. The absolute value of the trace in the
third term is at most $\sqrt{XY}$ where
\[
 X=\mathrm{tr}((W')^2 W^{-1}P),\qquad
 Y=\mathrm{tr}(W P B'P B'P).
\]
Use Hilbert--Schmidt Cauchy--Schwarz on
$W^{-1/2} W'P^{1/2}$ and $W^{1/2}P B'P^{1/2}$.
Thus the derivative is at least $-X/2$, with
$X\le C\sum_j\phi''(u_j)\dot u_j^2$, since
$w'(x)^2/(w(x)a(x))\le C\phi''(x)$. Adding $C\sum_j\phi(u_j)$
therefore gives joint convexity. Minimizing over $t\ge0$
preserves convexity by interpolation. This gives the lower
remainder in \eqn{tangent}.

For the upper estimate, at any point hold an optimal $t$ fixed.
The inequality $P\preceq\mathrm{diag}(1/a)$ gives
\[
 Y\le\sum_j (PWP)_{jj}\frac{(a'(u_j)\dot u_j)^2}{a(u_j)} .
\]
It follows that the second derivative is at most
$C\sum_j\phi''(u_j)\dot u_j^2$ by
\[
 w''/a+|a''|+(a')^2/a\le C\phi'' .
\]
These scalar estimates follow by differentiating, using
$g(x)/4\le1+(\log x)/4\le g(x)$ and boundedness of
$x^{-3/4}g(x)^4$ on $[1,\infty)$. To pass to the minimum
one can use a local argument. Near each point the same bound
with twice the constant holds for all the minimizers from a
sufficiently small neighborhood, since $(P W P)_{jj}\le2$
there by continuity and local compactness. On that neighborhood
subtract $2C\sum_j\phi(u_j)$ and take the infimum of these
concave functions. This agrees there with the modified minimum,
so it is locally concave, hence concave on each line segment
by subdivision. This proves \eqn{tangent}.

We will also need the following consequence, for any two laws.
\begin{equation}\label{eq:lawchange}
 \Delta_\Lambda(H,K;\mu)
       \le C\{\Delta_\Lambda(H,K;\nu)+\mathcal E(\nu,\mu)\}.
\end{equation}
Set $F=G_\Lambda(H)-G_\Lambda(K)\ge0$ and $h=v-u$ for the
unsigned variables $u,v\ge2$. Write $D=\sum_jD_\phi(u_j,v_j)$.
Keep just the coordinates with $|h_j|\le u_j/4$ in $h_0$,
setting the others to zero. Both $u-h_0$ and $u+2h_0$ lie in
the domain $[1,\infty)^d$. On these short segments $\phi''$
is comparable to its initial value, so the remainders of $F$
are $O(D)$. Nonnegativity at the two points gives
\[
 -\tfrac12 F(u)-CD\le\nabla F(u)\cdot h_0\le F(u)+CD .
\]
On every discarded coordinate, integrate over the first length
$u_j/8$ in the direction of $h_j$ to get
$D_\phi(u_j,v_j)\ge c|h_j|/g(u_j)^2$. The gradient bound thus
permits replacing $h_0$ by $h$ at cost $O(D)$. Expanding at $u$
gives both comparisons at once,
\[
 \tfrac12 F(u)-CD\le F(v)\le 2F(u)+CD.
\]
Here $D\le 2\cE(\nu,\mu)$, with the arguments in this order
on both sides.
\end{proof}

\subsection{Additional linear coordinates}\label{sec:output}
Let $F$ be a finite-dimensional real vector space, $V:F\to\R^d$
linear and $\Lambda$ a positive semidefinite quadratic form.
Suppose $\|x\|_*=\max(\|Vx\|_\infty,\|x\|_\Lambda)$ is a norm,
where $\|x\|_\Lambda=(x^\top\Lambda x)^{1/2}$. On any $H\subseteq F$
use
\begin{equation}\label{eq:extended}
 \begin{aligned}
 \Gamma(H,u)&=\min_{t\ge0}
 \left\{\sum_j t_j+\tr(WVP(H,B)V^\top)\right\},\\
 B&=V^\top\diag(a(u_j)+t_j)V+d\Lambda,\qquad
 G(H,u)=\dim H+\Gamma(H,u).
 \end{aligned}
\end{equation}
We fix any Euclidean structure on $F$ for matrices.
The norm assumption makes $B$ positive definite. Write
$\Delta(H,K;\nu)=G(H,\nu)-G(K,\nu)$ for $K\subseteq H$.
A representative of a class in $H/K$ is any of its lifts in $H$.
The quotient norm is the minimum of $\|\cdot\|_*$ over these lifts.

On $VH$ use the quadratic form whose value at $w$ is
$\min\{\|x\|_\Lambda^2:x\in H,\ Vx=w\}$. It is quadratic since
the minimization on $\ker V\cap H$ is positive definite and has
linear stationarity equations. The variational formula for $P$
shows that $VP(H,B)V^\top$ is the restricted inverse on $VH$
with this effective form in place of $\Lambda$ in \eqn{price}.
Consequently \eqn{tangent} holds for $\Gamma$ and $G$ in \eqn{extended}
and $0\le\Gamma(H,\nu)\le Cd$ regardless of $\dim F$.
Monotonicity on nested spaces follows directly from the variational
formula before minimization. Thus the proof of \eqn{lawchange} and its reverse
applies to a difference of two nested prices, with or without the
rank terms. It only uses nonnegativity for $u\ge1$ and \eqn{tangent}.

More generally, suppose a linear map from a new space to $H$ preserves
the output, and the seminorm of a vector in the new space is at least
that of its image. For each $t$, maximizing the variational expression
for an output functional gives at most its old value. Taking the trace
with $W$ and minimizing shows that the new $\Gamma$ is no larger.
If the last space maps onto $K$ with equality of seminorms, its
$\Gamma$ is unchanged. This will permit comparisons across changes
of coefficient space.

\subsection{Summation under conditioning}\label{sec:mart}
Let $\nu_i$ be a martingale of laws on the signed coordinates
on a finite tree. Take the data of \eqn{extended}. Let $H_i$ decrease, with a fixed first
space $H$ and final space $K$. The choice of $H_{i+1}$ is
known at step $i$ and $\Lambda$ is fixed. Then
\begin{equation}\label{eq:filtration}
 \mathbb E\sum_i\big[
   \Delta(H_i,H_{i+1};\nu_i)
                 +\mathcal E(\nu_i,\nu_{i+1})\big]
 \le C\big[\Delta(H,K;\nu_*)+
                \mathbb E\mathcal E(\nu_*,\nu_{\rm end})\big]
\end{equation}
for any fixed reference law $\nu_*$, allowing a random initial
law. To see this, condition on the starting history.
The entropy terms telescope in expectation to the expected
remainder from the initial law to the last. For the other
terms insert $G(H_{i+1},\nu_{i+1})$ at each step
and use \eqn{tangent}. The linear terms have zero expectation.
At the last space compare its expected price to its price
at the initial law by \eqn{tangent} again. This bounds the answer
by a constant times the initial drop plus the expected
entropy remainder from the initial law. Finally apply \eqn{lawchange}
and the identity
\[
 \mathbb E\mathcal E(\nu_*,\nu_{\rm end})
 =\mathbb E\mathcal E(\nu_*,\nu_{\rm start})
          +\mathbb E\mathcal E(\nu_{\rm start},\nu_{\rm end}).
\]
The formula follows by expanding and conditioning the last
law on the start. This proves \eqn{filtration}.

The same estimate holds for a list of disjoint intervals with
stopping endpoints and decreasing spaces known at their own stages.
Include gaps and pad by the last time. The sampled laws are martingales
as in Section~\ref{sec:hats}. A space at the next stop need not be known
at the current stop. Use the reverse comparison after \eqn{lawchange} to pay
each drop at the end law plus the forward tangent remainder.
Insert the price of the starting space at the end law. The expected
difference from its price at the start is bounded using \eqn{tangent} since
that space is known at the start. The remaining differences telescope
as in \eqn{filtration}. Removing gaps only decreases the sum of nonnegative costs.
This proof also works for $\Gamma$ alone in \eqn{extended}, including
when $\dim F>d$.

For $s=\dim H-\dim K$ and $d^{-1/32}\le b\le1$ define
\begin{align}
 \cC_b(H,K;\nu,\mu)
    &= b^{-2}s+b\{\Delta(H,K;\nu)+\cE(\nu,\mu)\},\label{eq:cost}\\
 \mathcal I_b(H,K;\nu,\mu)
    &= b^{-2}+b\{\Gamma(H,\nu)-\Gamma(K,\nu)+\cE(\nu,\mu)\}.
       \label{eq:individual}
\end{align}
The second cost is for a single input, even in a quotient of high
rank. The rank contribution in \eqn{cost} is additive along nested
spaces. Thus \eqn{filtration} holds with $\cC_b$ on both sides, the right
side being $C\E\cC_b(H,K;\nu_*,\nu_{\rm end})$. In particular on
a stopped list we can retain any subcollection of total rank at
most $r$, paying in expectation at most
\begin{equation}\label{eq:selected}
 C(b^{-2}r+bd)
\end{equation}
by bounding the $\Gamma$ and $\cE$ terms over the full list.
The same estimate applies to $\mathcal I_b$ for at most $r$ retained
terms. The selection here concerns only an upper bound on a sum
of nonnegative costs after sampling.

\section{Representatives for short lists}\label{sec:short}
We next prove the local estimate. Its use at a cut requires one
rounding with many scalar tests. In the interior we need the same
control at every prefix, which costs a lower bound on rank relative
to the logarithm of the length. All tests in this section refer to
the data of \eqn{extended}.

\begin{proposition}[Local representatives]\label{prop:local}
Fix $K\subseteq H$, $s=\dim H-\dim K$, $d^{-1/32}\le b\le1$,
and a law $\nu$. Suppose the inputs $v_i\in H$ satisfy
$\|v_i\|_*\le1$. A single input has a representative $e$ modulo $K$
with $\|e\|_\Lambda\le C$ and, for every law $\mu$,
\begin{equation}\label{eq:one}
 |(m(\mu)-m(\nu))\cdot Ve|
       \le C\mathcal I_b(H,K;\nu,\mu)/\sqrt d .
\end{equation}
There is no rank restriction here.

For a list of $N\ge1$ inputs let $\ell=\lceil\log_2(2+N)\rceil$.
Assume $s\le 2b^6d$ and $\ell\le(2+\log_2(2d))^{270}$. Allow
arbitrarily many additional finite rows $a_{pi}$, $p\ge1$,
of absolute entries at most one.
\begin{enumerate}
\item Given $0\le\xi_i\le1$, one can choose $x_i\in\{0,1\}$
so that $\sum_i(x_i-\xi_i)v_i$ has a representative $e$ with
\begin{equation}\label{eq:local}
 \|e\|_\Lambda\le C\sqrt s,\qquad
 |(m(\mu)-m(\nu))\cdot Ve|\le C\cC_b(H,K;\nu,\mu)/\sqrt d
                 \quad\text{for every }\mu .
\end{equation}
Simultaneously $|\sum_i(x_i-\xi_i)a_{pi}|\le Cp^2$.
\item If $\ell\le 2000 s^{1/12}$, there is an order for which
each prefix minus its proportional share of the total has a
representative satisfying \eqn{local}. The corresponding centered
prefixes in row $p$ have absolute value at most $Cp^2\sqrt{\ell}$.
At rank zero the ordering conclusion holds without the length-to-rank
condition, taking representative zero.
\end{enumerate}
The estimates scale by an absolute factor for inputs bounded by any
fixed absolute constant.
\end{proposition}

\subsection{The stationary coupling}\label{sec:coupling}
Take a positive integrable density proportional to $\exp(-F)$
in a finite-dimensional space. For a proposed step $v$ use
transition probabilities
\[
 a=\tfrac13\min\{1,\rho(x+v)/\rho(x)\},\qquad
 b=\tfrac13\min\{1,\rho(x-v)/\rho(x)\}
\]
for moves $v,-v$ respectively, staying put otherwise. Here $\rho$
is the density. The flow between $x$ and $x+v$ has density
$\min(\rho(x),\rho(x+v))/3$ in either direction, proving stationarity.
If $F(x+v)+F(x-v)-2F(x)\le1/2$, then $a+b\ge1/3$. Indeed if both
ratios are less than one their product is at least $e^{-1/2}$.
The letters $a,b$ here are local probabilities.

At a step where all three copies satisfy the second-difference bound,
write each conditional pair $(a,b)$
as a mixture of $A=(1/3,0)$, $B=(0,1/3)$, $C=(1/3,1/3)$
with weights $1-3b,1-3a,3(a+b)-1$. Select the three vertices
according to the product of the mixtures. Up to permuting the
copies and reversing all signs, the following rows give a coupling
by choosing the same uniform position in all three strings.
\begin{center}
\begin{tabular}{cccc}
\toprule
Case & First & Second & Third\\
\midrule
AAA & \texttt{+00+00}&\texttt{0000++}&\texttt{0++000}\\
AAB & \texttt{+00+00}&\texttt{0000++}&\texttt{0-{}-000}\\
AAC & \texttt{+00+00}&\texttt{000+0+}&\texttt{0-+-+0}\\
ABC & \texttt{+00+00}&\texttt{-{}-0000}&\texttt{-0-0++}\\
ACC & \texttt{+00+00}&\texttt{-{}-0+0+}&\texttt{-0+-+0}\\
CCC & \texttt{+-0+-0}&\texttt{-{}-00++}&\texttt{-+-0+0}\\
\bottomrule
\end{tabular}
\end{center}
The three entries in each position sum to $+1$ or $-1$, and the
strings have the stated marginals. This convention also works with
a labeled zero step. If the second-difference bound fails at any
of the three states, use independent transitions there. Each copy
retains its stationary distribution at every time. Thus a union
bound on the marginal failure probabilities can give a path on which
the coupling succeeds throughout. On such a path every signed prefix
is the sum of three differences between a current and an initial
state, in the space in which the walk was run.

\subsection{Integration on fibers}\label{sec:transport}
We record a fact about integration to justify the section argument
below. For a nonnegative, jointly log-concave function its integral
over some variables is log-concave in the others, in the finite
integrable cases used here. The convention at zero is that the
geometric mean with both exponents positive is zero if either
factor is zero. It suffices to integrate one variable at a time.
At two parameter points with positive integrals divide the two
one-variable functions by their integrals, obtaining densities
$f,g$. They are positive and continuous in the interiors of their
interval supports by concavity of their logarithms. Let $s(u),t(u)$
be their inverse distribution functions at $0<u<1$. Their
derivatives are $1/f(s),1/g(t)$. At parameter weight $0<\theta<1$
integrate along $(1-\theta)s(u)+\theta t(u)$, retaining just this
interval. After dividing by the corresponding geometric mean of
the two original integrals the integrand is at least
\[
 f(s)^{1-\theta}g(t)^\theta
        \left(\frac{1-\theta}{f(s)}+\frac{\theta}{g(t)}\right)
                 \ge1
\]
by the arithmetic-geometric mean inequality. Zero integrals need
no comparison. This proves the assertion, in particular that an
even log-concave marginal is largest at zero.

Take $H'\subset H$ and the orthogonal projection $Q$ in $H$
onto $H\ominus H'$. For an even $C^2$ cost $f$ with Hessian
bounded above and bounded below by a positive multiple of the
identity, put
\[
 F(y)=\min_{e\in H,\ Qe=y} f(e),\qquad e(y)=\arg\min_{e\in H,\ Qe=y} f(e).
\]
On $H\ominus H'$ use the probability measure with density
proportional to $e^{-F(y)}$. If $J$ is the derivative of $e(y)$
and $B=f''(e(y))$, then
\begin{equation}\label{eq:derivative}
 J^\top BJ=F''(y),\qquad
 J(F'')^{-1}J^\top=P(H,B)-P(H',B).
\end{equation}
Indeed the equations giving stationarity on $H'$ have nonsingular
derivative on $H'$, so $e$ is continuously differentiable. The
image of $J$ is $B$-orthogonal to $H'$ by differentiation, and
$QJ=I$. The derivative of $F$ in a direction $v$ is just
$f'(e)v$ because $Jv-v\in H'$. Differentiating again proves the
first identity. The two summands on the right after moving the
last term to the left then give the inverse on the two
$B$-orthogonal spaces, proving the second. These formulas bound
$F''$ between the same scalar bounds as $f''$, by minimizing the
tangent quadratic form on the fiber. For $H'=H$ the measure is a
point mass and the right side of \eqn{derivative} is zero.

We use the variance inequality
\begin{equation}\label{eq:variance}
 \operatorname{Var}(h)\le
          \mathbb E\, \nabla h^\top (F'')^{-1}\nabla h.
\end{equation}
Here is a proof of this case of the Brascamp--Lieb inequality.
First use smooth compactly supported $h$. For small $t$ the two
potentials $F\pm t h$ are strongly convex. Let $G_t(y)$ be
the infimum over $a$ of
\[
 \tfrac12(F(y+a)+t h(y+a)+F(y-a)-t h(y-a)).
\]
Integration using the one-dimensional transport argument of
Section~\ref{sec:transport} in successive variables gives
$\int e^{-G_t}\ge(\int e^{-F-th}\int e^{-F+th})^{1/2}$.
Explicitly, the midpoint inequality for the three functions is
preserved after integrating one coordinate by that argument with
the two end densities, then induction removes all coordinates.
The minimizer has $|a|\le C|t|$ by strong convexity and the
bounded derivative of $h$. Taylor expansion and minimization of
the quadratic terms give
$G_t=F-t^2\nabla h^\top(F'')^{-1}\nabla h/2+o(t^2)$ uniformly,
since outside a fixed compact set the minimizer is zero.
Comparison of second-order coefficients proves \eqn{variance}.
For the locally Lipschitz functions used here, $h$ and its weak
gradient have polynomial growth. Multiply $h$ by a smooth cutoff
equal to one on $|y|_2\le R$, supported on $|y|_2\le 2R$, with
gradient $O(R^{-1})$. For fixed $R$, standard local $W^{1,2}$
approximation by convolution gives convergence of both the function
and its weak gradient in $L^2$. The density and $(F'')^{-1}$ are
bounded on compact sets. As $R\to\infty$, uniform convexity gives
an integrable majorant $C(1+|y|_2)^k e^{-c|y|_2^2}$ for the weighted
integrands, including the term from differentiating the cutoff.
Thus \eqn{variance} passes to the limit. At a corner of a scalar
outer function one can use the larger of its one-sided slope magnitudes.

Use $|\nabla h|_F^2=\nabla h^\top(F'')^{-1}\nabla h$. If this is
bounded by $b^2$, the centered variable has $L^q$ norm at most
$C q b$ for $q\ge2$. To see this, take $X=h-\mathbb E h$ and
apply \eqn{variance} to $|X|^{q/2}$ for dyadic $q\ge4$. It gives
$\|X\|_q^q\le\|X\|_{q/2}^q+(qb/2)^2\|X\|_q^{q-2}$.
If the last term is more than half the left side then
$\|X\|_q\le qb$. Otherwise $\|X\|_q\le2^{1/q}\|X\|_{q/2}$.
Use \eqn{variance} at $q=2$ and round up to the next dyadic value.
In particular, a gradient bound $b$ gives failure at most $e^{-p}$
at distance $Cpb$ from the mean for $p\ge2$, by Markov's inequality.

\subsection{The cost of a lift}\label{sec:cutoff}
Fix a minimizer $t$ at $H$ in \eqn{extended} and set $D=B/d$.
Thus $D=V^\top\diag(\alpha_j)V+\Lambda$ with
$\alpha_j=(a(u_j)+t_j)/d$. The variational formula gives the following bound, which also
holds if we increase the quadratic form on the left.
\[
 VP(H,D)V^\top\preceq\diag(1/\alpha_j).
\]
Write $\mathcal L=\lceil(2+\log_2(2d))^{272}\rceil$,
$\sigma_j=b\sqrt d/g(u_j)^2$ and define an even $C^2$ function
by $\psi(0)=\psi'(0)=0$, $\psi''(z)=\chi(|z|)^2$, where
\[
 \chi(t)=
 \begin{cases}
 \min\{\mathcal L^2,((2t-1)_+/(1-t))^2\},&0\le t<1,\\
 \mathcal L^2,&t\ge1 .
 \end{cases}
\]
Take $H'=K$ in \eqn{derivative}, minimizing the cost
\begin{equation}\label{eq:lift}
 f(e)=\tfrac12 e^\top D e+\sum_{j=1}^d\psi((Ve)_j/\sigma_j)
\end{equation}
on each fiber of $H/K$. We write $F(y)$ for this minimum locally.
All Hessian hypotheses hold for fixed data. We have
$\sigma_j^2\alpha_j\ge c b^2$ since $a(x)\ge c g(x)^4$.
Also $\min_j\sigma_j\ge c d^{1/2-1/32}/\log^2(2d)$, which tends to
infinity. We work first with sufficiently large $d$.

For the stationary law proportional to $e^{-F}$ let $e=e(y)$,
$z_j=(Ve)_j$, $l_j=\E z_j^2$, and let $R$ be diagonal with entries
$R_j=\sigma_j^{-2}\E\psi''(z_j/\sigma_j)$. Then
\begin{align}
 l_j&\le\big[V\{P(H,D)-P(K,D+V^\top R V)\}V^\top\big]_{jj},
 \label{eq:second}\\
 R_j&\le Cb^{-2}\sigma_j^{-4}l_j .\label{eq:curv}
\end{align}
For the first bound, $z_j$ is odd by uniqueness and symmetry of the minimizer. Apply \eqn{variance} and \eqn{derivative}, use
monotonicity for the first inverse and convexity for the subtracted
inverse. For the second apply \eqn{variance} to the odd function
$\operatorname{sgn}(z_j)\chi(|z_j|/\sigma_j)$. With
$t=|z_j|/\sigma_j$, the gradient majorant from \eqn{derivative} bounds the
right side by
\[
 \E\frac{\chi'(t)^2}{\sigma_j^2\alpha_j+\chi(t)^2}.
\]
On the increasing part $\chi'=2\sqrt\chi(2+\sqrt\chi)^2$. For
large $\chi$ the fraction is $O(\chi)$, hence at most $\chi^2/2$
above a fixed threshold. On the bounded part it is at most
$Cb^{-2}t^2$, being zero below $1/2$. Absorption gives \eqn{curv}.

For a single input $v$ use its minimum-cost lift $e$ instead.
Its cost is bounded by testing $v$, since $\sum_j\alpha_j\le C$
by \eqn{pricemax} and $\min_j\sigma_j>2$. Put $l_j=z_j^2$ and use
$R_j=\sigma_j^{-2}\psi'(|z_j|/\sigma_j)/(|z_j|/\sigma_j)$, zero
at the origin. Bounded cost keeps every $|z_j|/\sigma_j$ below
$1-c$ for some absolute $c>0$. Indeed on any fixed compact
subinterval of $[0,1)$ the cutoff eventually has no effect, and
the twice integrated uncapped function diverges at one.
Thus $\psi'(t)/t\le Ct^2$ on the range used, giving \eqn{curv}.

The stationarity equation on $K$ says $e$ is the minimum quadratic
lift for $D'=D+V^\top RV$. Since $v-e\in K$,
\[
 e^\top D'e=v^\top D'e
 \le (v^\top Dv)^{1/2}(e^\top De)^{1/2}
              +\frac{2}{\min_j\sigma_j}\,e^\top V^\top RV e .
\]
Here $R_j$ vanishes unless $|z_j|\ge\sigma_j/2$.
Absorbing the last term gives $e^\top D'e\le C$. Cauchy--Schwarz
on the $D'$-orthogonal complement of $K$ in $H$ gives
$ee^\top\preceq C(P(H,D')-P(K,D'))$. By monotonicity this proves
\eqn{second} with an absolute multiplier in the single-input case.

\subsection{Two weighted estimates}\label{sec:weighted}
Set $\gamma=\Gamma(H,\nu)-\Gamma(K,\nu)$ and let $s_0=s$ for a
stationary state and $s_0=1$ for an individual input. We claim
\begin{equation}\label{eq:liftcost}
 \sum_j a(u_j)l_j/d\le Cs_0,\qquad d\sum_j R_j\le Cb^{-6}s_0,
 \qquad \sum_j w(u_j)l_j/d\le C(\gamma+b^{-6}s_0).
\end{equation}
For the stationary law $\E\exp(F/2)\le2^s$ since $F(y/2)\le F(y)/2$,
by changing variables in the integral on the quotient. Thus $\E F\le
2s\log 2$. Together with the single-input cost this proves the first
bound. Use \eqn{curv} and $g(x)^8\le Ca(x)$ for the second.
For the third, take $t+d(R_j)_j$ as competitor at $K$. Its matrix
is $d(D+V^\top R V)$. Subtracting its cost from the optimum at $H$
and using \eqn{second} yields the last bound. The term $d\sum R_j$
is the increase in diagonal cost. In particular no rank term enters
$\gamma$ in the single-input estimate.

To test means we need only the weaker weight $u_jg(u_j)^4$. In fact
\begin{equation}\label{eq:weak}
 \sum_j u_jg(u_j)^4 l_j/d\le C\big(b^{-1}s_0+b^8\gamma\big)=:D_0 .
\end{equation}
For $x\le b^{-64}$ use $g(x)^6\le C b^{-1}$, and for $x>b^{-64}$
use $g(x)^4\le Cx^{1/8}$. This gives
$xg(x)^4\le C(b^{-1}a(x)+b^8w(x))$ and proves \eqn{weak}
by \eqn{liftcost}. We also need the estimate
\begin{equation}\label{eq:tailweight}
 xg(x)^4\le Cx^{-1/512}(b^{-1}a(x)+b^8w(x)).
\end{equation}
For $x\le b^{-128}$ use $x^{1/512}g(x)^6\le Cx^{1/128}\le Cb^{-1}$.
Above that threshold use $x^{1/512}g(x)^4\le Cx^{1/8}$ and
$x^{-1/8}\le b^8$.

Suppose a representative has $|z_j|\le C\sigma_j$ and
$\sum_j u_jg(u_j)^4 z_j^2/d\le CD_0$. For another law $\mu$ write
$u'_j$ for its unsigned parameters. On coordinates with $u'_j\le2u_j$
the two signed tangent remainders dominate
\[
 c d^2|m(\mu)_j-m(\nu)_j|^2/(u_jg(u_j)^2)
\]
by the second derivative along the segment. On $u'_j>2u_j$ the
unsigned remainder is at least $c u'_j/g(u_j)^2$, by integrating over
the first length $u_j/2$ of the segment. Here the mean changes by at
most $2u'_j/d$. Use Cauchy--Schwarz on the former coordinates and the
cap on the latter. By the signed-to-unsigned comparison this gives
\begin{equation}\label{eq:mean}
 |(m(\mu)-m(\nu))\cdot Ve|
 \le \frac C{\sqrt d}\{\sqrt{D_0\cE(\nu,\mu)}+b\cE(\nu,\mu)\}.
\end{equation}
Now $2\sqrt{b^{-1}s_0\cE}\le b^{-2}s_0+b\cE$ and $b^4\le b$.
This proves \eqn{one} and the claimed mean estimate for any such
representative in the stationary case.

\subsection{Uniform control along the walk}\label{sec:tails}
We verify that the coupling can run for the full length in
Proposition~\ref{prop:local}. Rank zero has no physical test.
For positive rank, the expected sum of the added diagonal curvatures
is at most $C$ by \eqn{liftcost} and $s\le2b^6d$. We need much
smaller failure probabilities for the pointwise sum and the cap.

First fix an output coordinate $j$. Let
$u(z)=\alpha_jz^2/2+\psi(z/\sigma_j)$ and
$h=\min(\alpha_j^{-1/2},\sigma_j/2)$. Thus $u\le1$ in $[-h,h]$ and
$h\sqrt{\alpha_j}\ge c b$. For any center $a$ let $G(y,a)$ be the
infimum of the remaining cost $f(e)-u((Ve)_j)$ over the fiber of $y$
subject to $|(Ve)_j-a|\le h$, with value $+\infty$ if empty.
It is jointly convex and even under simultaneous reflection.
On bounded sets of centers, bounding the missing coordinate and the
remaining cost bounds the full positive definite quadratic form.
This proves attainment for finite infima and closedness of sublevel
sets. It also gives Gaussian decay of $e^{-G(y,a)}$ in $y$ for fixed
$a$, since the omitted quadratic term is bounded. By
Section~\ref{sec:transport}, $\int e^{-G(y,a)}\,dy$ is largest at
$a=0$. The original normalizing integral is at least $e^{-1}$ times
this central integral. On the set where the minimizer's $j$th output
lies in the box centered at $2kh$, $k\in\mathbb Z$, we have
\[
 e^{-F(y)+u(z_j)/2}\le
  \exp\{-\alpha_j h^2(2|k|-1)_+^2/4\}\ e^{-G(y,2kh)}.
\]
Summing over boxes gives $\E e^{u(z_j)/2}\le C/b$, by comparison
with a Gaussian integral. This argument works for dependent and
zero output coordinates. Since $\psi(1)\ge c\mathcal L^2$ by
integration on the last interval of length $1/(\mathcal L+2)$,
failure of any cap $|z_j|\le\sigma_j$ has probability at most
$Cd b^{-1}\exp(-c\mathcal L^2)$.

Next write $A(e)=\sum_j\sigma_j^{-2}\psi''(z_j/\sigma_j)$.
The Lipschitz constant of $\psi''$ is at most $C\mathcal L^5$,
by the derivative formula for $\chi$. By \eqn{derivative} and the diagonal
majorant the squared gradient in the metric of \eqn{variance} is at most
\[
 C\mathcal L^{10}\sum_j\sigma_j^{-6}/\alpha_j
       \le C\mathcal L^{10} b^{-6}/d .
\]
Here and below $\sum_jg(u_j)^k\le C_kd$ for each fixed $k$ since
$\sum_j u_j=3d$. Taking moments of order $10\mathcal L$ costs
$O(\mathcal L^6 b^{-3}/\sqrt d)=o(1)$.
Changing the lift by any vector with output in the cube changes
$A$ by at most $C\mathcal L^5\sum_j\sigma_j^{-3}
\le C\mathcal L^5 b^{-3}/\sqrt d=o(1)$.
We therefore have bounded curvature throughout each proposed step
except on an event of probability at most $e^{-10\mathcal L}$.
Both failure bounds permit a union over the three chains at all
$N+1$ times, by the assumed bound on $\ell$.

Append independent standard Gaussian coordinates for the rows,
with proposed displacements $a_{pi}/p$. Their total squared step
length is at most $\sum_{p\ge1}p^{-2}\le2$. On the quotient use the
image of $v_i$. Divide the whole step by a sufficiently large
absolute constant $R_0$. Compare the two new minima with
$e\pm v_i/R_0$ in their respective fibers. The quadratic step cost
is bounded by $C/R_0^2$ since $\sum\alpha_j\le C$, and the cutoff
cost obeys the same bound by the preceding curvature estimate
integrated twice. The Gaussian factors add at most $2/R_0^2$.
The second difference is thus at most $1/2$. Run the coupling of
Section~\ref{sec:coupling} on this product space.

At the initial and final states, the weighted squared norm in
\eqn{weak} is at most $CD_0$ and $\|e\|_\Lambda^2\le Cs$ with
probability arbitrarily close to one by Markov. For simultaneous
prefixes, use the exponential moment of $F$ for the seminorm.
The cost $C(s+\ell)$ in squared seminorm is $O(s)$ under the rank
hypothesis. For the weighted norm split at
$u_j=(2+N)^{512\cdot30}$. Above it the expected squared contribution
is at most $C(2+N)^{-30}D_0$ by \eqn{tailweight} and \eqn{liftcost}.
Below it the gradient of the norm in \eqn{variance} is bounded by
\[
 \max_{u_j\le(2+N)^{512\cdot30}}
      \sqrt{u_jg(u_j)^4/a(u_j)}\le C\ell^3.
\]
Indeed the norm is a supremum of linear forms with that gradient
bound. Its mean is at most $\sqrt{D_0}$, and moments of order
$C\ell$ cost $C\ell^4\le C\sqrt s$. This permits the union bound
on all states. Finally a standard Gaussian $Z$ satisfies
$\Pr(|Z|>x)\le2e^{-x^2/2}$ by completing the square in
$\E e^{xZ}$ and applying Markov. Sum this bound for thresholds
$Cp$ at the two endpoints or $Cp\sqrt\ell$ throughout the walk.
Choosing the constants large makes the total failure probability
strictly less than one.

\subsection{From displacements to an order}\label{sec:split}
Taking differences of the three pairs of lifts and multiplying by
$R_0$ now gives the required bounds for signed sums, either at the
end or at every prefix. Indeed the lift bounds use norms and the
pairings in \eqn{mean} are linear. Restoring the scale of Gaussian
coordinate $p$ contributes one further factor $p$. The conclusions
hold for any ordered sublist, using the original upper bound on
length. To round dyadic $\xi_i$ with denominator $2^k$, sign the
sublist of odd numerators and add those signs to the numerators.
The resulting choices stay in $[0,1]$ and have denominator dividing
$2^{k-1}$. Iterate and sum the factors $2^{-k}$, whose sum is
at most one. For real centers approximate by dyadics and pass to
a constant subsequence of choices. The representatives produced
have bounded output and seminorm, hence lie in a compact ball.
This proves the endpoint assertion.

For the order, center and halve both the inputs and the rows. They
still obey the unit bounds and have zero totals. The constraints
on representatives and on scalar rows define a symmetric convex
set of permitted errors in the quotient times the row space.
One can intersect the representative bounds with the cap already
proved, so its image is compact. Minimize over permutations the
common multiplier of the bounds needed for the unsigned prefixes.
A finite multiplier exists by taking the original sums themselves
as lifts, with the zero quotient handled separately.
In a minimizing order take a signing with the simultaneous prefix
bounds just proved. Read the positive entries forward and the
negative entries backward, a sign split as in~\cite{Ch,BN}. A prefix
in the first part is half the sum of the unsigned and signed old
prefixes at its last index. In the second part, the unconsumed
negative entries are precisely those of an old prefix. Negate their
sum and use the zero total. By convexity and symmetry the multiplier
is at most the average of the old multiplier and an absolute
constant. Minimality bounds it by that constant. Restoring the
factor two gives the centered-prefix assertion.

For the bounded $d$ excluded above, the length condition bounds $N$
by an absolute constant. Use raw sums when $s>0$, increasing the
absolute constants in \eqn{local} and \eqn{one}, and use zero in the
zero quotient. The row conclusion then follows directly. This
completes the proof of Proposition~\ref{prop:local}.\hfill$\square$

\section{Assigning columns to moving targets}\label{sec:profiles}
In the proof of Lemma~7 of Banaszczyk~\cite[pp.~194--196]{B90},
a path is split at a subset sum if a suitable convex hull
contains the origin. Otherwise one can discard a separating
direction and use an ellipsoid to pay for that direction.
Here we must follow a different continuous target for every
column. Even if the available columns have tiny projections on
a separating direction, the intervening target might move in
that direction. We show how to control this movement by putting
products of rows into the space of tests. This gives errors
independent of the number of columns \emph{and} of the number
of lower priority tests.
\begin{lemma}[Simultaneous row bounds]\label{lem:assign}
Take $n\ge1$ distinct indices, real rows $v_{pj}$, $p\ge1$,
and masks $z_{lj}$, $l\ge1$, all entries in $[-1,1]$. We may
use finitely many rows and masks by setting the others to zero.
Use $v_{1j}=1$ for counting. For real functions $g_l$ vanishing
at $0,1$ put
\[
 q_j(t)=t+n^{-1}\sum_l z_{lj}g_l(t).
\]
For $I=[a,b]\subseteq[0,1]$ write $\delta_I g=g(b)-g(a)$,
$N=n(b-a)$. Assume for all $I$
\begin{equation}\label{eq:profile}
 \sum_l(4l)^{12}|\delta_I g_l|
                  \le c\min(N,N^{1/4}),\qquad c=10^{-6}.
\end{equation}
In particular all $q_j$ are increasing with slopes in the
difference quotient sense between $1-c$ and $1+c$.
There are distinct times $t_j\in(0,1)$ with
\begin{equation}\label{eq:rows}
 \left|\sum_j(\mathbf1_{t_j\le t}-q_j(t))v_{pj}\right|
             \le C p^{12} \qquad(0\le t\le1,\ p\ge1).
\end{equation}
\end{lemma}

\subsection{Rows and endpoint rounding}\label{sec:rowround}

Use a real Hilbert space of square summable rows indexed by
$(p,w)$ where $w$ is a finite word of positive integers, allowing
the empty word. Define
\[
 L=L(p,w)=p\prod_{l\in w}(4l),\qquad
 (V_j)_{p,w}=L^{-12}v_{pj}\prod_{l\in w} z_{lj},\qquad
                       G_{p,w}=100 L^{-2}.
\]
Here $G$ denotes the positive diagonal operator and repetitions
in words are counted. We have $\sum_{p,w}L^{-2}<3$ by summing
the geometric series with ratio $\sum_l(4l)^{-2}\le1/8$.
Thus $\sum\|G f_i\|_2^2<30000$ for any orthonormal family
by summing along rows. Work in the finite dimensional span $U$
of the $V_j$ for all projections and separations. For a test
$f\in U$ write $h(f)=\|G f\|_2$. Any vector $y$ with
$\|G^{-1}y\|_2\le1$ satisfies $|f\cdot y|\le h(f)$.

Given fractional choices in $[0,1]$ for any subset of columns
one can round them to zero or one with vector error $y$ satisfying
$\|G^{-1}y\|_2\le1$. Indeed with $s>0$ choices still fractional,
fix the current sums on rows with $6L^2<s$. There are fewer
than $s/2$ such rows. Move on a null line to the next fixed
choice, preserving integral choices. Once released, a row
changes by at most $6L^2 L^{-12}$. Thus the squared norm in
question is bounded by $(6/100)^2\sum L^{-16}<1$.
No restriction on the rank of a smaller active projection is
needed for this rounding.

\subsection{Comparison throughout an interval}\label{sec:transfers}

A row shift $(T_l x)_{p,w}=(4l)^{12}x_{p,wl}$ has norm at most
$(4l)^{12}$ and $T_l V_j=z_{lj}V_j$. In particular the span
$U$ is invariant. Use a nonempty time interval $I$ of positive
length as above, and $J=[a,t]\subseteq I$, with
$\theta=|J|/|I|$. Put
\[
 A_I=N^{-1}\sum_l(\delta_I g_l) T_l,\qquad
 D_J=N^{-1}\sum_l(\delta_J g_l) T_l,\qquad
 R_J=(\theta\,\mathrm{Id}+D_J)(\mathrm{Id}+A_I)^{-1}.
\]
Both denominators defining the sums are $N$, even for $J$
of zero length. Write $m=\min(1,N^{-3/4})$. The norm of each
sum is at most $cm$ by \eqn{profile}, the inverse exists by a geometric
series, and
\begin{equation}\label{eq:transfer}
 \|R_J-\theta\,\mathrm{Id}\|\le3cm,\qquad
             R_J V_j=r_j V_j,\quad r_j=\delta_J q_j/\delta_I q_j.
\end{equation}
In particular $0\le r_j\le1$, with $1/3\le r_j\le2/3$
at the midpoint of $I$.

Let $S$ be the columns assigned to $I$, with endpoint errors
$e(a),e(b)$ equal to the actual cumulative vectors less
$\sum q_j V_j$. Require $\|e(a)\|_2,\|e(b)\|_2\le10000$.
Then
\begin{equation}\label{eq:transfererror}
 E=e(b)-e(a)=\sum_{j\in S} V_j-\sum_j(\delta_I q_j)V_j,\qquad
             \|G^{-1}(R_J-\theta\,\mathrm{Id}) E\|_2\le1 .
\end{equation}
Indeed $\|E\|_2\le20000$ and $|S|\le(1+c)N+20000$
by its counting coordinate. Put $B=\max(1,N)^{1/4}$.
On rows with $L\le B$ the norm in \eqn{transfererror} is bounded by
$3cm B^2\cdot20000/100$. On the remaining rows
$\|G^{-1} V_j|_{L>B}\|_2\le 2B^{-9}/100$ since
$L^{-20}\le B^{-18}L^{-2}$ there. Use the eigenvector
identity in \eqn{transfer} and $|r_j-\theta|\le3cm$ to bound this
part by
\[
 3cm(2(1+c)N+20000)\,2B^{-9}/100 .
\]
The sum of the two bounds is less than one. This use of the
actual cell difference avoids any estimate of the inverse
diagonal $G^{-1}$ on the full span.

\subsection{Removing a direction}\label{sec:discard}

At the root interval use all columns and the active space
$U$. Maintain at both ends of an interval the bounds
\[
 |f\cdot e|\le h(f)\quad(f\text{ in the active space}).
\]
For each unit direction $u$ discarded along the path to this
interval we will have $|u\cdot e|\le8h(u)$ throughout that
direction's remaining interval, regardless of the subsequent
assignment. These directions are orthogonal and span the
orthogonal complement of the active space in $U$. The two
bounds imply $\|e\|_2\le10000$, by summing squares in an
orthonormal basis and Section~\ref{sec:rowround}. The root conditions hold
with zero errors.

At the midpoint $t$ of an interval $I$ consider all possible
fractional midpoint errors, using choices $x_j\in[0,1]$ on $S$.
For any $t$ and corresponding fractional choices they have
the expression
\begin{equation}\label{eq:midpoint}
 e(a)+R_J E +\sum_{j\in S}(x_j-r_j)V_j .
\end{equation}
This follows by expanding \eqn{transfererror} and using \eqn{transfer}.
The first two terms test at most $2h(f)$ in absolute value
on every active $f$, by interpolating the endpoints and using
\eqn{transfererror}. This bound holds for all $t$ in the interval.

If the midpoint possibilities project onto a set containing
zero in the active space, take such a choice, apply Section~\ref{sec:rowround} and use the selected columns for the left half and all
the others for the right. This preserves the endpoint
conditions in each child, including all previously discarded
directions. Otherwise take a separating unit direction $u$
in the active space. The range of the last term in \eqn{midpoint} on
this direction at the midpoint contains the symmetric interval
about zero of radius $\sum_{j\in S}|u\cdot V_j|/3$, by \eqn{transfer}.
Consequently $\sum_{j\in S}|u\cdot V_j|\le6h(u)$.
Using \eqn{midpoint} again at \emph{any} $t$ with the choices of any
subsequent assignment gives $|u\cdot e(t)|\le8h(u)$.
Discard $u$ by intersecting the active space with its
orthogonal complement and retry at the same midpoint.
This terminates by dimension, including when $S$ is empty.

Bisect until $N\le1$. Inside each last interval use any
distinct marks in its interior. The counting bound gives
$|S|\le20002$ and total target increment at most two.
Thus the unscaled row errors, using the empty word, are
bounded by $10000 p^{12}+20004$. This proves \eqn{rows}.

The proof permits prescribed finite sets of times to be
avoided. In particular a cell of last depth with $a$ columns
can use marks in $a$ equal consecutive subdivisions, with a
positive margin in each subdivision. The count bound controls
the possible values of $a$ in advance. This permits fixing a
finite candidate set even when the functions $g_l$ are not
known until after a control has been chosen.
\hfill$\square$

\subsection{Localizing the profiles to their supports}\label{sec:support}
For \eqn{rows} one need not spread the changes of rate over all the
columns. This matters when combining groups of very different
sizes, or restricting a previous assignment to a small subset.
Here is a precise form that is inherited by arbitrary sublists.
\begin{lemma}[Restriction to sublists]\label{lem:support}
Use the data of Section~\ref{sec:profiles}, but now write
\[
 q_j(t)=t+\sum_l z_{lj}\gamma_l(t),\qquad
       m_l\ge\max(1,\#\{j:z_{lj}\ne0\}).
\]
The $\gamma_l$ vanish at both ends. Suppose
\begin{equation}\label{eq:support}
 |\delta_I\gamma_l|\le
     c_l |I|\min(1,(m_l|I|)^{-3/4}),\qquad
                    \sum_l(4l)^{24}c_l\le10^{-9}
\end{equation}
on every positive length interval. Then \eqn{rows} holds with an
absolute constant. For \emph{each} sublist one can choose marks afresh with the same
bounds, keeping the functions and the original $m_l$. In particular
one may take
\begin{equation}\label{eq:oscillation}
 c_l=\max\{\mathrm{Lip}(\gamma_l),
      (\mathrm{Lip}(\gamma_l) m_l^3\operatorname{osc}(\gamma_l)^3)^{1/4}\},
\end{equation}
by interpolation of the Lipschitz and oscillation estimates.
A zero mask can always be omitted.
\end{lemma}
\begin{proof}
Reserve even row $2l$ for the indicator of the support of mask
$l$, using odd rows $2p-1$ for the original tests. This costs at
most $2^{12}$ in \eqn{rows}. Use Section~\ref{sec:profiles} with these enlarged
rows and the same $G,T_l$. The sums in \eqn{transfer} are now
$A_I=\sum_l(\delta_I\gamma_l)T_l/|I|$ and
$D_J=\sum_l(\delta_J\gamma_l)T_l/|I|$. They have norms at most
$10^{-9}$. All comparisons needed at the midpoint hold. To
verify \eqn{transfererror}, expand
\[
 R_J-\theta\,\mathrm{Id}
   =\sum_l b_l T_l(\mathrm{Id}+A_I)^{-1},\qquad
 b_l=(\delta_J\gamma_l-\theta\delta_I\gamma_l)/|I|.
\]
Writing $N_l=m_l|I|$, $B_l=\max(1,N_l)^{1/4}$, we have
$|b_l|\le2c_l B_l^{-3}$, also for the shorter interval term
by monotonicity of $s\min(1,(m_l s)^{-3/4})$.

For a given $l$, on the rows with $L\le B_l$ bound the norm
after $G^{-1}$ of this summand on $E$ by
$|b_l|(4l)^{12}\cdot40000 B_l^2/100$, using the ordinary
norm on $E$ and the bound two on the inverse. On the other
rows use that $T_l(\mathrm{Id}+A_I)^{-1}V_j$ is zero off the
support and a multiple of size at most two on it. By the
reserved counting row at the endpoints the sum of the
actual and target masses on the support is at most
$3N_l+20000(2l)^{12}$. Thus the remaining norm costs at most
\[
 |b_l|(3N_l+20000(2l)^{12})\,4 B_l^{-9}/100 .
\]
The sum of the two bounds over $l$ is less than one by \eqn{support}.
This proves the only changed estimate. Section~\ref{sec:discard} gives
the result, including the finite candidate marks.
\end{proof}

\section{Independent correction coordinates}\label{sec:groups}
Here is a way to express the effects of earlier columns in
coordinates that can be corrected on later columns. We allow
slightly more than $q$ coordinates in dimension $q$. In return,
the sum of the absolute coefficients implementing a single
correction is bounded, independent of the ratios of the group
sizes. Also the approximation errors have \emph{exactly zero}
effect on the implemented corrections. The latter property
matters if a group is itself subdivided.

First choose coordinates on a quotient $H/K$ of dimension $q$.
For a radius $a_0>0$, maximize the absolute determinant of a basis
chosen in the closed quotient ball of radius $a_0$, relative to any
initial basis. Compactness gives a positive maximum. Replacing each
basis vector in turn shows that every point of the ball has all
coordinates in $[-1,1]$. Lift each basis vector with norm at most
$a_0$. The resulting section $S$ and coordinates $x$ satisfy
\begin{equation}\label{eq:basis}
 |x|_2\le\sqrt q\quad\text{on this ball},\qquad
 \|Sx\|_*\le a_0\sqrt q\,|x|_2\quad\text{for every }x .
\end{equation}
This construction needs no bound on the condition number in any
previous coordinates.

\begin{lemma}[Coefficient extraction]\label{lem:extract}
Fix $q\ge2$, $0<\epsilon\le1$, $T\ge2$ and a matrix $X$ with columns
of Euclidean length at most $\sqrt q$ in $\R^q$. Take $P$ satisfying
\[
 D_0=\log(1+q/\epsilon^2),\qquad P\ge 4(1+D_0).
\]
There is a partition into groups $1,\ldots,m$ of increasing
sizes $n_i$ with
\[
 n_i/n_{i+1}\le 2D_0/P .
\]
Write $X_i$ for the columns of group $i$. There are integers
$r_i\ge0$ and $n_i$-by-$r_i$ matrices $R_i$.
Set $R=\mathrm{diag}(R_i)$ and $Y=XR$, in the order of these
groups. There are matrices $Z,E$ with
\begin{equation}\label{eq:factor}
 X=YZ+E,\qquad ZR=I,\qquad ER=0,\qquad
                 Z_{hi}=0\quad(h<i).
\end{equation}
Here the indices on $Z$ denote blocks of $r_h$ rows and
$n_i$ columns. For a column $z_j$ in group $i$, writing
$z_{ij}$ for its $i$-block and $e_j$ for its error,
\begin{equation}\label{eq:coefficients}
 \begin{split}
  |z_{ij}|_2&\le 2\sqrt q,\qquad
       |z_j|_2\le 4T\sqrt q,\qquad |e_j|_2\le2\sqrt q\,\epsilon,\\
  \|R_i u\|_1&\le|u|_2,\qquad
         \|R_i u\|_\infty\le(2\sqrt q\,P/n_i)|u|_2.
 \end{split}
\end{equation}
In particular the image of $R_i$ gives corrections supported
on the indicated group. They do not require another inverse
at any later group. For $k=\sum r_i$ we have
\begin{equation}\label{eq:rank}
 (1+T^2)^k\le (1+k q T^2/\epsilon^2)^q .
\end{equation}
\end{lemma}

For example with $\epsilon=q^{-A}$ for a fixed $A>0$ and
$T\ge q^{L}$, $L\to\infty$, this gives
$k\le q(1+C_A/L)$ for large $q$. Indeed with $y=k/q\ge1$
take logs and use
$2(y-1)\log T\le\log(2q^{2+2A})+\log y$
and $\log y\le y-1$. No lower bound on $n_i$ is needed.

\subsection{A capped design and trimming}\label{sec:trim}

Work from the largest group downwards. Given the faster groups
already constructed put
\[
 B=\epsilon^2 I+T^2 Y_+Y_+^\top ,
\]
where $Y_+$ contains their correction matrices $X_h R_h$.
For the current set of $n_0>0$ columns put
$\rho=\min(1,P/n_0)$. On the columns still present maximize
\begin{equation}\label{eq:design}
 \log\det C,\qquad C=B+\sum_j\alpha_j x_j x_j^\top,\quad
        0\le\alpha_j\le\rho,\quad \sum\alpha_j\le1.
\end{equation}
A maximum exists by compactness. Let
$l_j=x_j^\top C^{-1}x_j$. If any $l_j>2q$, set that column
aside for the next group and recompute \eqn{design} with the \emph{same}
$B,\rho$. The remaining set after this procedure is group $i$.
Then repeat just on the set-aside columns, with the new $B$
and a freshly calculated $\rho$.

Here is the termination and size argument. We have
$\sum\alpha_j l_j=\mathrm{tr}(I-C^{-1}B)\le q$. A column
with $l_j>2q$ must have $\alpha_j=\rho$. Otherwise increase
its weight, transferring from a positive-weight column
of leverage at most $q$ if the total is one. The derivative
of the log determinant is precisely the corresponding
difference of leverages. When $\rho=1$ this also shows
that there is no such column.

Removing a column of leverage $>2q$ decreases the optimum
by at least $q\rho$. Indeed extend a new optimizing weight
vector by zero on the removed column. To compare by the
tangent upper bound at the old optimum, note that every
coordinate whose weight increased was unsaturated before,
so its old leverage was at most every positive-weight
column's leverage, by the same transfer test. If the old
total was less than one, all unsaturated leverages were
zero. Otherwise this comparison level can be taken equal
to the least positive-weight column's leverage, at most
$q$. Subtract that level from each old leverage in the
tangent expression. Every changed term is nonpositive
and the removed column alone costs at least $q\rho$.
The term for the total weight change is nonpositive as
well. The tangent bound follows by differentiating twice,
with second derivative $-\mathrm{tr}(C^{-1}C'C^{-1}C')$
on a line.

In total the decrease is at most $qD_0$ by
$B\succeq\epsilon^2 I$ and $\sum\alpha_j x_jx_j^\top\preceq q I$.
Thus at most $n_0D_0/P$ columns are removed, and the
announced ratio follows. No precision assumption on $X$
enters the estimate.

\subsection{Extraction of the correction directions}\label{sec:svd}

On the retained group let $\Gamma=\mathrm{diag}(\alpha)$
from the last optimization, and use a singular value
decomposition of $B^{-1/2}X_i\Gamma^{1/2}$. Write
$U,\Sigma,V$ for the left vectors, diagonal singular values
and right vectors on singular values \emph{at least one}.
Use $r_i$ equal to their number and set
\[
 R_i=\Gamma^{1/2}V,\qquad Y_i=X_i R_i=B^{1/2}U\Sigma,
      \qquad Z_{ii}=\Sigma^{-1}U^\top B^{-1/2}X_i .
\]
Empty matrices are allowed. In the whitened coordinates
the inverse used for the leverage is that of the identity
plus the covariance. Thus each column of $Z_{ii}$ has
squared length at most $2l_j\le4q$. The remaining vector
$w_j=x_j-Y_i z_{ij}$ satisfies
$|B^{-1/2}w_j|_2^2\le 2l_j\le4q$ by the complementary
singular values. Use
\[
 z_{>i,j}=T^2Y_+^\top B^{-1}w_j,\qquad
                         e_j=\epsilon^2 B^{-1}w_j .
\]
These give the required decomposition, with
$|z_{>i,j}|^2/T^2+|e_j|^2/\epsilon^2=w_j^\top B^{-1}w_j$.
Since $Z_{ii}R_i=I$, the matrix of remaining vectors
annihilates $R_i$. Both further maps of these vectors
do so as well, proving the other equalities in \eqn{factor}.
Cauchy--Schwarz and $\sum\alpha_j\le1$ give the one-norm
estimate in \eqn{coefficients}, and $R_i=\Gamma Z_{ii}^\top$ gives
the entry estimate. Finally adding $T^2Y_iY_i^\top$
increases $\det B$ by the factor $\det(I+T^2\Sigma^2)$.
Telescope and use $\|Y_i\|_{\rm op}\le\sqrt q$ from \eqn{coefficients}.
Bounding the final operator by $\epsilon^2+kq T^2$ proves
\eqn{rank}.
\hfill$\square$

\section{Repairing cuts and ordering the interiors}\label{sec:periods}
Here we describe the deterministic part shared by two assignments.
Partition $[0,1]$ into equal periods of length $p=1/m$. A second
partition has a piece of length $p$ centered at every interior cut
$t_k=kp$, and an initial and a final half piece. For $m=1$ we skip
the second partition. Assign the entries preliminarily to these
pieces by the marks of Lemma~\ref{lem:support}, including a right
endpoint in its piece. At the cut $t_k$ the preceding pieces
will all be used, and only the piece centered there, denoted by
$B_k$, needs splitting. Place its selected part in period $k$ and
the rest in period $k+1$. The two outer pieces stay in the first
and last periods. These decisions are compatible at all cuts.

\begin{center}
\begin{tikzpicture}[x=2.35cm,y=1cm,font=\small]
\fill[black!9] (0,0) rectangle (1,.46);
\fill[black!14] (1,0) rectangle (2,.46);
\fill[black!9] (2,0) rectangle (3,.46);
\fill[black!14] (3,0) rectangle (4,.46);
\draw[black] (0,0) rectangle (4,.46);
\foreach \i in {1,2,3}{\draw[black] (\i,0)--(\i,.46);}
\foreach \i in {1,2,3,4}{\node at (\i-.5,.23) {$I_{\i}$};}
\fill[black!9] (0,1.1) rectangle (4,1.56);
\fill[black!22] (1.5,1.1) rectangle (2.5,1.56);
\draw[black] (0,1.1) rectangle (4,1.56);
\foreach \i in {.5,1.5,2.5,3.5}{\draw[black] (\i,1.1)--(\i,1.56);}
\foreach \i in {1,2,3}{\node at (\i,1.33) {$B_{\i}$};}
\draw[black,->,thick] (1.9,1.04)--(1.53,.54);
\draw[black,->,thick] (2.1,1.04)--(2.47,.54);
\draw[black,densely dashed] (2,1.07)--(2,-.13);
\node[below] at (2,-.09) {$t_2$};
\node[anchor=east] at (-.07,1.33) {Pieces};
\node[anchor=east] at (-.07,.23) {Periods};
\end{tikzpicture}

\small\parbox{.94\linewidth}{At $t_2$ only the split of $B_2$ affects
the cumulative sum. By $t_3$ both halves of $B_2$ have been read.}
\end{center}

\subsection{The correction at a cut}\label{sec:cut}
For column coordinates $z_j$ and cumulative target $F(t)$, let $a$
be the sum over the pieces strictly before $B_k$ and let
$T_k=\sum_{j\in B_k}z_jz_j^\top$. If $T_k$ is invertible, the
fractional split
\begin{equation}\label{eq:repair}
 \Delta=F(t_k)-a-\tfrac12\sum_{j\in B_k}z_j,\qquad
 \xi_j=\tfrac12+z_j^\top T_k^{-1}\Delta
\end{equation}
satisfies $a+\sum_{j\in B_k}\xi_jz_j=F(t_k)$. The same identity holds
with any right inverse of the matrix of columns on the piece in place
of the indicated inverse map. We will check the range $[0,1]$
when applying it. In zero dimension use halves. Round the centers
by Proposition~\ref{prop:local}. The current error at the cut equals
the error of this one rounding since the earlier pieces are used
in full. There is no sum over cuts.

\subsection{Interpolation inside a period}\label{sec:interior}
Let $A_-,A_+$ be the actual cumulative errors at the ends $u,u+p$
of one period and $S_0$ the sum of its $a$ assigned columns. For
$a>0$ mark them in a chosen order at relative positions within
$1/(10a)$ of $(j-1/2)/a$. At time $t=u+\theta p$ the number $l$
read has $|l-a\theta|\le2$. The error is identically
\begin{equation}\label{eq:interior}
 \begin{aligned}
 &(1-\theta)A_-+\theta A_+
      +\left(\sum_{\text{first }l}z_j-\frac la S_0\right)
      +\left(\frac la-\theta\right)S_0\\
 &\hspace{20mm}+(1-\theta)F(u)+\theta F(u+p)-F(t).
 \end{aligned}
\end{equation}
Indeed the actual cumulative sum at the right end is that at the
left end plus $S_0$. For $a=0$ omit the two terms involving $l$.
The count term is at most twice a mean column in absolute multiplier.
If the period is split into parts with their own orders and marks,
sum the centered and count terms over those parts. The endpoint
and target interpolation terms occur only once.

Whenever a mesh of spacing $h$ is specified, use the law at the
nearest node to a cut for its rounding, and the one nearest the
period midpoint for its interior order. For $p\le h/6$ or $h=1$
each of these laws has the weight guarantee of Section~\ref{sec:hats}
throughout the period. Marks can be fixed for each possible
occupancy before the orders or laws are known.

\section{Tracking with a fixed reference law}\label{sec:prior}
We first solve a local problem at arbitrary length. It will be used
only near selected boundaries of the final construction. The same
marks must work against all comparison laws. Representatives may
be chosen separately after the law is known.

\begin{proposition}[One reference law]\label{prop:prior}
Assume $\Lambda$ is positive definite on $K$, including the case
$K=0$.
Use \eqn{extended} in $K\subseteq H\subseteq F$, with $q=\dim H-\dim K$,
$Q=2+q$, $2q\le b^6 d$ and $d^{-1/32}\le b\le1$. Take any
finite list $v_1,\ldots,v_n\in H$ of $\|\cdot\|_*$-norm at most one, any
rows $a_{pj}$ bounded by one, and arbitrary profiles $q_j$
as in \eqn{support}, strengthening the bound on its sum to
$10^{-9}Q^{-100000}$. Include counting as the first auxiliary
row. For a fixed prior $\nu$ there are distinct marks in $(0,1)$
such that at all $t$, with $d_j(t)=\mathbf1_{t_j\le t}-q_j(t)$,
\begin{equation}\label{eq:prior}
 \begin{gathered}
 \left|\sum_j d_j(t)a_{pj}\right|\le Q^{C_0}p^{12},\\
 \text{for each law }\mu\text{ there is a representative }e
     \text{ of }\sum_j d_j(t)v_j\bmod K\text{ with}\\
 \|e\|_\Lambda\le Q^{C_0},\qquad
 |(m(\mu)-m(\nu))\cdot Ve|
 \le \frac{C^{1+\log^*Q}}{\sqrt d}\,
                       \mathcal C_b(H,K;\nu,\mu).
 \end{gathered}
\end{equation}
The constants are absolute. For any fixed finite forbidden set and $n>0$, the marks can be chosen
outside it from finite sets independent of the law and profiles, with
mutual and endpoint separation at least $Q^{-C_0}/n$.
\end{proposition}

\subsection{Induction and reduction to a symmetric law}
The empty list is immediate, so take $n>0$. Fix $C_0=10^9$.
Write $A(q)$ for a sufficient factor in place of $C^{1+\log^*Q}$
in \eqn{prior}. We bound it after deriving the recursion.
At rank zero take $e=0$ and use Lemma~\ref{lem:support} for the rows
and the choice of marks.
For bounded positive rank apply Lemma~\ref{lem:support} with the
coordinates of \eqn{basis} at radius one immediately after the
count, shifting the prescribed rows. The lift by $S$ has norm at
most $C(2+q)^{15}$, and \eqn{one} after rescaling proves the claim
since $\mathcal I_b\le\cC_b$ at positive rank. The fixed terminal
cells in Section~\ref{sec:profiles} give the required spacing by
taking one point near the middle of each equal subdivision.
There are at most $20002$ columns per such cell and its length is
at least $1/(2n)$. One may choose points in the middle half avoiding
the prescribed set for each possible occupancy. This starts the
induction below any fixed sufficiently large threshold. The constant
on the mean test may depend on that absolute threshold.

We can first work with a \emph{symmetric reference law}
$\nu_0$, obtained by averaging $\nu$ with its sign reversal
$\bar\nu$. It has mean zero. In fact for another law $\mu$
use $(\mu+\bar\nu)/2$ as the terminal law in the symmetric
version. Its mean is $(m(\mu)-m(\nu))/2$. Moreover
\begin{equation}\label{eq:sym}
 \mathcal E(\nu_0,(\mu+\bar\nu)/2)\le\mathcal E(\nu,\mu).
\end{equation}
On each signed coordinate the velocity in the integral
remainder is halved and each argument along the new segment
is at least half the old one and at least two. For
$x\ge2$, $y\ge\max(2,x/2)$,
$\phi''(y)\le4\phi''(x)$, since
$2(1+\log 2/(1+\log 2))^2<4$. The drop is unchanged.
This proves the reduction, with a factor two in the bound.
We use a symmetric reference only for the current call.
The induction hypothesis at smaller dimensions allows
arbitrary reference laws.

\subsection{Enlarging the coefficient space}\label{sec:lists}

Use maximum determinant coordinates on $H/K$ for the norm of
Section~\ref{sec:output}. Write $S$ for the linear lift of the basis with
$\|Sx\|_*\le\sqrt q |x|_2$. Use Section~\ref{sec:groups} on the resulting
columns $x_j$ with
\[
 P=q^{10},\qquad\epsilon=q^{-10000},\qquad T=q^{100000}.
\]
Make the following change. Use $10^{10}$ lists cyclically in
the extraction from largest to smallest, starting in the
first list. Each use of \eqn{design} is on \emph{all} remaining columns,
but uses in $Y_+$ only the already extracted groups of its
own list. Thus \eqn{factor}--\eqn{rank} hold separately on each list,
and the size decreases by a factor at least $q^8$ at every
extraction, including between lists. Consequently successive
sizes within one list have ratio at least $q^{10^{10}}$,
with room for a factor two. By \eqn{rank} each list has at most
$2q$ positive dimensions in total. Coalesce consecutive
zero-rank groups of the same list, keeping their original
coefficients on the later positive-rank groups and their
errors. This does not affect any positive-rank inverse and
increases any one size by at most a factor two relative to
the largest group in that run. The number of groups per
list is at most $4q+1$. Number them within the list from
smallest to largest.

Fix one list. Put $k=\sum_i r_i$, and on
$\widehat H=K\oplus\mathbb R^k$ put
\begin{equation}\label{eq:augmented}
 \Phi(w,z)=w+S Yz,\qquad
 \widehat V=V\Phi,\qquad
 \|(w,z)\|_{\widehat\Lambda}^2
      =\|\Phi(w,z)\|_\Lambda^2+q^{-4}T^{-2}|z|_2^2.
\end{equation}
Use the flag $\widehat H_i=K\oplus\mathbb R^{\sum_{l\ge i}r_l}$
with earlier blocks zero, ending at $K$. Its first $\Gamma$
is at most the original one at $H$ by \eqn{extended} and the last
is unchanged. Hence its full cost in \eqn{cost} is at most twice
the original cost, including the ranks. For a column of
group $i$ use the lift $(v_j-Sx_j,z_j)$ in $\widehat H_i$.
Its image is $v_j-Se_j$ by \eqn{factor}, where here $e_j$ denotes
the column of $E$. By \eqn{coefficients} this lift has both output and
seminorm bounded by two. A vector in the new space of
seminorm at most $A$ has coefficient norm at most $q^2 T A$.
These statements do not need $Y$ to have independent columns.

\subsection{Controls and the choice of periods}\label{sec:periodcontrols}

Use periodic piecewise affine controls $c_i$ on the coefficient space, with mesh
$h_i$ the smallest dyadic spacing at least $q^{10^9}/n_i$,
capped at one. A nodal action has coefficient norm at most
$q^{10^7}$ on blocks $i$ and later. In group $i$ use the
modified cumulative targets
\begin{equation}\label{eq:action}
 \widetilde q_j(t)=q_j(t)+
    \left[R_i\sum_{l\le i}(c_{l,i}(t)-c_{l,i}(0))\right]_j .
\end{equation}
Here $c_{l,i}$ denotes block $i$ of action $l$, and the
subscript $j$ on the right is local to group $i$. By \eqn{factor}
these changes implement precisely the sum of the changes
of the coefficients, with no contribution on $E$.
The new masks are columns of $R_i$ read as rows, divided
by $q^{12}/n_i$, with functions multiplied by that factor.
Their Lipschitz constants are at most $q^{-9\cdot10^8}$
and their oscillations at most $q^{10^7+16}/n_i$ by the
mesh ratios and \eqn{coefficients}. They are absent in a zero group.
Formula \eqn{oscillation} with support $n_i$ thus allows them to be
added in \eqn{support}. Give the $r_i$ new masks the initial
indices and shift the old indices by $r_i$. In particular
the total change in slope from one is at most $q^{-90000}$.

For $r_i>0$ divide the time interval into periods of dyadic
spacing $p$ just above $q^{1000}/n_i$, capped at one.
Use Section~\ref{sec:support} for the preliminary assignment at the
half-period cuts of Section~\ref{sec:periods}. In addition to counts
use the rows of $Z_{ii}$, their pair products, the other
rows of $Z$ and the rows of $E$, normalized to entry bound
one, then all the prescribed auxiliary rows. There are
at most $10q^2$ rows preceding the prescribed ones.
Thus weights of the form $p'^{12}$ at an auxiliary index
$p'$ cost at most $q^{30}p'^{12}$, increasing the absolute
dimension threshold. On the first rows use the same bound
$q^{30}$ after normalization.

At an internal period boundary the surrounding full piece
has unnormalized second moment on $Z_{ii}$ at least
$q^{970}I$. Indeed the entire group satisfies
$Z_{ii}R_i=I$, $\|R_i\|_{\rm op}^2\le P/n_i$ by
$R_i=\Gamma^{1/2}V$ in Section~\ref{sec:svd} (with $V$ there the
singular vectors), so its second moment dominates
$(n_i/P)I$. Use \eqn{action} and the two endpoint estimates,
costing less than $q^{40}$ in operator norm. The desired
change to the half split has length at most $q^{40}$.
The affine part interpolates exactly, the nonlinear term
costs at most $4q^{1000}\cdot q^{-90000}\cdot2\sqrt q$,
and the preliminary errors satisfy the displayed bounds.
Thus \eqn{repair} on the $Z_{ii}$ rows gives valid centers.
Use Section~\ref{sec:short} for the endpoint rounding of the indicated
lifts modulo $\widehat H_{i+1}$, including count error
bounded by an absolute constant. Use the nearest prior
as in Section~\ref{sec:interior}. Full pieces have
sizes within $2q^{40}$ of $n_i p$ and half pieces within
$2q^{40}$ of $n_i p/2$. The actual periods have between
$q^{1000}/4$ and $6q^{1000}$ entries when $p<1$.
For $p=1$ there are no internal cuts and at most
$2q^{1000}$ entries.
Indeed the displacement of any center from one half is at most
$2\sqrt q\, q^{-970}q^{40}$, so a rounded half differs from half
the piece size by at most $q^{80}$ for large $q$. Combining two
adjacent halves, or an outer piece and a half, gives the occupancy
bounds. At every cut the local rank $r_i\le2q\le b^6d$ and the
length is at most $6q^{1000}$. This is within the length range of
Proposition~\ref{prop:local} for large $q$.

Order the period with the prior nearest its midpoint. Put
$R(q)=L_{2q}^{12}$. If $r_i>R(q)$, use Proposition~\ref{prop:local}
since $\lceil\log_2(2+6q^{1000})\rceil\le 2000r_i^{1/12}$.
At $1\le r_i\le R(q)$ subtract the mean of
the actual period's lifts and divide by four. The
resulting inputs have norm at most one in $\widehat H_i$,
with zero total. Apply \eqn{prior} inductively at dimension
$r_i$ on $\widehat H_i/\widehat H_{i+1}$ with uniform
profiles and the \emph{same} $b$. Indeed $2r_i\le b^6d$
for sufficiently large $q$. Read the order off the
marks and forget those marks. Because the centered
total is zero, its prefix error uses no conversion
from time to count. After restoring the scale, the
seminorm bound is $4(2+r_i)^{C_0}\le q^{400000}$ by
increasing the starting threshold. Thus at both ranks
a centered prefix has a representative for each
comparison, with this seminorm bound and a mean test bounded by
$C A_*/\sqrt d$ times \eqn{cost}, where
$A_*=1+\max_{1\le r\le R(q)} A(r)$.
Use the nearly uniform
marks of Section~\ref{sec:interior} within each period. The interpolation
\eqn{interior} now holds on the current coefficient block with
$F=Z_{ii}\widetilde q$. The count term is bounded by
twice a mean lift and the nonlinear term is a combination
of the same lifts of one-norm at most
$4q^{1000}q^{-90000}$. Apply \eqn{one} after scaling these
combinations to the unit ball. For their images on a positive
current block \eqn{individual} is bounded by \eqn{cost}.
For $r_i=0$ simply use the marks from Section~\ref{sec:support},
including all auxiliary rows as above. This needs no
estimate on the current block.

For all groups, the raw residual against $\widetilde q$
on the normalized additional rows is bounded by
$q^{1020}p'^{12}$. Indeed at most two whole adjacent
pieces are involved at a cut and they have the stated
size bounds. This applies also for a single period, or
directly by \eqn{rows} in a zero group. This rough bound on
the $E$ rows is the reason for using the smaller
$\epsilon$ in \eqn{factor}.

\subsection{Tests on the reply tables}\label{sec:tests}

For a group write $\eta_i(t)$ for the sum on its $Z$ columns
of actual indicators less $\widetilde q_j(t)$. This table is
supported on blocks $i$ and later. Its raw norm is at most
$q^{102000}$ by Section~\ref{sec:periodcontrols}, also for a zero group with
later components. The continuous part has Lipschitz constant
at most $n_i q^{100010}$. Jumps are individual columns.
For each group's candidate marks we can require separation
through that group of at least $q^{-6000}/n_i$ from one
another and from the endpoints. Indeed in a positive group
there are at most $36 q^{2000}$ candidates per period and
the permitted neighborhoods have length at least $c/n_i$.
In a zero group the last cells in Section~\ref{sec:profiles} have length
between $1/(2n_i)$ and $1/n_i$, with a bounded number of
candidates in the interior. Choose the candidates for all
possible occupancies in the intervals of Section~\ref{sec:interior}.
In fact choose them in order of increasing group cardinality
\emph{across all lists}. Each earlier group supplies at most
$Cq^{2000}$ candidates in an interval of length $O(1/n_i)$.
This follows from the period length and the number per period,
or the bounded occupancies of terminal cells at zero rank. There
are at most $10^{10}(4q+1)$ groups. The excluded neighborhoods of
radius $q^{-6000}/n_i$ thus leave room, including for the candidates
already chosen in the present period. In a single period the same
claim follows from its bound on occupancy. This also permits avoiding
any fixed finite set. In particular the required within-list
spacing holds and the final spacing is at least $Q^{-C_0}/n$.

\paragraph{The terminal allowance.}
For $z\in\R^d$ put
$N(z)=\sup_{w\in K,\ \|w\|_\Lambda\le1}|z\cdot Vw|$.
This is a continuous seminorm since $\Lambda$ is positive definite
on $K$. If a lift $x$ satisfies $|z\cdot Vx|\le B+P_0N(z)$ with
$B,P_0\ge0$, change it on $K$ by a vector of seminorm at most $P_0$
to reduce the bound to $B$. Indeed the achievable corrections fill
the interval $[-P_0N(z),P_0N(z)]$ by compactness, symmetry and
convexity. We shall obtain this allowance for the final law of the
game. The term involving $N$ will not be needed in the statement
of the proposition.

Fix a nonempty finite family $\mathcal M$ of terminal laws $\mu$
closed under sign reversal. Let $\mathcal T$ consist of all candidate
marks, endpoints and mesh nodes, together with a grid of spacing
less than $1/(10n)$. Identify one with zero for periodic tables.
Take a strategy as in Section~\ref{sec:games}, with a choice of the control $c_i$
after the first $i-1$ recorded replies. For a time $\tau$ and law
$\mu$ the payoff is
\begin{equation}\label{eq:allowance}
 \begin{aligned}
 &m(\mu)\cdot VSY\sum_i\big(c_i(\tau)+\eta_i(\tau)\big)\\
 &\hspace{8mm}-\frac{C_1 A_*}{\sqrt d}\cC_b(H,K;\nu_0,\mu)
           -q^{5\cdot10^6}N(m(\mu)).
 \end{aligned}
\end{equation}
Here $C_1$ is a sufficiently large absolute constant. The replies
record the chosen marks and finite approximations to the tables
$\eta_i$ on this time set. Include zero in each net and record
zero itself at the origin in every table. For fixed data choose the
net tolerances in the indicated norm balls so that the
sum of the resulting errors after $VSY$ is at most $1/(100\sqrt d)$
in maximum norm, uniformly on the time set.

For a law $\rho$ on histories, times and terminal laws draw $J_i$ at spacing
$h_i$ by Section~\ref{sec:hats}, abbreviating the spacing subscript
by the stage index, and put $J_{m+1}=\tau$ for $m$ groups.
At each stage prescribe $\nu_i=\E[\mu\mid J_i,\text{earlier replies}]$
at the nodes, using $\nu_0$ at zero mass. Put $\nu_{m+1}=\mu$,
$M_i=m(\nu_i)$ and
\[
 b'_i=|(VSY_{\ge i})^\top M_i|_2,\qquad b'_{m+1}=0,
\]
where $Y_{\ge i}$ uses the blocks from $i$ onwards. By \eqn{node}
the minimized expectation is that of \eqn{allowance} with the
controls removed, minus $q^{10^7}\sum_i\E b'_i$. This is continuous
and concave on the full simplex before restricting the replies.
The penalties in \eqn{allowance} are unchanged by sign reversal
because $\nu_0$ is symmetric.

\paragraph{Reply tests.}
For clarity, the projection estimate for a table term
$x$ supported from $i$ on, tested at $X=J_{i+1}$ and
with nearest prior $\lambda$, is as follows. If $(w,z')$
represents it modulo $\widehat H_{i+1}$ with
$\widehat\Lambda$-norm at most $q^{400010}$, then
\[
 |z'|_2\le q^{500012},\quad
 \|w\|_\Lambda\le q^{500020},\quad
                       (x-z')_{i}=0 .
\]
The second bound uses $\|SY\|_{2\to *}\le 2q^2$ by
\eqn{coefficients} and $k\le2q$. Consequently for any comparison law
$\mu$, $z=m(\mu)-m(\lambda)$ we obtain
\begin{equation}\label{eq:projectprior}
 \begin{split}
 |z\cdot V S Y x|
   \le {}& |z\cdot\widehat V(w,z')|\\
          &+q^{600000}(|(V S Y_{>i})^\top z|_2+N(z)) .
 \end{split}
\end{equation}
Here take $|x|_2\le q^{200000}$, which suffices also for
the individual terms using the raw period sizes. For example
at a period boundary take the \emph{whole} rounding error
in $Z$ of the second split. Its current block has the
required value by \eqn{repair}. Indeed,
$VSYx-\widehat V(w,z')=VSY_{>i}(x-z')_{>i}-Vw$,
which also proves \eqn{projectprior}. Any difference on later blocks
between the actual table and the sum of the terms of \eqn{interior}
is charged directly at $J_{i+1}$ using $q^{200000}b_{i+1}'$.
For a zero-rank group the entire table uses this last comparison.
For the first term in \eqn{projectprior} use the local \eqn{cost} in the new
space, multiplied by $C A_*/\sqrt d$.
For the count and nonlinear errors the sampled node itself
can be used as reference, since the estimates for a single
input need no choice of order. A zero quotient simply uses
the zero representative.

The raw bound $|x|_2\le q^{200000}$ is part of the test on each
of these terms. It controls the pairing with the starting mean
even when only a quotient estimate is available for the difference
of means.

At the prefix ending with reply $i$, fix one exact witness table
within net tolerance of the record. Use this same table for both
variation and decomposition at all tested points and for every
continuation of the prefix. It has the raw bound above, vanishes
at zero and is supported on the stated suffix. On an arc
subtract the signed sum of its recorded column jumps and bound the
remaining change by the stated Lipschitz constant times arc length.
Only comparisons on the finite time set are needed. At every point
of the next mesh (all test points for the last group) require the
decomposition just described. Two weighted rounding terms and one
centered prefix have their prescribed priors and bounded
representatives for every comparison as in \eqn{projectprior}. The remaining
current block is given by a combination of bounded one-norm of the
group columns. The residual on later blocks has the raw bound
$q^{200000}$. Use a fixed convention at a cut. With the table and
its decomposition fixed, only the representatives may vary with
the comparison law, as allowed also by the induction hypothesis.

Let $\mathcal H_{\mathrm{adm}}(\rho)$ consist of the complete reply
histories passing these tests at every prefix under the prescriptions
from $\rho$. In Lemma~\ref{lem:game} take
\[
 D(\rho)=\mathcal H_{\mathrm{adm}}(\rho)\times\mathcal T\times\mathcal M .
\]
Thus every admissible history is tested at every time in $\mathcal T$
against every law in $\mathcal M$. The tests on a history use only
the replies and prescriptions. Actual assignments supply witnesses
for any controls, so this product is nonempty.

For a law satisfying \eqn{consistent}, pass to the limit at each
positive-mass prefix using one positive-mass continuation.
The conditional laws converge at all positive-mass nodes.
Prescriptions at other nodes and witnesses have convergent
subsequences by finite dimensional compactness. In particular
$\widehat\Lambda$ is positive definite by \eqn{augmented} and the assumption
on $K$. The existence of a representative satisfying the tests is
closed for each comparison by compactness. Intersect these closed
conditions on the common table and decomposition over all comparison
laws. A nearest prescribed node tested at $J_{i+1}$ on a positive
atom has positive mass by the weight bound in Section~\ref{sec:hats}.
Thus no prescription at a null node enters the estimate.

\subsection{The coarse test and the delayed jump}\label{sec:delay}
Put $B_0=\E\cC_b(H,K;\nu_0,\mu)$ and $N_0=\E N(m(\mu))$.
First use $X=J_{i+1}$ for the exact witness table. Its value is
known at that stage, so the expected pairing uses $M_{i+1}$.
For each term subtract its starting mean $m(\lambda)$, at cost
at most $q^{200010}|(VSY_{\ge i})^\top m(\lambda)|_2$.
In \eqn{projectprior} the end projection of the difference of means costs at
most $b'_{i+1}+|(VSY_{\ge i})^\top m(\lambda)|_2$, and its
$N$-value is at most $N(M_{i+1})+N(m(\lambda))$.
For each nonnegative cost involving the chosen $\lambda$, pass to
the sampled law $\nu_i$ at expense of a factor three, as proved
in Section~\ref{sec:hats}. For the bounded combinations take
$\lambda=\nu_i$ directly. In this case the identity splitting
off the starting mean is pointwise in the entry sample, after
conditioning the table pairing at $J_{i+1}$. For zero current rank use the end
projection alone. Apply \eqn{filtration} with \eqn{cost} along the enlarged
flag, using \eqn{augmented} at its ends. Conditional Jensen gives
$\E N(M_i)\le N_0$. Since $m\le4q+1$, we have
\begin{equation}\label{eq:coarse}
 \E\sum_i M_{i+1}\cdot VSY\eta_i(J_{i+1})
 \le C A_* B_0/\sqrt d+
        q^{650000}\left(\sum_i\E b'_i+N_0\right).
\end{equation}

For $i<m$ let $\sigma_i$ be the first $j>i$ through $m$ for
which the closed circular neighborhood of radius $h_j$ about $J_j$
contains no mark of group $i$. Use $m+1$ if there is none and set
$\sigma_m=m+1$. These are stopping times relative to the histories
and nodes revealed in order. We have
$h_{i+1}\le2q^{10^9-10^{10}}/n_i$ by the within-list separation
of sizes. Hence at stage $j$ the neighborhood contains at most one
mark from all groups earlier than $j$, by their mutual spacing.
Among the intervals $[i,\sigma_i)$ at most one with $i<j$ remains
open at $j$. Greedy coloring at starts, freeing a color at its end,
gives two disjoint lists, with decisions known at their starts.

All finer nodes and $\tau$ lie within the bracketing radius at
each stage. The difference $\eta_i(J_{\sigma_i})-\eta_i(J_{i+1})$
is known at the stop and equals a single signed column or zero
up to an error at most $2n_iq^{100010}h_{i+1}$. The difference
$\eta_i(\tau)-\eta_i(J_{\sigma_i})$ is bounded by the same error,
since there is no mark in the neighborhood at the stop, or the
time has been disclosed exactly. The sum of all such continuous
errors has Euclidean norm at most $q^{-10^6}$. Only bracketing
relative to each individual node was used.

Test the signed column at the stop, subtract $M_i$, and apply
\eqn{projectprior} from $\widehat H_i$ to $\widehat H_{\sigma_i}$ with the
single-input lift of the original column and the sampled prior.
If the quotient is zero, only the projection is needed. Otherwise
$\mathcal I_b\le\cC_b$. On each disjoint list use the stopped
form of \eqn{filtration}. The starting and ending projections cost at most
$q^{610000}(b'_i+b'_{\sigma_i})$ per term, and the analogous
seminorm costs use $N(M_i)+N(M_{\sigma_i})$. The latter have
expectations at most $2N_0$. This also follows at stops by
conditioning the terminal law.

The total continuous error has image under $SY$ of norm at most
one in $\|\cdot\|_*$. For any such vector $x\in H$ apply
\eqn{one} on $H/K$ with prior $\nu_0$. The representative differs
from $x$ by a vector in $K$ of bounded seminorm. Hence, pointwise,
\begin{equation}\label{eq:residual}
 |m(\mu)\cdot Vx|
   \le C\cC_b(H,K;\nu_0,\mu)/\sqrt d+C N(m(\mu)).
\end{equation}
Combining this with \eqn{coarse} gives the same estimate at $\tau$
with $q^{700000}$ replacing $q^{650000}$ and an enlarged absolute
constant. Net errors are absorbed by increasing $C_1$ since
$B_0\ge q$. The negative nodal terms and the two allowances in
\eqn{allowance} now give a nonpositive dual value. Lemma~\ref{lem:game}
with slack $1/\sqrt d$ supplies a prescription and a strategy.

\subsection{Realization}\label{sec:realization}

By \eqn{factor} and \eqn{action}, the actual tracking error on
the original quotient is the image by $Y$ of
$\sum_i(c_i(t)+\eta_i(t)-c_i(0))$, plus the $E$-row
error from the assignment against $\widetilde q$.
The latter has quotient norm less than one by
$ER=0$, \eqn{coefficients} and the raw additional rows in Section~\ref{sec:periodcontrols}.
Indeed the normalized row errors cost at most $q^{1020}$ per
group, and restoring $2\sqrt q\,\epsilon$, summing the groups
and applying \eqn{basis} still costs less than one.
Use \eqn{allowance} on this same history with $\mu$ and its sign
reversal at the test time and at zero, where the recorded tables
vanish exactly. By \eqn{residual} for the $E$ error the
actual quotient error $x$ satisfies
\[
 |m(\mu)\cdot VSx|
   \le C A_*\cC_b(H,K;\nu_0,\mu)/\sqrt d+
                   q^{6\cdot10^6}N(m(\mu)).
\]
Apply the terminal allowance argument to change the lift on $K$.
The bound on its seminorm is polynomial in $q$, by \eqn{coefficients}, the
action bounds and the norm bound on $S$. The prescribed
auxiliary rows in \eqn{prior} also have polynomial error times
$p^{12}$, since \eqn{action} changes each row in total by at
most $2(4q+1)^2 q^{10^7}$ by the one-norm in \eqn{coefficients}.

At an untested time use the preceding test and the single-input
estimate on the intervening target change, whose one-norm is less
than one by the grid spacing and \eqn{support}. There are only finitely many
possible marked assignments, independently of the terminal family.
If none worked for all laws, choose one failing law and time for
each assignment, add the sign reversals, and use the result just
proved for this finite family. This contradiction gives the
simultaneous assertion.
Undo \eqn{sym} and add the bounded number of lists. All
seminorm and auxiliary bounds fit the fixed $C_0$. In fact, even after summing, the
implemented action changes and
the allowance for $N$ are bounded by $q^{2\cdot10^7}$
for large $q$, including the raw lift by $S Y$.
We may take $A(q)=C_2 A_*$ above the fixed threshold, with the
number of lists included in the absolute $C_2$. Since
$R(R(q))\le\log_2 q$ eventually, every chain of recursive calls
has at most $2\log^*q+O(1)$ steps. Thus $A(q)\le C^{1+\log^*Q}$
after enlarging $C$, proving \eqn{prior}.
\hfill$\square$

\section{Bands of groups and the rank budget}\label{sec:bands}
A direct iteration of the argument of Proposition~\ref{prop:prior}
throughout the tree would multiply the preceding estimate by an
absolute constant at each step. The depth can grow without bound. To avoid this we order
a high-rank band by Proposition~\ref{prop:local}, and pass a small
band intact to the next subdivision. We will use \eqn{prior} only for
the part of the order left unresolved near a boundary.

A group has a size parameter and a rank, the number of its
correction coordinates. A bin collects comparable size parameters.
We group consecutive bins into windows and then into bands. A band
is the unit at which the controller chooses a new correction.
At a node of the subdivision tree, $q$ is its incoming quotient
dimension. The ambient output dimension $d$ never changes.

\subsection{Scales and two classes of columns}\label{sec:scales}

For a sufficiently large dimension $q$ use the following
parameters. They remain fixed throughout a subdivision at that
dimension, including on its short lists. Write $C_0$ for an
absolute exponent large enough for \eqn{prior}, increased to cover
the polynomial spacings discussed below. Fix $A>10^6(1+C_0)$.
Put
\begin{equation}\label{eq:parameters}
 \begin{gathered}
 L=\lceil\log_2(2q)\rceil,\quad T=2^{L^4},\quad M=2^{L^8},
 \quad W=L^{256},\quad B=L^{4000},\\
              D(q)=2^{L^{300}},\quad
              P=M^2,\quad\epsilon=q^{-A}.
\end{gathered}
\end{equation}
Constants in the choice of the large absolute starting
dimension can depend on $A$. The separations used here are
asymptotic. For every fixed positive $C$,
\begin{equation}\label{eq:hierarchy}
 q^C=o(T),\quad T^C=o(M),\quad M^{CW}=o(D(q)),\quad
     \sup_{1\le r\le 2B}D(r)^C=o(q).
\end{equation}
For the last inequality use $(O(\log L))^{300}=o(L)$, with
the same definition of $D$ at small dimensions. Also
$2B<q^{1/4}$ for sufficiently large $q$.

Allow at most two classes of columns, of arbitrary sizes.
In the extraction of Section~\ref{sec:trim} take the larger \emph{remaining}
class, using all its remaining columns for that extraction
and using all previously extracted groups from \emph{both}
classes in $Y_+$. Break ties arbitrarily. From now on $n_i$
denotes the size of the selected class \emph{before trimming}
and $m_i$ the number of columns retained in group $i$.
Thus $R_i$ has $m_i$ rows and $r_i$ columns, and $X_i$ and
the block column $Z_{\cdot i}$ each have $m_i$ columns.
By Section~\ref{sec:trim}, $(1-M^{-3/2})n_i\le m_i\le n_i$
for large $q$. The next parameter in the same class is at
most $M^{-3/2}n_i$. Across both classes the parameters are
nonincreasing in extraction order, though the $m_i$ need not be.
In increasing order of the parameters (reverse extraction
order), \eqn{factor} holds, with ties kept in that order. In \eqn{coefficients}
one may use $4\sqrt q\,P/n_i$ as the entry bound and
$P/n_i$ as the bound on $\|R_i\|_{\rm op}^2$ by \eqn{design}.
Formula \eqn{rank} is unchanged. In particular
\begin{equation}\label{eq:ranktree}
 k=\sum r_i\le q(1+C_A L^{-3}).
\end{equation}
Here $C_A$ depends only on $A$.

An initial segment of this increasing list may be set aside.
On the remaining list the identities hold with the \emph{same}
matrices on its groups. Before collecting the groups into
bands, coalesce each consecutive run of zero ranks separately
by class, retaining the largest parameter in that class in
the run. Place each coalesced group at the position of its
retained parameter in reverse extraction order, keeping that
order also for ties. No positive rank is crossed, and every
column keeps its old error and later coefficients. Each resulting
group has $n_i/2\le m_i\le 2n_i$, and the total
number of groups is at most $3k+2$. The sum of the sizes of
all groups with parameter at most $N$ is at most $4N$,
also before coalescing. These claims follow by the geometric
series in each class. In particular, before removing any initial segment, if a class has at most
$N$ columns, all groups containing that class have parameter
at most $N$.

\subsection{Windows, bands and time meshes}\label{sec:windows}

Give group $i$ the bin index $j_i=\lfloor\log_M n_i\rfloor$.
Put windows $[a,a+W)$ on the integer line with starts
congruent to a fixed offset modulo $W$. Choose the offset
so that the total rank within the union of
$[a-1200,a+1200)$ over these starts is at most
$2400 k/W$. Such an offset exists by averaging, including
when $k=0$. Discard empty windows. Keep each window of
rank at least $B$ as a band by itself. In each run of
remaining windows, greedily merge consecutive windows
until the total rank first reaches $B$ and then start
afresh, keeping any nonempty remainder. Allow one further
prescribed break \emph{between windows}, for example between
the windows containing any bin up to $\lfloor\log_M N\rfloor$
and the rest. Equivalently perform the merging on each side
of that break. Call the single original windows of rank at
least $B$ large bands and the merged bands small, even when
a merged band attains $B$.

There are at most $C(1+q/B)$ bands, and each small band has
rank less than $2B$. Indeed all but at most one band per run
have rank at least $B$ and the number of runs is at most the
number of large bands plus two. This includes runs of rank
zero. There is \emph{no bound} on the ratio of the sizes in a
small band. For an extra break as just described, the union
of all bands meeting the indicated class has total size
at most $4M^{W+1}N$, since their last possible bin is at
most $\lfloor\log_M N\rfloor+W$.

Write $a$ for the first window start of a band and $e$ for
the first window start of the next band if there is one.
All group parameters in the band are at least $M^a$, and
the number $n$ of columns in it is at most $4M^e$ when $e$ exists.
For a large band it is at most $4M^{a+W}$. Define dyadic
spacings, using $[x]_1=\min(1,x)$,
\begin{equation}\label{eq:meshes}
 \begin{array}{ll}
 h_a=[M^{1000-a}]_1,& \lambda_a=[M^{600-a}]_1,\\
 h_e=[M^{1000-e}]_1,& s_e=M^{-100-e}.
 \end{array}
\end{equation}
Here $a$ may be negative for the first band and $e>0$.
We use $h_a$ for a control on all blocks from the band
onwards, and $s_e$ for a control just on blocks in bins
$j\ge e+1200$. These latter blocks have $n_i s_e\ge M^{1100}$.
The smaller $\lambda_a$ is reserved for a correction
within the band. If $h_a<1$ then $h_e/h_a\le M^{-W}$.
In all cases $s_e/h_e\le M^{-100}$ and $n s_e\le4M^{-100}$.
The next exit spacing, if present, is much smaller than
$s_e$ since consecutive starts differ by at least $W$.
For the last band take the test time itself as the exit
and use no $s_e$.

At a nonfinal band distinguish the fast columns, those with
$j_i\ge e-1200$, and the slow columns, all the others.
The latter have total number $n_s$ with
$n_s h_e\le4M^{-200}$. The rank from the beginning of the
fast part up to (and excluding) bin $e+1200$ is at most
the rank in the indicated window about $e$. Hence the sum
over all these intervals is at most $2400 k/W$. There is
no small-rank requirement on the slow part. The estimates
hold if entire bins are empty and when $h_e=1$.

\subsection{Sums over subdivisions}\label{sec:counting}

A descending tree may now be formed by subdividing the
positive small bands above an absolute dimension threshold,
leaving all the large bands and bounded ranks terminal.
Use a root dimension $d$ and a child dimension equal to the
rank of its band. The sum of the ranks of any antichain
is at most $2d$, including terminal bands. Indeed along any
chain of internal nodes the $L$'s decrease by at least a
factor two, by \eqn{hierarchy}. Thus the product of the factors of
\eqn{ranktree} is at most two by increasing the absolute threshold.
To see the antichain assertion, split a mass $d$ at each
node proportionally to the ranks, using \eqn{ranktree} to bound
the ratio of rank to mass successively. Missing mass can
just be left unused. Equivalently divide each rank by the
product of all its ancestor factors before summing it.

In a class $2^l\le q<2^{l+1}$ of internal nodes these nodes
are an antichain. With $b_l=(1+l)^{-4}$, the estimates give
\begin{equation}\label{eq:classes}
 \begin{split}
 \sum_{\rm class}\#\{\text{bands}\}&\le C d/(1+l)^{4000},\\
 \sum_{\rm class}\sum_e
     \operatorname{rank}[e-1200,e+1200)&\le C d/(1+l)^{256}.
 \end{split}
\end{equation}
Thus the second sum is at most $b_l^6d/2$ and
$b_l\ge d^{-1/32}$, for a sufficiently high starting
dimension. Here $e$ ranges only over internal band boundaries.
Also for every fixed $C$ and $q$ in this class,
$C^{1+\log^*(2q)}\le 1+l$ eventually. For instance the first
three binary logarithms followed by halving give
$\log^*(2q)=O(1+\log\log(2+l))$. In particular \eqn{classes}
can pay for the factor in \eqn{prior} on the indicated short
rank intervals by \eqn{selected}, provided they are used in a bounded
number of disjoint lists. These counting statements alone
make no assumption about the construction of a joint game.

\section{Controls and the assignment at large rank}\label{sec:large}

Fix a subdivision as in Section~\ref{sec:bands} and use \eqn{augmented}. Throughout
Sections~\ref{sec:large}--\ref{sec:finish} we write $Z_j$ for a \emph{full} column of the
coefficient matrix. The error matrix with entries divided by
$2\sqrt q\,\epsilon$ will be denoted by $E^0$. Denote the
coefficient suffix starting at bin $a$ by $U_a$. Put
$H_a=K\oplus U_a$ with the data of \eqn{augmented}. In a last band
use $U_e=0$ and $H_e=K$. A current block means $U_a\ominus U_e$,
including all primitive blocks of this band. Kernels of output
maps are allowed. For the physical tests the individual inputs
in $H_a$ are the lifts of Section~\ref{sec:lists}, that is,
\[
 \widehat v_j=(v_j-Sx_j,Z_j).
\]
Their output differs from the given output by $-VS E_j$,
and their seminorm is at most the old one plus
$2q\epsilon+4q^{-3/2}$, by \eqn{coefficients} and \eqn{augmented}. We may use
a fixed absolute bound on these input norms, also at
successive subdivisions. To be precise, one can take
maximum determinant coordinates for the ball of radius
two of $\|\cdot\|_*$ on each quotient, with lifts of
norm at most two. This gives the coordinate length
$\sqrt q$ and $\|S\|_{2\to *}\le2\sqrt q$. In this
convention use $4q\epsilon$ in the preceding error and
seminorm estimates. Starting with unit inputs the
increments along a descending chain sum to less than
one, by \eqn{hierarchy} and the large starting threshold. Below
we use this convention.

Suppose that on the incoming list the functions of \eqn{support}
satisfy the stronger requirement
\begin{equation}\label{eq:incoming}
 \sum_l(4l)^{24}c_l\le D(q)^{-100}.
\end{equation}
We use uniform incoming profiles at the root. Auxiliary
rows of absolute value at most one may be required at
every call, with count at the first position. In particular
a parent may request its own normalized error rows.

\subsection{Implementing the actions}\label{sec:implement}

At each band start include a periodic, piecewise affine
control on $U_a$ at spacing $h_a$, with each nodal Euclidean
norm at most $T^{100}$. At each internal boundary $e$ also
include such a control on $U_{e+1200}$ at spacing $s_e$.
Always implement the difference from the value at zero.
The second action will be chosen after the preceding band.
At a band, all the earlier actions on its blocks are known.
Use $R_i$ as in \eqn{action} on the blocks they affect, with the
following exception for a large band. This exception ensures
that each list used at a large rank has just one upper
bound on the frequencies of the changes of rate.

Suppose a large band starts at $a$ and there is a preceding
boundary there. In each of its groups of bin at least
$a+1200$ split the columns into two parts. The first list
takes all unsplit groups and the first parts, the second
takes the other parts. In either part use $R_i'=2R_i$
restricted to it. On unsplit groups use $R_i'=R_i$.
Only the action at spacing $s_a$ acts by the second list.
All the other actions use the first. In particular earlier
actions of the second kind from boundaries \emph{before} $a$
have mesh at least $h_a$, by the gaps of $W$ bins.
If there is no preceding boundary use only the first list
without splitting. This convention is for large bands
only. Small bands implement every action by \eqn{action} on
the whole indicated group.

Here and below a split into parts can be fixed in advance.
For clarity, in each group impose the count and the products
of every column of $R_i$, divided by
$\rho_i=4\sqrt q M^2/n_i$, with the rows of
$Z/(4T\sqrt q)$ and $E^0$. Use a fractional half and round
as in Section~\ref{sec:rowround}. There are at most $20q^2$ rows and the
error on each is at most $q^{40}$ for large $q$. The same
holds for the complementary part. Each split group has
$n_i\ge M^{a+1200}$, and $a>0$ at such a boundary, so both
parts have size between $n_i/4$ and $2n_i$. For a list
write $R'$ for the block matrix of its maps, with columns
indexed by the blocks available in it, and $I'$ for their
inclusion in all the coefficient coordinates. Then
\begin{equation}\label{eq:implement}
 \|Z R'-I'\|_{\rm op}+\|E^0 R'\|_{\rm op}\le M^{-1100},
        \qquad \|R'_i u\|_1\le 2 |u|_2 .
\end{equation}
In these products the left matrices are restricted to the
list. Indeed the error in each split entry of either product
is at most $8q^{40}T\sqrt q\,\rho_i$. Unsplit blocks have
zero error. When no split is used \eqn{implement} is exact with zero
on its first right side. Thus implementing the actions has
error less than $M^{-1000}$ in coefficient and normalized
error coordinates, even after summing over all actions.
The total effect on arbitrary unnormalized scalar tests
of entries bounded by one is at most $T^{104}$ by the
one-norm bound.

Denote the resulting profiles by $\widetilde q_j$. The
added masks can be normalized by $2\rho_i$ and given the
first indices, summing the actions on a given block first.
There are at most $4q$ new masks on the whole subdivision.
For a nonconstant action with spacing $h$ acting on a group,
$n_i h\ge M^{1000}$ by \eqn{meshes}. Hence the Lipschitz bounds
for the normalized mask functions are at most $M^{-990}$,
and support size times oscillation at most $M^4$, by \eqn{hierarchy}.
Equations \eqn{support}--\eqn{oscillation}, with the old indices shifted by
at most $4q$, now give
\begin{equation}\label{eq:slopes}
 \sum_l (4l)^{24}\widetilde c_l\le M^{-200}.
\end{equation}
In particular all slopes differ from one by at most
$M^{-200}$. On the band the added functions are affine
between $h_e$ nodes when there is a next band, by dyadic
nesting. The list split is unnecessary for this last fact.

\subsection{An empirical inverse at a cut}\label{sec:empirical}

Consider a large band. For the first list take period
$p=[M^{100-a}]_1$, for the second take $p=M^{-200-a}$.
Thus the relevant proper periods have $p/h\le M^{-100}$
for every nonconstant action on that list. When $h_a<1$
each period has length less than $h_a/6$. At $h_a=1$
the nearest prior always has weight one. In a proper
period $n_i p\ge M^{100}$ on each group of the list.
In either list the product of its total cardinality with
$p$ is at most $4M^{W+100}$, by \eqn{meshes} and the large
band condition. This includes a single period.

Make a preliminary assignment against $\widetilde q$
using \eqn{support} at the half-period cuts of Section~\ref{sec:periods}.
Besides counts include
\begin{itemize}
\item the rows of $Z/(4T\sqrt q)$ and $E^0$,
\item the normalized columns of $R_i'$ extended by zero off
  their group, their absolute values and their products
  with the preceding matrix rows,
\item then all requested auxiliary rows.
\end{itemize}

Use $2\rho_i$ as the normalizer of $R_i'$. Include
individual group counts in this initial set as well.
The at most $100q^2$ initial rows have errors at most
$q^{40}$, and an auxiliary row with original index $j$
has error at most $q^{40}j^{12}$. In this section the
same bounds suffice after increasing the absolute
threshold.

At any internal period boundary let $J$ be its surrounding
full piece of length $p$, and let $\mathcal J$ be the
columns preliminarily assigned there. Write $Z_c$ for the
current rows indexed by the blocks available in the list.
For the second list, all earlier current rows vanish on
its columns by \eqn{factor}. With restriction of both matrices to
the indicated columns, put
\[
 A_J=p^{-1} Z_c|_{\mathcal J}\, R'|_{\mathcal J}.
\]
Then
\begin{equation}\label{eq:empirical}
 \|A_J-I\|_{\rm op}+
 \|p^{-1}E^0|_{\mathcal J}\,R'|_{\mathcal J}\|_{\rm op}
          \le M^{-80},\qquad
              p^{-1}\|R'|_{\mathcal J}\|_{2\to1}\le q^3 .
\end{equation}
Indeed the two preliminary endpoint errors on each product,
after division by $p$, cost at most
$16q^{40} T\sqrt q\,\rho_i/p$ per entry. This is at most
$M^{-90}$. Replacing each profile increment divided by $p$
by one costs at most $8T\sqrt q\,M^{-200}$ by \eqn{slopes} and
the one-norm estimate of \eqn{implement}. Apply \eqn{implement} and sum in
operator norm. For the last estimate use the absolute
values and bound each column sum after division by $p$ by
three. This proves \eqn{empirical}. These comparisons use the
individual supports of the inverse, even if the sizes of
two groups in the band differ by many powers of $M$.

Write $\Delta$ for the difference in \eqn{repair} on the rows
$Z_c$, with target $Z_c\widetilde q(t)$. Then
$|\Delta|_2\le T^3$. For the two preliminary ends this
follows from the initial rows. The interpolation defect
for the incoming profiles on this piece costs at most
$C T\sqrt q\,M^{W+100}D(q)^{-100}$ by \eqn{incoming}.
For a control which has a knot at the cut use the
one-norm estimate in \eqn{implement}, its nodal bound and $p/h\le
M^{-100}$. This costs at most $M^{-90}$ after summing.
This last estimate is needed even though every action
on the list is affine \emph{inside} each period.

Use the fractional choices on $\mathcal J$
\begin{equation}\label{eq:half}
 \xi=\tfrac12{\bf1}+p^{-1} R'|_{\mathcal J} A_J^{-1}\Delta .
\end{equation}
Each change from one half is at most
$4\rho_i T^3/p<M^{-90}$, and the total one-norm of the
changes is at most $T^4$. Their effect on the $E^0$ rows
is at most $M^{-70}$ in Euclidean norm by \eqn{empirical}. They
implement $\Delta$ exactly. In zero available dimension
use the half split. The initial and final endpoints are
prescribed exactly. When there is just one period \eqn{half}
is not used.

\subsection{Rounding and ordering}\label{sec:largeorder}

For both lists, and for the slow and fast parts of either list,
use the \emph{whole} band quotient $H_a/H_e$ with $b=1$. Its rank
satisfies
\[
 B\le s=\dim(H_a/H_e)\le k\le 2q\le 2d .
\]
Indeed \eqn{ranktree} bounds $k$, and $q=d$ at the root while
\eqn{hierarchy} gives $q<d^{1/4}$ at every proper descendant.
Thus $s\le 2b^6d$ even when the inputs in one part span only
a proper subspace of the quotient.

Use the endpoint assertion of Proposition~\ref{prop:local} for \eqn{half} on
the actual $\widehat v_j$ modulo $H_e$ in $H_a$. Take the
law prescribed at the nearest $h_a$ node, with the history
at entry to the band. Use the counts, the initial matrix
rows of Section~\ref{sec:empirical} and the requested rows as auxiliary
tests. The current coefficients of the cumulative error
at this cut equal those of this rounding error. This
uses \eqn{half} and the fact that every earlier piece is used
in full. Thus there is just one endpoint error, even if
there have been very many periods.

The normalized $E^0$ errors at the cut are at most
$q^{50}$ per row. Indeed the preliminary errors interpolate,
the nonaffine defect has the bound of Section~\ref{sec:empirical} with
the normalized rows, \eqn{half} has negligible effect, and the
rounding has the auxiliary bound of Proposition~\ref{prop:local}. The full
raw coefficient errors are at most $T^7$ in norm, and
the remaining auxiliary errors are at most $T^7 j^{12}$,
by the same argument with the one-norm bound $T^4$.
Every proper period has occupancy between one quarter
and four times the product of $p$ and the list size by
\eqn{slopes}, differencing the count bounds and using $n_i p\ge
M^{100}$. A single period has the exact list size.

Apply Proposition~\ref{prop:local} inside each period for every centered
prefix, with prior nearest the midpoint. Every list used at a cut
or in the interior has length $N\le 20M^{W+100}$. Thus
$\lceil\log_2(2+N)\rceil\le L^{270}\le(2+\log_2(2d))^{270}$.
Since $s\ge B=L^{4000}$, we also have $L^{270}\le 2000s^{1/12}$.

Place the ordered columns at nearly equal times as in
Section~\ref{sec:interior}. For subsequent use we can keep a bounded
count of \emph{slow} marks in any interval of length $h_e$.
Do the interior ordering separately for the slow and
fast parts in each list and give each of the two orders
its own equally spaced times in the period. Use a
perturbation of at most one tenth the spacing. For a
part of size $m$ in the whole list, the occupancy in
a proper period is at most $4mp$ if nonzero, by summing
its group counts and the bounds at the cuts. Indeed
each such group in the list has size at least $n_i/4$,
$n_i p\ge M^{100}$, and each group count has error at
most $T^7$. A single period needs no estimate. This
gives spacing at least $1/(10m)$ within a part, also
across periods by the margins at their ends. In particular
$n_s h_e\le4M^{-200}$ gives the stated bounded count.
The at most four sets of marks can be made mutually
separated and separated from the two endpoints by
$c/n$, with $c>0$ absolute, by choosing within the
allowed perturbations, since each set has spacing
at least $1/(10n)$ and the same order of end margins.
All choices may be made from finite sets depending
only on sizes and periods.

In \eqn{interior} keep the two weighted endpoint errors per list,
and use the centered error and the bounded count times
a mean separately on each of the two parts of the period.
The added profiles are affine throughout that period,
and the incoming interpolation error has one-norm less
than $M^{-90}$ by \eqn{incoming}. Thus at each time, modulo $H_e$,
the coefficient error has the following description.

\begin{itemize}
\item There are at most eight terms with prescribed prior at a
  nearest node, counting the two cuts and the two interiors
  in each list. Each has the representative estimate \eqn{cost}
  at $b=1$ times $C/\sqrt d$ and seminorm at most $C\sqrt q$.
  Each prior has interpolation weight at least $1/3$ at
  that time.
\item The rest is a bounded sum of individual inputs or
  combinations of bounded one-norm, to which \eqn{individual} applies
  with any prior. Only the images of these vectors on the
  current coefficient blocks have to agree.
\end{itemize}

The normalized $E^0$ errors for the entire band are at
most $q^{100}$ per row at all times. The full raw $Z$
errors are at most $T^{10}$ in Euclidean norm and the
auxiliary errors are at most $T^{10}j^{12}$. These are
errors against $\widetilde q$. They follow from the cut
estimates and \eqn{interior}, using the simultaneous auxiliary
bound of Proposition~\ref{prop:local} with
$\sqrt{\log(2+20M^{W+100})}\le C L^{135}$. This is why
the large size of a period does not enter the exponent
needed in the approximation $\epsilon$.

\section{Small bands and the time between tests}\label{sec:small}

We give the remaining assignment rules first. The laws can be
prescribed at the appropriate histories of a single game. No
existence assertion for a strategy is used in these rules.

At every dimension above the starting threshold we use the
same \eqn{parameters} and \eqn{incoming}, with its own value of $q$. A call can
request any finite number of auxiliary rows with entries of
absolute value at most one, including the counting row first.
It can also distinguish one subset of the columns. The
following are the rough bounds that will be preserved at a
call of size $n$ and positive dimension $q$.

\begin{enumerate}
\item Against its incoming profiles, the absolute errors on
   auxiliary row $j$ are at most $T^{150} j^{12}$ at all times.
\item For $n>0$, all final marks, including the margins to zero
   and one, have spacing at least $T^{-40}/n$.
\item If the distinguished subset has size $m$, its count on
   every closed interval of length $w$ with $mw\le D(q)^{-1}$
   is at most an absolute constant.
\end{enumerate}

The absolute threshold for using a direct assignment can be
very large, but is fixed. For dimensions up to this threshold
use Section~\ref{sec:support} directly. Take the distinguished counting row
second, then the determinant coordinates of \eqn{basis} and the
prescribed auxiliary rows, preserving the first counting row.
Use the radius-two convention of Section~\ref{sec:large}. This proves
the rough bounds. More explicitly the row errors in the proof
of \eqn{support} cost at most $2^{12}\cdot 30004$ times the twelfth
power of the index before its even-odd enlargement. The
spacing follows from the last cells of Section~\ref{sec:discard}, which
have at most $30004$ entries and length at least $1/(2n)$.
One may use the midpoints of their equal subdivisions. The
distinguished count has absolute error bounded by a fixed
constant. The whole quotient error has a lift of norm
$C(2+q)^{15}$ by the determinant coordinates. At bounded
dimension use this as a bounded multiple of one input.
Rank zero needs just the auxiliary tests, with zero
quotient error. We omit empty lists altogether.

\subsection{Clipping the slow end before a subdivision}\label{sec:clip}

On a small band of a parent of dimension $q$ let its positive
rank be $r<2B$. The child is on $H_a/H_e$, and has as inputs
the $\widehat v_j$ of this band. If $r$ is bounded as above,
apply the direct assignment with profiles $\widetilde q$
and no further subdivision. The same convention covers zero
rank. Otherwise, compute the child extraction \eqn{factor} with the
parameters at $r$, using the two classes given by the parent's
slow and fast columns of this band. At a last band we may
use a single class. The following preliminary operation is
done by the \emph{parent}. It will let us sample the times in
nondecreasing order of precision down the entire tree.

If $h_a=1$, keep the entire child extraction. Otherwise
discard from that extraction the initial segment with
size parameters less than $M^{-50}/\lambda_a$, before
coalescing zero groups. Call these discarded items the set
$F$ and put $m_F=|F|$. By Section~\ref{sec:scales},
\begin{equation}\label{eq:clipped}
 m_F\lambda_a\le 4M^{-50}.
\end{equation}
The other items retain their child matrices without change.
On this remaining child list the first spacing of \eqn{meshes}
at dimension $r$ is at most $h_a$. Indeed if $N$ is its
smallest parameter, that spacing is at most
$M(r)^{1001+W(r)}/N$, where arguments on parameters specify
their dimension. For $h_a<1$ this is at most
$M^{51}\lambda_a\le h_a$, by \eqn{hierarchy}. When the remaining
distinguished class has $m>0$ items, take the extra break in
Section~\ref{sec:windows} with $N=2m$. Indeed every retained group of that
class has size at least half its parameter, even when some
smaller groups of the same class have been removed. Omit the break
for $m=0$. If nothing remains, omit the child and retain only the
correction described below.
All these choices, including every extraction, can be fixed
before any controls are used.

Assign $F$ by Section~\ref{sec:support} against $\widetilde q$. Use the
count first and the parent's slow count second, followed
by the rows of $Z/(4T\sqrt q)$, $E^0$ and the other
requested rows. Write
\[
 z_F(t)=\sum_{j\in F}
                (\mathbf1_{t_j\le t}-\widetilde q_j(t)) Z_j.
\]
Then $|z_F(t)|_2\le T^3$ and the errors on $E^0$ are at
most $q^{30}$. Use $I_h$ for periodic linear interpolation
on a dyadic mesh of spacing $h$ including zero, and $\Pi_c$
for selection of the current coefficient blocks. Set
\begin{equation}\label{eq:reassign}
 u(t)=\Pi_c I_{\lambda_a} z_F(t),\qquad
       q'_j(t)=\widetilde q_j(t)-(R_i u_i(t))_j\quad(j\notin F).
\end{equation}
Here $R_i$ is the \emph{parent} matrix on primitive group $i$
of the band. The profiles are on remaining columns of that
band only. No implementation on $F$ is required. We take
$u=0$ when nothing was discarded.

These new masks satisfy \eqn{incoming} in the child. For nonzero
$u$ we have $n_i\lambda_a\ge M^{600}$ and the functions
vanish at zero and one. Their Lipschitz constants after
normalization as in Section~\ref{sec:implement} are at most $M^{-590}$,
and the support sizes times oscillations are at most $M^4$.
Equations \eqn{oscillation}, \eqn{slopes} and \eqn{hierarchy} give the claim, also
after shifting earlier indices. This uses the whole group
sizes as support bounds even on a sublist. The effect
omitted on the columns of $F$ has coefficient and normalized
error norm at most
\begin{equation}\label{eq:omitted}
 m_F\max_i(4\sqrt q M^2/n_i)\,T^3\,
                              (4T\sqrt q+\sqrt q)<M^{-500}
\end{equation}
by \eqn{clipped}. In particular \eqn{reassign} has negligible effect on
$E^0$ since $ER=0$. On other normalized rows it costs at
most $T^5$ by the one-norm estimate. Only columns in $F$
are omitted. Any primitive group entirely in $F$ has rank
zero, since for a positive group we would have
$m_i\lambda_a\ge M^{600}/2>m_F\lambda_a$.

In current coordinates the sum of the two assignments,
tested at any time $x$ against $\widetilde q$, equals
the child error against $q'$ plus
\begin{equation}\label{eq:clipping}
 \Pi_c(z_F(x)-I_{\lambda_a}z_F(x))+\Pi_c Z|_F R|_F u(x).
\end{equation}
The sign of the last term follows by subtracting the
implementation on the retained columns. The first term
comes from a combination of bounded one-norm of actual
columns. Indeed each cell of length $\lambda_a$ has bounded
occupancy of $F$ by \eqn{clipped} and the count test. The target
increments in the cell have total one-norm at most
$2m_F\lambda_a$. The second term has the same description
by the estimate before multiplication by $Z$ in \eqn{omitted}.
Thus \eqn{clipping} costs a bounded number of single inputs \emph{for
the whole band}. This step does not replace the subgame
on the retained columns by a single-prior order.

\subsection{Bounds for the preliminary assignment}\label{sec:prelim}

Call the preliminary band error $\eta^0(t)$ in full $Z$
coordinates, always against $\widetilde q$. For a large
band we use Section~\ref{sec:large}, for a small band Section~\ref{sec:clip}
with the child assignment completed on its remaining
list. For a small band require as child auxiliary rows
the count, then $Z/(4T\sqrt q)$, $E^0$, and the parent's
prescribed auxiliary rows. The child's distinguished
subset consists of the remaining slow columns. In the
direct case use the same extra rows. If both parts in
Section~\ref{sec:clip} occur, keep the two sets of marks separately
at this point. Using the induction bounds, uniformly in $t$,
\begin{equation}\label{eq:raw}
 \begin{split}
        |\eta^0(t)|_2&\le T^{12},\\
 \text{absolute error per row of }E^0&\le q^{110},\\
 \text{absolute error on auxiliary row }j&\le T^{12} j^{12}.
 \end{split}
\end{equation}
For example $T(r)^{150}(5q+j)^{12}\le q^{20}j^{12}$ by
\eqn{hierarchy}, before restoring the scale of $Z$. For the error rows use the stronger bound \eqn{omitted}. Only preliminary
errors relative to the specified profiles enter \eqn{raw}.

For a band of $n$ items there is a bounded number
of preliminary marks on any interval of length
$T^{-1}/n$. This follows from the spacing in Section~\ref{sec:largeorder},
or the child spacing and that of the direct assignment
on $F$, using $T(r)^{40}\le q$. At a nonfinal band, each
cell of length $h_e$ has at most a bounded number of
preliminary \emph{slow} marks. For a large band this was
shown in Section~\ref{sec:largeorder}. In the other case use
$n_s h_e\le4M^{-200}\le D(r)^{-1}$, the distinguished
subset test in the child and the second count in $F$.
The constant in the distinguished subset test itself
will be preserved directly, without adding constants
at successive levels.

\subsection{Filling in between two test times}\label{sec:fill}

The purpose of the next operation is to give the child
only the grid of spacing $h_e$ as its test times. On
the original time interval we must still assign actual
columns. The columns that could occur often between two
grid points belong to a short interval of the flag.
Proposition~\ref{prop:prior} gives separation at least
$(2+r)^{-C_0}/N$ for $N$ items of rank $r$ with uniform targets,
including the margins at zero and one. The candidate sets there
are independent of the prior.

At a nonfinal band put $f=e-1200$, $g=e+1200$. If
$n h_e<T^{-2}$ leave its marks alone for now. Otherwise
in each cell $(u,u+h_e]$ keep its assigned multiset of
fast columns and apply \eqn{prior} to them, using uniform
relative time $\theta=(t-u)/h_e$ and the pair
$H_f,H_g$. Use the lifts $\widehat v_j$, which belong
to $H_f$. Divide them by two for the unit bound in \eqn{prior} and
restore this factor afterwards. The prior is from the $h_a$ node nearest the
cell midpoint, with the history at entry to this band.
Its weight is at least $1/3$ for any $t$ in the cell.
Use $b_l$ of \eqn{classes} for $2^l\le q<2^{l+1}$. The rank
condition follows from \eqn{classes}. Include the rows of
$Z/(4T\sqrt q),E^0$ and the requested rows after the
count. In zero rank use the direct assignment with
these rows. Keep all slow marks in place. Use the
interval with the left endpoint excluded to allocate
any marks at a grid node. As usual the error is zero
at zero and one.

In a cell being refilled, the number $N$ of fast marks is at most
$2nh_e+2T^{12}$ by \eqn{raw}. Put $r_{\rm fast}=\dim(H_f/H_g)$.
For $N>0$ the spacing and both end margins after rescaling are at least
\[
 \begin{aligned}
 \frac{h_e(2+r_{\rm fast})^{-C_0}}{N}
 &\ge \frac1n\,\frac{(2+r_{\rm fast})^{-C_0}}{2+2T^{12}/(nh_e)}\\
 &\ge \frac1n\,\frac{T^{-1}}{2+2T^{14}}\ge \frac{T^{-18}}n .
 \end{aligned}
\]
Here $nh_e\ge T^{-2}$ and $(2+r_{\rm fast})^{C_0}\le T$ by
$r_{\rm fast}\le k\le2q$ and \eqn{hierarchy}. Together with the slow
marks there is a bounded number in any interval of length
$T^{-20}/n$. This is true also for an unchanged or last
band. Finally move each mark within $T^{-21}/n$ of its
present position, staying inside $(0,1)$, to arrange
separation at least $T^{-25}/n$ from earlier bands, other
marks just chosen in this band and both endpoints. Here
$n$ is the current band size. A preceding band has size
at most $8n$ by Section~\ref{sec:scales} and the bin order. Thus its
already perturbed marks in any such neighborhood number
at most a constant, by its bound before perturbation.
At most $C(1+q)$ times the forbidden width is lost, leaving
room by \eqn{hierarchy}. One can use a fixed finite grid with
spacing less than $T^{-40}/n$ to choose the positions.
This needs separation only from the \emph{realized} earlier
marks. It is allowed to cross a cell endpoint in this
last perturbation, since the change at any test time is
a bounded sum of individual columns. The construction
applies to the last band as well.

Let $\eta(t)$ now be the final band error against
$\widetilde q$. Put
\begin{equation}\label{eq:difference}
 R_a(t)=
       \begin{cases}
         \eta(t)-I_{h_e}\eta^0(t),&\text{nonfinal band},\\
         \eta(t)-\eta^0(t),&\text{last band}.
       \end{cases}
\end{equation}
Thus the coarse term always uses the \emph{preliminary}
table. For a nonfinal band put $z(t)=\sum_j\widetilde q_j(t)Z_j$,
summing over this band. On a cell the difference before the
last perturbation equals
\begin{equation}\label{eq:cell}
 \sum_{j\ {\rm in\ cell}}
         (\mathbf1_{t_j\le t}-\theta) Z_j
            +(1-\theta)z(u)+\theta z(u+h_e)-z(t).
\end{equation}
Use the positions after the fast assignment, with the
original cell memberships. The last three terms have
coefficient one-norm on the input columns at most
$4nh_e D(q)^{-100}<M^{-80}$. Indeed all added actions
are affine on this cell, and the incoming profiles have
\eqn{incoming}. Here $nh_e\le4M^{1000}$ even if this band spans
arbitrarily many empty windows.

The slow sum is a bounded combination by Section~\ref{sec:prelim}.
In the unchanged case all the marks in the cell have
bounded count. The fast sum otherwise has the \eqn{prior}
estimate modulo $H_g$, with current first space $H_f$.
Thus at every time $R_a$ is the sum of a bounded
combination of individual inputs in the band and one
term supported from $f$ on with that estimate. For the
last band there is just the bounded combination. These
statements concern coefficient images, so in taking
representatives one may add vectors of $K$. The
auxiliary tests of \eqn{prior} show that the fast term has
raw norm at most $T^3$ and that its absolute error
on each $E^0$ row is at most $q^{2C_0+40}$, enlarging
the threshold if necessary. The same estimates hold for
the bounded sums. In particular \eqn{raw} holds for the final
tables with $T^{14}$ and $q^{2C_0+120}$ as the respective
bounds, using $T^{14}j^{12}$ for the auxiliary rows.

There is a further useful variation bound. At a nonfinal
band the jumps of \eqn{difference} are at the final marks and each
is one column. On any oriented arc of the circle, subtract
the signed sum of the jumps crossed from the increment of
the table, using right-continuous values at both ends.
The coefficient norm of the remainder is at most the arc
length times
\begin{equation}\label{eq:variation}
 T^{15}(n+1/h_e).
\end{equation}
This follows from \eqn{slopes}, the bound on column lengths and
\eqn{raw} for the interpolated part. Endpoints of the time
interval have the same table value.

\subsection{Spacing and auxiliary row bounds}\label{sec:rough}

For an entire subdivision \eqn{implement}, \eqn{slopes}, \eqn{raw}--\eqn{cell}
and the one-norm bound on implemented controls give
the first rough bound at the start of Section~\ref{sec:small}, by
summing over at most $3k+2$ groups. The last movements
in Section~\ref{sec:fill} give the second, since every band size
is at most the total size. To prove the third, use the
additional window break of Section~\ref{sec:windows} with $N=2m$,
unless $m=0$. All marks of the distinguished subset
belong to bands of size at most $8M^{W+1}m$. Any two
of those marks have final separation at least
$T^{-25}/(8M^{W+1}m)>D(q)^{-1}/m$ by \eqn{hierarchy}. This proves
the count claim with one at an internal subdivision.
When used by a parent, this argument is on the list
remaining \emph{after} the deletion of $F$ by that parent.
Hence the bounded count on $F$ never has to be added
down a chain. These arguments prove all three rough
estimates inductively.

For later use, the residual against the incoming profiles
on $E$ for the whole subdivision has norm at most
$q^{-A/2}$, since $ER=0$ with only the error of \eqn{implement},
and $\|E_j\|_2\le2\sqrt q\,q^{-A}$. Conversely the
implementation of the controls in $Z$ is exact to within
$M^{-1000}$ by \eqn{implement}. In particular, after applying
$S$ or $SY$ respectively, the combined error in the
incoming space has norm less than one. The estimate
does not involve the length of the list.

\section{One game for all subdivisions}\label{sec:joint}

This section gives the algebra of the game and specifies
the information used in it. The key point is that \emph{the
coefficient of a child payoff is one}. The correction at a
parent does not require solving a new minimax problem with
a bound for the whole child as its input.

Take a root of sufficiently large dimension with $H=\mathbb R^d$, $K=0$, $V=I$, $\Lambda=0$
and uniform profiles on a finite input list. Use the
deterministic extraction tree of Sections~\ref{sec:bands}--\ref{sec:small}.
Hereafter a node of the tree is an internal subdivision.
We call the interpolation nodes mesh points. Direct and large bands are terminal. Use distinct
names for their current spaces even in case of equality.
At every node the data on the incoming pair $H,K$ and
all the enlarged spaces are fixed before the game. The
norm on $K$ induced by $\Lambda$ is positive definite. This is vacuous at the root and follows in each new
space by \eqn{augmented}, since its coefficient norm is penalized.
It is positive definite on the whole enlarged space as
well.

\subsection{A vector identity}\label{sec:identity}

At a node let
\[
 D_v(t)= S\sum_j(\mathbf1_{t_j\le t}-q_j(t))x_j\in H
\]
be the lifted quotient error against its incoming profiles.
Here $v$ indexes the node and $x_j$ are the radius-two
determinant coordinates. By \eqn{factor}, \eqn{implement} and
\eqn{raw}--\eqn{cell}, $\|D_v(t)\|_*\le T^{160}$. Indeed all
implemented controls together have coefficient norm
at most $T^{104}$, the sum of the final $\eta$ has norm
at most $T^{16}$, $\|Y\|_{\rm op}\le2q$ and
$\|S\|_{2\to *}\le2\sqrt q$.

At a band starting at $a$ write $I_a^+=I_{h_e}$ before
the next band and use the identity operator for the last.
For a terminal band let $w_a$ be its preliminary current
error embedded with zeros on the other blocks and on
$K$. Its tests are those of Section~\ref{sec:largeorder} or the direct
assignment. For an actual child let $w_a=D_{\rm child}$,
with values in $H_a$. Write $u_a^0$ for the vector in
current coefficients in \eqn{clipping}, embedded with zeros
elsewhere, using zero in the absence of clipping. In
both cases,
\begin{equation}\label{eq:child}
 (0,\eta^0_a)=w_a+u_a^0+y_a,\qquad y_a\in H_e,\qquad
                \|y_a\|_{\widehat\Lambda}\le T^{17}.
\end{equation}
For an actual child this is precisely the quotient
identity \eqn{clipping}. The child section agrees on the quotient,
and its other components stay in $H_e$. The bound follows
from \eqn{raw}, \eqn{augmented}, \eqn{hierarchy} and the child bound $T(r)^{160}$
on $w_a$ at rank $r$. For a direct band the current norm
is bounded by \eqn{raw}, including at zero rank. In \eqn{child}
the use of $y_a$ avoids any need to transport corrections
on later blocks through the child's inverse.

Write $\Phi(w,z)=w+SYz$ as in \eqn{augmented}. The identity at
the node is
\begin{equation}\label{eq:nodeidentity}
 \begin{split}
 D_v(t)={}&\sum_\alpha\Phi(0,c_\alpha(t)-c_\alpha(0))+d_v(t)\\
   &+\sum_a\Phi\left[
       I_a^+(w_a+u_a^0+y_a)(t)+(0,R_a(t))\right] ,\\
          &\hspace{12mm}\|d_v(t)\|_*\le1 .
 \end{split}
\end{equation}
Here $\alpha$ ranges over both kinds of controls at
this node, extended by zero on earlier blocks. The
last bound is the combined implementation and error
estimate at the end of Section~\ref{sec:rough}. To check the
identity, first use \eqn{factor} on the raw error against the
incoming profiles. In its $Z$ coordinates add and
subtract the implemented changes of profile \eqn{implement}.
Use \eqn{difference}, then \eqn{child}. This uses interpolation on
the preliminary error before the final movement of
marks. The maps on the output are exactly
$\widehat V=V\Phi$, with no operator norm factor on a
tested child. All tables appearing in \eqn{nodeidentity}, apart
from the unsubtracted actions, vanish at zero and one.

\subsection{Actions, replies and tests}\label{sec:actions}

Expand \eqn{nodeidentity} from the root by substituting the expansions
of the actual children for $w_a$. Keep every interpolation
operator on all the terms that were inside it. Define the
game vector $G(t)$ by using just $c_\alpha(t)$ in place
of $c_\alpha(t)-c_\alpha(0)$ in these expansions. Record reply vectors on finite nets and allow actions to range
over their full balls. The tests at the root are signed coordinates
$Z_*$ and a time $\tau$. The payoff is $Z_*\cdot G(\tau)$.
Because each interpolation preserves the value at zero,
the actual root discrepancy differs from
\begin{equation}\label{eq:subtract}
 G(t)-G(0)
\end{equation}
only by net errors. In particular there will be a single
subtraction at the root.

Use a finite time set $\mathcal T$ containing zero, the final candidate
times, all time mesh points and, if needed, the points used
for table comparisons. One can fix it independently of
actions and laws. All sizes, group memberships and periods
for a large band are fixed before play, except for the
choices among finitely many occupancies and assignments.
The split of Section~\ref{sec:implement} is fixed. In \eqn{prior} take the
finite sets of Section~\ref{sec:fill} over all possible cell lists.
The last perturbations use a fixed grid. Include the
finitely many possible times at all depths, and use zero
for one on the circle. For root length $n>0$ one can also
include a fixed grid of spacing at most $1/(2n)$.
This convention suffices for \eqn{subtract} at all tested times.
All the individual matrices and auxiliary data for the
calls, apart from the varying profiles, are fixed.

The stages are in the following chronological order.

\begin{enumerate}
\item At a band start take its control on $U_a$. Record
   the preceding reply history for its prescribed laws.
\item If the band has an actual child, play its whole
   subdivision now. Otherwise take a terminal reply.
   Complete the band reply with the tables in \eqn{child}
   other than an already substituted child, then \eqn{difference}
   with the chosen final marks. The band can use the
   laws from its recorded entry history, also in applying
   \eqn{prior}. The preliminary deletion and its assignment in
   \eqn{reassign} can be carried out privately before playing the
   child, since they require no later information.
\item At an internal boundary take the control on $U_{e+1200}$
   and proceed to the next band. There need be no reply
   between this control and the next band-start control.
   After the last band include the table $d_v$ and end
   this node. Use a dummy start or end on zero action
   spaces as necessary.
\end{enumerate}

A controller chooses nodal vectors in the closed balls
of Section~\ref{sec:implement} independently for each previous reply
history. No random sampled mesh point is supplied to the
controller. The prescribed laws are indexed by the entry
history and a mesh point. The payoff on a fixed history
is affine in all the actions. The response restrictions
used for this game can be imposed independently of those
actions. We give details since feasibility of a response
for a fixed set of controls alone would not justify the
separation argument.

\begin{itemize}
\item Require the bounds on $d_v,y_a$ and the stated support
  conditions. Require terminal $w_a$ to have the
  descriptions of Sections~\ref{sec:largeorder} and \ref{sec:small}, and $u_a^0$ the
  bounded-combination description in \eqn{clipping}. Require the
  raw bounds $\|\cdot\|_{\widehat\Lambda}\le T^{17}$ for
  these tables. A bounded combination means equality
  in the stated quotient to a combination of the given
  inputs of bounded one-norm. On direct terminals it
  suffices to have a lift of norm $C(2+r)^{15}$ in that
  quotient. At zero rank take zero current vector.
\item For \eqn{difference} require the two parts described after
  \eqn{cell}, with the raw coefficient bounds, the stated
  support, and the estimate of \eqn{prior} on the fast part.
  At a nonfinal band require \eqn{variation} with the actual
  choice of final marks and jumps from its columns.
  Require separation through this band from each other
  and the endpoints as obtained in Section~\ref{sec:fill}.
  At a final band require just the bounded combination
  and raw bounds. All descriptions need only hold at
  the finitely many tested times. The priors in all the
  estimates are those at the assigned entry mesh points,
  with the nearest-point rules already specified.
\item At the reply prefix where a table is recorded, require one
  exact witness table within net tolerance at all tested times.
  Use it for both variation and decomposition throughout that
  prefix's continuations. In particular \eqn{variation} holds
  exactly for the witness, so differences of recorded values
  incur at most twice the net tolerance. Both tables take the
  value zero at the origin. Fix the decomposition at each test
  point along with the table. Only the representatives may vary
  with the comparison law. Their seminorm balls are compact in
  the enlarged space. For each law, projecting out its representatives
  thus leaves a closed condition on the common data. Intersect
  these conditions over all comparison laws.
\end{itemize}

For a law $\rho$ on full histories with terminal tests, let
$\mathcal H_{\mathrm{adm}}(\rho)$ be the complete reply histories
satisfying these restrictions at every prefix with the prescriptions
from $\rho$ defined below. In Lemma~\ref{lem:game} we use
\[
 D(\rho)=\mathcal H_{\mathrm{adm}}(\rho)\times\mathcal T
                 \times\{\pm e_1,\ldots,\pm e_d\}.
\]
Every time and signed coordinate is available after each such
history, regardless of its mass under $\rho$. There is no equality
to a control among the restrictions.
We use \eqn{child} and \eqn{nodeidentity} solely to realize the replies. Sections~\ref{sec:large}--\ref{sec:small}
give actual permissible replies to any control strategy
with these prescriptions. Earlier marks entering the
spacing condition can be the actual ones recorded at
the completion of the earlier bands. All actual profiles,
preliminary choices and exact tables needed privately for
the subsequent assignments can be kept in realization.
The controller observes only the finite replies. The
finitely many possible sizes and finite-dimensional
bounds permit the tolerances to be chosen so that all
net errors in the payoff and \eqn{subtract} amount to less than
one in coordinate norm. For instance choose their sum
times one plus the maximum norm of any of the finitely
many composite output maps less than $1/4$ in compatible
Euclidean norms. None of these maps depends on the
actions. The proof of an upper estimate for an adversarial
reply can therefore use a nearby witness for each
recorded table, charging the net errors directly.

\subsection{Sampling and conditioning}\label{sec:sampling}

For a law on the finite histories, $\tau$ and $Z_*$,
draw dyadic nodes by the backwards periodic hats of
Section~\ref{sec:hats}, starting at $\tau$ and taking all the used
spacings from finest to coarsest. Denote a sample of
spacing $h$ by $J_h$, putting $J_0=\tau$ and using one draw for
each distinct spacing. The sampling
is independent of all the other data given $\tau$.
In particular \eqn{hats} identifies the result of an entire chain
of enclosing interpolations with one sampling step.

At a node let $h_*$ be the maximum of the spacings of
the enclosing interpolations in \eqn{nodeidentity}, initially zero.
Its test is $X=J_{h_*}$. Within it write
\begin{equation}\label{eq:samples}
 A_a=J_{\max(h_*,h_a)},\qquad
       Y_a=J_{\max(h_*,h_e)},\qquad
       P_a=J_{\max(h_*,s_e)} .
\end{equation}
At the last band use $Y_a=P_a=X$. A child has test
$Y_a$ and uses the corresponding maximum as its new
$h_*$. For a sampled point and indicated stage, use
the conditional law of $Z_*$ given that point and all
replies preceding the stage. At $A_a$ use the band
entry history. At $P_a$ use the history after this
band, at the control at $s_e$. At $Y_a$ use the
history at entry to the next band. At a last band
use the history at the end of the node, with the same
convention for both points. For all final bands ending
at a common time one can insert the final tables
$d_v$ successively. The end history for a child,
when used as interface with a parent, may include
all additional replies through the parent's completion
of that band, before the two next controls. If several
last bands end there, use this convention all the
way up to the first next control or the terminal
history. The stage at the root end reveals $Z_*$ and
$\tau$ as well. No intervening action is skipped by
this convention.

The incoming stage for a child is its parent's $A_a$.
The root incoming stage can be taken trivial. Write
$\nu$ for a conditional law, $m(\nu)$ for its mean.
At an entry prescribe these laws as the priors on the
nodes of mesh $h_a$, using any fixed law at zero mass.
Even if $h_*>h_a$, the sample $A_a$ is a point of
mesh $h_a$. At a control on a coefficient suffix $U$
write
\begin{equation}\label{eq:penalty}
 \beta_U(\nu)=|(V S Y|_U)^\top m(\nu)|_2 .
\end{equation}
In this formula $Y=XR$ is the coefficient synthesis
matrix of \eqn{factor}, and $V,S$ are at the current node.
Minimizing each nodal pairing in the separation of
Section~\ref{sec:separation} gives exactly the negative of
$T^{100}\mathbb E\beta_U(\nu)$ per control, by \eqn{hats}.
For an empty suffix this is zero. The laws used in
\eqn{penalty} are the ones just defined, regardless of the
additional conditioning used for estimates later.

The following table records the information used by the comparisons.
The last two rows have the same reply history at an internal
boundary, even though they generally sample different points.
The effective spacing is always at least $h_*$ by \eqn{samples}.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Point & Replies known & Suffix of the control\\
\midrule
$A_a$ & Before the band & $U_a$\\
$P_a$ & Through the band & $U_{e+1200}$\\
$Y_a$ & Before the next band & $U_e$\\
\bottomrule
\end{tabular}
\end{center}
For a last band both boundary points are $X$ with zero suffix.

\par\bigskip\noindent
\begin{minipage}{\linewidth}
\textbf{The order of disclosure.}
Number four parent bands chronologically. The first has a child
with two terminal bands, denoted by primes. The other three
parent bands are terminal. Each row gives a separate list.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
List & Samples in order of disclosure\\
\midrule
Primary & $A_1\to
  \underbrace{A'_1\to Y'_1\to A'_2\to Y'_2}_{\text{child in band 1}}
  \to Y_1\to A_2\to Y_2\to A_3\to Y_3\to A_4\to Y_4$\\[3pt]
Odd bands & $A_1\to P_1\to A_3\to P_3$\\
Even bands & $A_2\to P_2\to A_4\to P_4$\\
Delayed jumps & $A_1\to P_1\to P_2\to P_3\to P_4$\\
\bottomrule
\end{tabular}
\end{center}
Here $Y'_2=Y_1$ with the common end history described above,
$Y_i=A_{i+1}$ for $i<4$, and $P_4=Y_4=X$. The filtration of
each list retains the replies through the indicated stage and
\emph{only the samples seen so far in that list}, with the final
disclosure at the root. At an internal boundary we never pass
from $P_a$ to $Y_a$ in a list. The former may reveal a finer
point, so remembering it at $Y_a$ could change the conditional law.
\end{minipage}
\par\medskip

Three properties justify these orders and their use.

\begin{itemize}
\item Along any sequence of stages with increasing histories
  and nonincreasing effective spacings the corresponding
  laws are a martingale, including when earlier samples
  in this sequence are remembered. Given the current
  point, the preceding coarser points are drawn by the
  kernel of Section~\ref{sec:hats} independently of all data and
  finer points. At coinciding spacings they are equal.
\item The primary order has nonincreasing spacings by
  \eqn{clipped}--\eqn{reassign} at child entry and the maximum in
  \eqn{samples} at child exit. For either parity, if band $i+1$
  starts at $e$, band $i+2$ starts at or beyond $e+W$.
  Its entry spacing is at most $M^{1000-e-W}\le s_e$
  before taking the common maximum with $h_*$. Thus each
  $P_i$ can precede $A_{i+2}$. On the delayed-jump list
  the $s_e$ decrease by \eqn{meshes}, ending with disclosure of $X$.
\item At $Y_a$ for a terminal error, or $P_a$ for \eqn{cell},
  each chosen nearest prior has conditional probability
  at least $1/3$ of being the sampled entry point, given
  all original data and the finer samples down to that
  test. When the entry sampling is restricted by a
  coarser enclosing interpolation, the test point
  itself is then an entry point and is the chosen one.
  Thus in the expectation of a nonnegative charge
  involving that prescribed prior one may replace it
  by the sampled law at a cost of a factor three. This
  comparison applies only to the individual charge.
\end{itemize}

The last fact also ensures positive conditioning mass at
each relevant prescribed point of a positive atom in
\eqn{consistent}. Thus on taking the limit of permissible histories
the tests used at those points hold. For each positive-mass prefix
choose a positive-mass continuation and an approximating sequence
from \eqn{consistent} for that atom. Pass to a joint subsequence
for the table, its decompositions and any prescriptions at null
nodes on this prefix. The positive-mass prescriptions converge to
the actual conditional laws by continuity. The representative
bounds pass to the limit as in Section~\ref{sec:prior}. Every prescribed
point used by any other positive-mass continuation of the prefix
also has positive mass under the same limiting law. Its prescription
therefore has the same limit along the chosen sequence.
This gives a single table at the prefix for all such continuations,
including all differences in \eqn{variation}. The separation of recorded
marks uses the records themselves. This supplies the
needed consistency without an assumption of independence
between the selected priors and the order.

\section{Summing the tests}\label{sec:summing}

Fix a law satisfying \eqn{consistent} for the finite tests of Section~\ref{sec:joint}.
We estimate expected pairings before subtracting the control
penalties. Keep the local symbols $q,T,H,K,V$ of each node.
Conditional means are always in the original $d$ output
coordinates. We first separate the costs from the terms
that will be absorbed by the controls.

\subsection{The projection estimates}\label{sec:projection}

At a node set
\[
 N_K(z)=\sup_{w\in K,\ \|w\|_\Lambda\le1}|z\cdot Vw|,
 \qquad L_U(z)=|(VSY|_U)^\top z|_2 .
\]
Use the same definition of $N$ on spaces with the enlarged
data. On $H_U=K\oplus U$ one has
\begin{equation}\label{eq:suffix}
 N_{H_U}(z)\le q^2 T L_U(z)+
                            (1+4q^4 T)N_K(z).
\end{equation}
Indeed a vector $(w,y)$ of seminorm at most one there
has $|y|_2\le q^2 T$ and
$\|w\|_\Lambda\le 1+2\sqrt q\|Y\|_{\rm op}q^2 T$.
This includes $U=0$. Write $N_{H_v}$ for the incoming
whole space of node $v$ with the incoming data. This
is finite for all functionals below the root. At the root
$H_v=\R^d$, $V=I$ and $\Lambda=0$, so $N_{H_v}(z)=+\infty$
for every $z\ne0$.

Suppose a term $x$ is tested in $H_U/H_{U'}$,
$U'\subseteq U$, with raw seminorm at most $T^{18}$,
and a representative $x'$ of seminorm at most $T^{18}$.
If $\lambda$ is its chosen prior and $\mu$ the conditional
law at the end of the comparison, then
\begin{equation}\label{eq:projection}
 \begin{split}
  |m(\mu)\cdot\widehat V x|
     \le{}& |(m(\mu)-m(\lambda))\cdot\widehat V x'|\\
       &+T^{22}\{L_U(m(\lambda))+L_{U'}(m(\mu))
                    +N_K(m(\lambda))+N_K(m(\mu))\}.
 \end{split}
\end{equation}
Use the starting mean on $x'$ and the final one on $x-x'$
in \eqn{suffix}. One may enlarge the starting space and use the
same prior and starting control, or use a still earlier
control whose suffix contains $U$. In applying the
local estimates, a raw \emph{quotient} description suffices
for the first term. For example $(0,Z_j)$ may have
large seminorm, but it agrees modulo $K$ with the
bounded lift $\widehat v_j$. Where several terms have
known representatives but only their \emph{sum} is recorded,
apply the starting estimate to each representative and
the final estimate to the raw sum minus their sum.
The same upper bound, with a fixed multiplier, still
holds. This avoids a raw bound on the full vector
contributed by a long signed rounding.

All representatives here have the required size.
For \eqn{prior} this uses $(2+2q)^{C_0}\le T$ at sufficiently
large $q$, for large ranks use Proposition~\ref{prop:local}, and for
bounded ranks use Section~\ref{sec:small} followed by \eqn{individual} after
rescaling. The latter scale can be bounded by
$C(2+r)^{15}$ for rank $r$, which fits the seminorm
bounds. Its multiplier on the first term of \eqn{projection} can
be bounded by a fixed constant depending on the absolute
threshold. It is unnecessary to use that large constant
on the second line of \eqn{projection}. The term $y_a$ of \eqn{child}
is tested just at its end, by \eqn{suffix} on $H_e$. For
$d_v$, whose raw norm is at most one in the incoming
space, use \eqn{individual} there with respect to $H_v,K$, adding
\begin{equation}\label{eq:return}
 C \big\{N_{H_v}(m(\nu_{\rm in}))
                          +N_K(m(\nu_{\rm out}))\big\}.
\end{equation}
Here $\nu_{\rm in},\nu_{\rm out}$ refer to the incoming
and outgoing stages of this node. At the root omit both
endpoint terms in \eqn{return}. For the root $d_v$ alone,
use a fixed symmetric prior in \eqn{one}. Its zero mean
annuls the starting pairing. This is essential because the
trivial initial history need not give a zero mean, and
$N_{H_v}$ is infinite at any nonzero mean when $\Lambda=0$.
The final correction vanishes because $K=0$.
This test costs at most $Cd$ before the factor $1/\sqrt d$
by \eqn{pricemax} and the bound on $\cE$.

\subsection{A summation rule for different spaces}\label{sec:listsum}

We use ordered lists of stages with the martingale property
of Section~\ref{sec:sampling} and a price function $\Gamma_i$ at each stage.
It suffices that these functions satisfy \eqn{tangent}, have values
in $[0,Cd]$ at every law, and
\begin{equation}\label{eq:decrease}
 \Gamma_i(u)\ge\Gamma_{i+1}(u) \quad(u\ge1)
\quad\text{in every realization}.
\end{equation}
Each function must be known at its own stage. The functions
can come from different spaces in \eqn{extended}. In particular, in
passing through the tree from left to right, use the incoming
price, the prices at successive suffixes in the enlarged
space and the prices of the children inserted in their
respective intervals. Property \eqn{decrease} holds when entering
a node by the map $\Phi$ in \eqn{augmented}, since the output is preserved
and the seminorm only increases. On leaving a node the
price of its last space agrees identically with that of
the parent's next suffix. This also holds for a child
that used only a subset of its columns. No price change
is needed for interpolation. The rank parts are counted
separately.

For disjoint ordered intervals $[i,j)$ of such a list,
with stopping endpoints, one has
\begin{equation}\label{eq:summation}
 \mathbb E\sum_{[i,j)}
        \{\Gamma_i(\nu_i)-\Gamma_j(\nu_i)
                           +\mathcal E(\nu_i,\nu_j)\}\le Cd .
\end{equation}
Include the gaps as intervals and put $D_{ij}=\Gamma_i-\Gamma_j$.
For each realized pair, \eqn{decrease} and \eqn{tangent} allow the
reverse form of \eqn{lawchange}, giving
$D_{ij}(\nu_i)\le C\{D_{ij}(\nu_j)+\cE(\nu_i,\nu_j)\}$.
Keep the signs in the identity
\[
 D_{ij}(\nu_j)=\Gamma_i(\nu_i)-\Gamma_j(\nu_j)
                      +\Gamma_i(\nu_j)-\Gamma_i(\nu_i).
\]
The first difference telescopes over consecutive endpoints.
For the second, $\Gamma_i$ is known at $i$, so the linear term
in \eqn{tangent} has conditional expectation zero. Its expected
remainder is at most $C\E\cE(\nu_i,\nu_j)$. No knowledge of
$\Gamma_j$ at $i$ is needed. The entropy remainders telescope
in expectation as in \eqn{filtration}. Both totals are $O(d)$.
Discarding the nonnegative gap costs proves \eqn{summation} with the same
absolute constant for an arbitrarily long list. A
fixed number of lists costs an absolute factor. No
rank of any common ambient enlargement is involved.

We will use \eqn{summation} on the following lists.

\begin{itemize}
\item The primary list consists of the successive band
  entries and ends with all actual child lists inserted.
  Interfaces may be repeated with unchanged histories
  and identical prices. The terminal bands have disjoint
  intervals. Within any one dimension class of \eqn{classes},
  the nodes themselves have disjoint intervals, and so
  do all the band intervals in these nodes.
\item Within that class we may replace the portion of
  the primary list at each such node by $(A_a,P_a)$
  for alternating bands, with spaces $H_a,H_{e+1200}$
  at internal boundaries, using $K$ at the end of
  a last band. These pairs have the ordering in both
  histories and effective mesh precisions of Section~\ref{sec:sampling}. Their spaces are decreasing since $W>1200$.
  Gaps are allowed. A smaller drop beginning at $H_f$
  can be bounded by the one beginning at $H_a$ at the
  same law. For its rank part keep the smaller rank.
\item Another replacement on a class is the first band
  entry, then all the $P_a$ with their just specified
  suffixes. This is again a list satisfying \eqn{decrease}.
  The incoming and outgoing stages surrounding each
  replacement can be retained since all included
  stages are between them in histories and effective
  precision.
\end{itemize}

These are the primary, alternating and delayed-jump orders of
Section~\ref{sec:sampling}. Each replacement uses its own filtration.

\subsection{Terminal and interface terms}\label{sec:terminal}

At each node the linearity of \eqn{hats} lets us use its
test $X$. In the first part in brackets in \eqn{nodeidentity}
we therefore use $Y_a$. Each table value being tested
there is known at its corresponding band end. Its
expected pairing with $Z_*$ is the pairing with that
conditional mean in expectation. At an actual child
we expand $w_a$ further with precisely this test time.
There is no absolute value or comparison estimate on
the whole child. The following bounds refer to the
first terms of \eqn{projection}, and omit the common factor
$1/\sqrt d$.

At terminal bands the two cuts and the centered orders
use \eqn{cost} for $b=1$ between the band entry and end.
Apply the nearest-node estimate of Section~\ref{sec:sampling} to
each charge. The bounded combinations and direct
terminal bands use \eqn{individual} between the same stages with
the sampled entry prior. At zero rank one can use
zero current error. By the primary list of \eqn{summation},
the sum in expectation is at most $Cd$, since the
sum of the terminal ranks is at most $2d$ and each
positive terminal band counts at least one. The
absolute constant here can depend on the fixed
threshold. All $y_a$ use only the projection estimates.

Use \eqn{individual} with $b=b_l$ for each $u_a^0$ from clipping
in the class $2^l\le q<2^{l+1}$, between the parent
band entry and end. Use the same $b_l$ for $d_v$ at
nonroot nodes between the incoming and outgoing
stages. These two applications use distinct lists
in \eqn{summation} in the same class. By \eqn{classes}, and the bound
$2d/2^l$ on the number of nodes, their total expected
cost is at most
\begin{equation}\label{eq:interface}
 C d\{b_l^{-2}((1+l)^{-4000}+2^{-l})+b_l\}.
\end{equation}
The root $d_v$ was treated separately. This shows why
even errors of bounded raw norm need an accounting
rule in a tree of unbounded depth.

\subsection{Interpolation differences and delayed jumps}\label{sec:jump}

First test $R_a(P_a)$ from \eqn{difference}, using the conditional
mean at $P_a$. At a nonfinal band apply \eqn{prior} on
$H_f,H_g$ from Section~\ref{sec:fill}, with the nearest prior
there. For the remaining bounded combinations use
\eqn{individual} from $H_a$ to $H_g$ with the sampled entry prior.
For the last band use just the latter test with end $K$.
Use $b_l$ throughout and the two alternating lists of
Section~\ref{sec:listsum}. By \eqn{classes}, \eqn{summation} and the factor-three
comparison of the prescribed priors, the contribution
of a class to the expected cost is at most
\begin{equation}\label{eq:boundary}
 C (1+l)d\{b_l^{-2}((1+l)^{-256}
                                +(1+l)^{-4000})+b_l\}.
\end{equation}
Here the small rank interval applies only to the
fast centered sum. The factor $1+l$ covers
$C^{1+\log^*(2q)}$. In particular no whole-band
rank is paid with this multiplier.

It remains to reach the node test $X$, which can be
strictly finer than $P_a$. Index the bands of this node
by $i=1,\ldots,m$ and write $P_i$ for their points in
this paragraph. Start the sequence at stage zero,
the first band entry. Use the third list in Section~\ref{sec:listsum}. For $i<m$ let $\delta_i=s_e$ if $s_e>h_*$,
and zero otherwise. Put $\delta_m=0$. A zero radius
means that $P_i=X$ and we take exact disclosure,
even if there is a jump there. For each $i$ let
$\sigma_i$ be the first $j\ge i$ with $\delta_j=0$
or with the closed circular neighborhood of $P_j$
of radius $\delta_j$ containing no final mark of
band $i$. This is a stopping time. If $\delta_j>0$
this neighborhood contains at most \emph{one} mark
through band $j$, since all these marks have separation
at least $T^{-25}/(8n_j')$ where $n_j'$ is the size
of band $j$, and $n_j'\delta_j\le4M^{-100}$.
The same separation holds across the periodic seam
using the margins at zero and one.

For $j\ge i$, the finer node $P_j$ and the node test
$X$ are within $\delta_i$ of $P_i$ on the circle, by
\eqn{hats}. Hence \eqn{variation} gives the following two facts,
where $R_i$ now denotes the difference table \eqn{difference}
for band $i$.

\begin{enumerate}
\item $R_i(P_{\sigma_i})-R_i(P_i)$ is known at the stop
   and equals at most one signed column of band $i$
   plus a vector of coefficient norm at most $M^{-80}$.
   Indeed $T^{15}(n_i'+1/h_e)s_e\le M^{-80}$.
\item $R_i(X)-R_i(P_{\sigma_i})$ has coefficient norm at
   most $M^{-80}$, with exact zero at zero radius.
   The arc at the stop contains no mark in the
   positive-radius case. Its length is at most the
   original $\delta_i$.
\end{enumerate}

Charge the recorded net error separately as in
Section~\ref{sec:actions}. Both differences use the same witness
table fixed when band $i$ reported. The second differences
summed over this node, inserted in its enlarged space
with zero $K$ component, together have norm at most one
in $\|\cdot\|_*$, by \eqn{augmented}, the bound on $SY$ and \eqn{hierarchy}.
Use a single \eqn{individual} from the first entry of this node
to its end on this sum. The delayed-jump filtration retains the
stopped samples $P_{\sigma_i}$, so the sum is known at the end.
By Section~\ref{sec:listsum} these samples do not change the
conditional law there.

For the first differences start their comparisons at
stage $\max(0,i-2)$ of the sequence and end at
$\sigma_i$. The starting suffix contains the entire
band $i$ because two band starts differ by at least
$W$ bins for consecutive bands. At stage zero use
the first entry control. At the end use the suffix
for the stop. Thus the signed column has a raw
representative of bounded norm in the quotient, by
using $\widehat v_j$ for its $Z_j$ as in \eqn{projection}. The
tiny coefficient error is also a bounded input there.
Use \eqn{individual} with the sampled starting law. No prior had
to be specified for this difference in constructing
the order.

The shift by two stages is needed here. Stage $i-1$ may already
have dropped the first $1200$ bins of band $i$ from its control.
The control at stage $\max(0,i-2)$ still contains all of them.

The intervals $[\max(0,i-2),\sigma_i)$ have bounded
overlap. At a stage $j>0$ among $i\le j$ with
$\sigma_i>j$ there is at most one, since the common
neighborhood contains at most one of their marks.
There are at most two more indices starting by $j$
with $i>j$. At zero only the first two indices can
start. Greedy coloring at the starting times, freeing
a color at its stopping time, therefore gives at most
three disjoint lists. The choices are measurable there,
since only earlier stops through that time are used.
This works for the concatenation across the nodes of
a class, whose intervals are disjoint. By \eqn{summation} and
\eqn{classes} these first differences and the sums of the
second differences cost at most a constant times
\eqn{interface}. This argument avoids summing a uniform absolute
approximation error times the number of nodes at the
output.

\subsection{Absorbing all projection terms}\label{sec:absorb}

At node $v$ write $B_v=\sum_{\alpha\ {\rm at}\ v}\E\beta_\alpha$
and, below the root, set
\[
 J_v=\E N_{H_v}(m(\nu_{\rm in}))+\E N_K(m(\nu_{\rm out})).
\]
At the root omit both endpoint terms and put $J_v=0$, as in
Section~\ref{sec:projection}. The second lines of \eqn{projection},
the estimates of $y_a$ and \eqn{return} have total expectation at most
\begin{equation}\label{eq:charges}
 T^{40}(B_v+J_v).
\end{equation}
For clarity, each ordinary projection charge of \eqn{projection}
uses a starting or ending action on the indicated
suffix, or a larger one at the same stage. For
prescribed starting points use the factor three
comparison. For a stop the projection is one of the
actual control terms, or zero at the end. The $N_K$
charge at any of these stages is bounded in expectation
by the final one by conditional Jensen, since that
stage and the end belong to an ordered list of Section~\ref{sec:listsum}. For a prescribed point use the same factor
three first. One can even sum over all possible stops
for an upper bound. There are at most $3k+2$ bands,
a bounded number of charges per band and at most that
many possible stops per charge. Thus the power $40$
in \eqn{charges} more than covers $T^{22}$ in \eqn{projection}, the
raw sizes of \eqn{child}, \eqn{suffix}, and these counts.
No price multiplier from \eqn{prior} occurs on a projection
term.

We claim that the projection cost of the subtree rooted at
$v$ is at most
\begin{equation}\label{eq:tree}
 \sum_{v'\ {\rm in\ subtree}} T(q_{v'})^{90} B_{v'}
                      +T(q_v)^{60}J_v .
\end{equation}
For a node without children this follows from \eqn{charges}.
For a child $w$ of $v$, the two terms of $J_w$ use $N_{H_a}$
at the parent's band entry and $N_{H_e}$ at its end, with
the same laws at the shared stages. Both suffixes have the
corresponding controls, with zero suffix if there is no next
band. By \eqn{suffix} and conditional Jensen at the parent,
$J_w\le CT^2(B_v+\E N_K(m(\nu_{\rm out})))\le CT^2(B_v+J_v)$,
where $T=T(q_v)$ and $q=q_v$. In the induction the charges to
actions in proper subtrees keep their coefficients. Only the
child endpoint terms return. There are at most $Cq$ children
and $T(q_w)^{60}\le q$ by \eqn{hierarchy}, so
\[
 \begin{aligned}
 T^{40}(B_v+J_v)+\sum_{w\ {\rm child}} T(q_w)^{60}J_w
 &\le [T^{40}+Cq^2T^2](B_v+J_v)\\
 &\le T^{90}B_v+T^{60}J_v .
 \end{aligned}
\]
This proves \eqn{tree} without multiplying the first line of
\eqn{projection} at successive ancestors. At the root $J_v=0$,
and the negative control terms $-T(q_{v'})^{100}B_{v'}$ of
Section~\ref{sec:sampling} pay the entire sum in \eqn{tree}.

\section{Completion of the proof}\label{sec:finish}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Sum \eqn{interface}--\eqn{boundary} over the classes of
internal nodes. The sum is at most $C d$, since
$b_l=(1+l)^{-4}$ makes the larger summands bounded by
$Cd(1+l)^{-3}$. The terminal sum was at most $Cd$
independently. Restore the common factor $1/\sqrt d$.
The other terms are absorbed by \eqn{tree}, so that the dual
value for the game of Section~\ref{sec:joint} is at most $C\sqrt d+1$
including the nets, at every law satisfying \eqn{consistent}.
This uses the finite game principle once for the entire tree.
The strategy variables form a finite product of compact
convex balls. On the full simplex the minimized expected
payoff without the admissibility restrictions is a
continuous concave function, by affineness and compactness.
There is a permissible reply history for every prescription
by Sections~\ref{sec:large}--\ref{sec:small}. Thus Section~\ref{sec:separation} gives a prescription
and a strategy bounding all its permissible tests by
$C\sqrt d+2$.

Play the actual assignments. Both signs of each coordinate
are among the tests at zero and at every candidate mark.
By \eqn{subtract} this gives \eqn{tracking} at all marks and at zero
with an enlarged absolute constant. At one the error is zero.
Between consecutive marks the error is affine, with left limit
at the next mark differing from its tested value by a single
cube vector. The norm at an intermediate point is bounded by
the larger endpoint norm after this correction. This costs at
most one more unit.

The empty list is immediate. Below the absolute starting dimension
use Lemma~\ref{lem:support} with uniform profiles and the $d$
coordinate rows following the count. Since $d$ ranges over a fixed
finite set, $C(d+1)^{12}$ is bounded by an absolute multiple of
$\sqrt d$ there. This completes the proof for every finite length.
\end{proof}

\section{One order for all interval lengths}\label{sec:intervals}

A bound on prefixes gives the same bound, up to a factor of two,
on every interval. For short intervals this misses the dependence
on their length. We can recover it by changing the order only
inside blocks of at most $2d$ consecutive terms.

For $0<s\le d$ put
\[
  F_d(s)=\min\{s,\sqrt{s\log(ed/s)}\},\qquad F_d(0)=0 .
\]
A cyclic interval may cross the end of the list. Each position
occurs at most once.

\begin{theorem}\label{thm:intervals}
Let $d,n\ge1$ be integers and let $v_1,\ldots,v_n\in[-1,1]^d$ have mean
$\bar v$. There is a permutation $\pi$ such that every cyclic
interval $I$ of $k$ positions satisfies
\begin{equation}\label{eq:intervals}
 \left\|\sum_{i\in I}(v_{\pi(i)}-\bar v)\right\|_\infty
       \le C F_d(\min\{k,n-k,d\}).
\end{equation}
Conversely, for any set $L\subseteq\{1,\ldots,n-1\}$ with
$|L|\le e^{\gamma d}$ there is a zero-sum family of $n$ vectors
in the cube for which \emph{every} subset of $k$ indices, $k\in L$,
has sum of maximum norm at least $c F_d(\min\{k,n-k,d\})$.
The constants $c,C,\gamma>0$ are absolute.

In particular one family can attain the lower bound for all
$0<k<n$ if $n\le e^{\gamma d}$. For any fixed $\eta>0$, if a single
zero-sum family attains the lower bound with constant $\eta$
at all these sizes, then $n\le e^{C_\eta d}$.
\end{theorem}

If $S_d(n)$ denotes the Steinitz constant restricted
to families of length $n$, then
\[
 S_d(n)\asymp F_d(\min\{\lfloor n/2\rfloor,d\})\qquad(n\ge2),
 \qquad S_d(1)=0 .
\]
Indeed $F_d$ is increasing and the lower example can be taken at
$k=\lfloor n/2\rfloor$. The same order holds for the worst
proportional-prefix error with arbitrary total. The lower example
can depend on the set $L$ of prescribed sizes.

\subsection{Refining a long order}

Write $H(s)=\sqrt{s\log(2ed/s)}$ for $0<s\le2d$. We use the
bounded-entry form of Spencer's theorem~\cite{Sp}. For $1\le r\le d$
vectors in the cube, some signed sum has maximum norm at most
$C H(r)$. We give the partial coloring argument for completeness
(cf.~\cite[Theorem~3.5]{BN}).

Choose independent uniform signs, and round each coordinate of
their sum to the nearest multiple of $\lambda\sqrt r$, with
$\lambda=A\sqrt{\log(2ed/r)}$ for a large absolute $A$.
For each integer index $Z$ of a rounded coordinate,
\[
 \Pr(|Z|\ge j)\le2\exp(-j^2\lambda^2/8)\qquad(j\ge1)
\]
by the exponential moment bound $\cosh x\le e^{x^2/2}$.
Give $z\in\mathbb Z$ probability $p(z)$ proportional to
$\exp(-\lambda^2|z|/16)$. Summing the tail and the normalizing
geometric series gives
$\E[-\log p(Z)]\le C e^{-\lambda^2/16}$.
Let $P$ be the law of the full index vector and $Q=p^{\otimes d}$.
Taking $A$ sufficiently large gives $\E_P[-\log Q]\le r/16$.
Thus
\[
 \max_z P(z)\ge \sum_z Q(z)P(z)=\E_P Q
              \ge \exp(\E_P\log Q)\ge e^{-r/16}.
\]
A Hamming ball of radius $r/4$ has mass at most $e^{-r/8}$,
since membership requires the inner product with its center to
be at least $r/2$. Two signings in a largest fiber therefore differ
in more than $r/4$ positions. Half their difference fixes those
signs at cost at most $\lambda\sqrt r/2$. Repeat on the unset
positions. The costs sum to $O(H(r))$, since for $0<u\le v\le 2d$
\begin{equation}\label{eq:scaleratio}
 \frac{H(u)}{H(v)}
   \le \sqrt{(u/v)(1+\log(v/u))}\le C(u/v)^{1/4}.
\end{equation}

Start with the order of Corollary~\ref{cor:sharp}. If $n\ge d$,
partition it into consecutive blocks of sizes in $[d,2d)$,
absorbing the remainder into the last full block. For $n<d$ take
a single block. For a set $B$ of indices write
$D(B)=\sum_{j\in B}(v_j-\bar v)$. Each initial block of size $m$
has $\norminf{D(B)}\le C H(m)$, by differencing prefixes or
using $D(B)=0$ for the whole list.

Recursively split a block $B$ of size $m\ge2$ into two consecutive
children of sizes $\lfloor m/2\rfloor,\lceil m/2\rceil$, choosing
their members anew. Pair off its vectors and sign the half-differences
of the pairs by the preceding bound. The signs select one member
of every pair for the child of size $\lfloor m/2\rfloor$. If $m$ is odd, leave the
unpaired vector for the other child. Thus for either child $B'$
of size $u$,
\[
 \left\|D(B')-\frac{u}{m}D(B)\right\|_\infty\le C H(m).
\]
Indeed in the odd case the extra term, up to sign, is half the
difference of the block mean and the unpaired vector. Since
$m/3\le u\le 2m/3$, we have $H(m)\le\sqrt3 H(u)$ and
$(u/m)H(m)\le\sqrt{2/3}\,H(u)$. Induction gives
$\norminf{D(B)}\le C' H(|B|)$ on the entire forest.

Read the leaves in order. The empty and full intervals have zero
error. By complementation take $1\le k\le n/2$.
The complete initial blocks in an interval contribute $O(\sqrt d)$
in total by the original order, also across the seam since the total
of the centered vectors is zero. Such blocks occur only for $k\ge d$.
There remain at most two linear pieces inside initial blocks.
Decompose each into maximal complete subtrees. At each depth there
are at most two, since their parents must straddle an endpoint.
At each depth, rounding halves up and down gives sizes differing
by at most one. Thus at the first contributing depth all sizes
in that block are at most $\min(2d,k+1)$. At each further
depth the maximum size decreases by a factor at most $2/3$.
By \eqn{scaleratio} the bounds on a piece sum to
$O(H(\min\{k,d\}))$, since $H$ is increasing and
$H(2s)\le\sqrt2 H(s)$ for $s\le d$.
Together with the elementary bound $2k$ this proves \eqn{intervals}.

\subsection{One obstruction for many cardinalities}

We repeat the columns of a sign matrix and compare the number
of copies selected with the proportional count for each type.
For small $k$, random rows detect the mass of the selected types. For larger
$k$, we choose multiplicities so that many proportional counts
stay away from integers. Orthogonal rows then suffice.

We may assume $L\ne\varnothing$ and replace each $k\in L$
by $\min(k,n-k)$, by complementation. Fix a sufficiently small absolute
$\delta>0$ and put $\gamma=\delta/256$. If $\delta d<2$, at most one
size is prescribed. For that size $k\le n/2$, take
$a=\lfloor n/(2k)\rfloor$ copies of $e_1$ and pad with zeros.
Subtract the mean from each vector. Since $ka/n\in[1/4,1/2]$,
every $k$-subset has sum of maximum norm at least $1/4$.
This suffices in bounded dimension.

Now let $m$ be the largest power of two at most $\delta d$,
so $m\ge2$. Take a $d$-by-$m$ sign matrix $A$ with a Sylvester
matrix in the first $m$ rows. Use $a_j$ copies of column $j$,
where the nonnegative integer counts sum to $n$. Subtract the mean
of the list from each vector and divide by two. We obtain a zero-sum
family in the cube. Put $t=k/n$. Every $k$-subset has sum
\begin{equation}\label{eq:integerobstruction}
 \tfrac12 A(x-ta),\qquad
 x\in\mathbb Z_{\ge0}^m,\qquad \sum_j x_j=k ,
\end{equation}
where $x$ counts the selected copies. In particular its maximum
norm is at least $|x-ta|_2/2$ by orthogonality.

\paragraph{Choosing the counts.}
If $n\le m$, use $n$ distinct column indices once each.
If $n>m$, split $n$ as evenly as possible into $r=m/2$ integers
$b_i$. For each $i$ independently, split $b_i$ into two counts
$U_i,b_i-U_i$ with $U_i$ uniform on $\{0,\ldots,b_i\}$.
For any prescribed $k>m/6$ and $b=b_i$, we have $bt\ge1/6$
since $b\ge n/m$. Put $p=\lceil1/(24t)\rceil$. Then
$p\le\lceil b/4\rceil\le b/2$ and $1/24\le pt\le13/24$.
Of $ut$ and $(u+p)t$, at least one has distance at least $1/48$
from the integers. Counting these pairs for $0\le u\le b-p$,
with each index used at most twice, gives
\[
 \Pr\{\operatorname{dist}(U_i t,\mathbb Z)\ge1/48\}\ge1/4 .
\]
If $N$ counts successes, independence gives
$\Pr(N<r/8)\le e^{r/8}\E e^{-N}\le
 \exp(r/8-(1-e^{-1})r/4)\le e^{-r/32}$.
As $r>\delta d/4$, a union bound over the prescribed sizes
gives one choice with $N\ge r/8$ for all of them above $m/6$.
For these sizes $|x-ta|_2\ge\sqrt{r/8}/48\ge c\sqrt d$.

\paragraph{Choosing the remaining rows.}
We still need all $k\le n/2$ if $n\le m$, and $k\le m/6$
otherwise. In both cases $k\le m/2$ and $ta_j\le1/2$ for all $j$,
since in the second case $b_i\le3n/m$. Fix $x$ in
\eqn{integerobstruction}, and write $y=x-ta$.
On $J=\{j:x_j>0\}$ we have $y_j\ge x_j/2$, so that
$\sum_{j\in J} y_j\ge k/2$ even if a single type is selected
many times.

Choose the remaining rows independently with independent uniform
signs. Put $h=\min\{k,\lfloor\tfrac12\log_{24}(d/k)\rfloor\}\ge1$.
Partition $J$ into at most $h$ parts of size at most $\lceil k/h\rceil$.
For each part $B$, the signed sum $X$ on that part in one row
has variance $V=|y_B|_2^2$ and fourth moment at most $3V^2$
by expansion. Cauchy--Schwarz on $\{X^2\ge V/2\}$ gives probability
at least $1/12$ for this event. By symmetry,
$X\ge\sqrt{V/2}$ with probability at least $1/24$.
Independently the sum off $J$ is nonnegative with probability
at least $1/2$. Thus with probability at least
$24^{-h}/2\ge\sqrt{k/d}/2$ this row gives at least
\[
 2^{-1/2}\sum_B |y_B|_2
 \ge \frac{k}{2\sqrt{2\lceil k/h\rceil}}
 \ge \tfrac14\sqrt{kh}\asymp F_d(k).
\]
The probability that all $d-m$ rows fail is at most
$e^{-\sqrt{kd}/4}$. There are $\binom{m+k-1}{k}\le(2ed/k)^k$
possible count vectors. Choose $\delta$ small enough that
$\sqrt z/4\ge\log(2ez)+2$ for $z\ge2/\delta$.
The total failure probability over the remaining sizes is then
at most $\sum_{k\ge1}e^{-2k}<1$. This proves the lower bound.

\paragraph{The limit on simultaneous sharpness.}
Suppose a single zero-sum family satisfies the lower bound with
constant $\eta>0$ at every proper nonzero size. Order it by
Corollary~\ref{cor:sharp}. Consider the prefixes of lengths $jd$
for $0\le j<\lfloor n/d\rfloor$. The difference of any two is,
up to sign, a sum of between $d$ and $n-d$ terms. Their endpoints
are therefore $\eta\sqrt d$ apart in maximum norm and lie in
$[-C\sqrt d,C\sqrt d]^d$. Packing disjoint open cubes of radius
$\eta\sqrt d/2$ gives
\[
  \lfloor n/d\rfloor\le (1+2C/\eta)^d.
\]
This proves the asserted exponential upper bound.\hfill$\square$

\clearpage
\section{Subsets with sum in the cube}\label{sec:box}

There is a related question in which the target is the unit cube
itself. Write $\tau(d)$ for the least $l$ such that every list of
$n\ge2$ cube vectors with total in the cube has a subset of between
$2$ and $l$ terms with sum in the cube. This parameter arose in
the work of Dash, Fukasawa and G\"unl\"uk~\cite{DFG} on the master
equality polyhedron. Buchin, Matou\v{s}ek, Moser and
P\'alv\"olgyi~\cite{BMMP} proved an upper bound $4(2d)^d$ and
obtained the lower scale $(c\sqrt d)^d$ in dyadic dimensions.
Han~\cite[Corollary~8.1]{Han} obtains the lower scale in all
large dimensions even for sign vectors, prescribing odd lengths
via trades in simple games. We give a direct comparison that
works for every minimal zero-sum sign list. The first construction
of~\cite{BMMP} doubles the dimension to exclude subsums on the
boundary. Deleting one term lets us perturb toward that term in
the original dimension.

\begin{theorem}\label{thm:box}
For absolute $c,C>0$ and all $d\ge1$,
\[
 (c\sqrt d)^d\le\tau(d)\le(C\sqrt d)^d.
\]
More precisely, $\tau(d)\ge D(\{-1,1\}^d)-1$, where $D$ is the
maximum length of a zero-sum list with no nonempty proper
zero-sum sublist.
\end{theorem}

\begin{proof}
Use the packing argument of~\cite{BMMP} with
Corollary~\ref{cor:sharp}. All prefixes in a suitable order lie in
a cube of radius $2C\sqrt d+1$. Cover it by
$M=\lceil4C\sqrt d+2\rceil^d$ cubes of side one.
If $n\ge2M$, two of the first $M+1$ even prefixes, starting with
the empty one, lie in the same cube. Take their difference.
Otherwise take the whole family. This bounds $\tau(d)$ by $2M$.

Let $u_1,\ldots,u_t$ be a minimal zero-sum list of sign vectors.
Its length is even. It is bounded in terms of $d$, since the first
$t$ prefixes in a Steinitz order, starting at zero, are distinct
lattice points in a bounded cube. For $t=2$ the claim is immediate.
For $t\ge4$, reflect coordinates so that $u_t=-\one$. Set
\[
 v_i=(1-1/(2t))u_i+u_t/(2t)\quad(1\le i<t),
 \qquad \sum_{i<t} v_i=\tfrac12\one .
\]
For a selection of $k$ terms, $2\le k\le t-1$, write $b$ for the
sum of the corresponding $u_i$. Membership of the new sum in
the cube means
\begin{equation}\label{eq:parity}
 -t\le(t-\tfrac12)b_j-\tfrac k2\le t
                  \quad(1\le j\le d).
\end{equation}
The left inequality excludes $b_j\le-1$ and the right excludes
$b_j\ge2$. All coordinates of $b$ have the same parity, so
$b=0$ or $b=\one$. The former contradicts minimality. In the
latter case adding $u_t$ gives zero, so all $t-1$ terms were
selected. This proves the comparison with $D$.

For the numerical lower bound we use Alon and V\~u~\cite[Proposition~3.4.3]{AV}.
In every sufficiently large dimension there is a $d$-by-$(d+1)$
sign matrix of rank $d$ whose kernel vector has two nonzero
coordinates with absolute ratio at least $(c\sqrt d)^d$.
Flip column signs so that the primitive integral kernel vector
is nonnegative. Using its entries as multiplicities gives a list
of length $t\ge(c\sqrt d)^d$. Since every integral relation is
an integer multiple of the primitive one, this list is minimal.
Adjusting $c$ handles the subtraction of one and bounded dimensions.
\end{proof}

Restrict the inputs to signs to define $\tau_{\pm1}(d)$. Han observes that
$\tau_{\pm1}(d)+1\le D(\{-1,1\}^d)$ when $\tau_{\pm1}(d)>2$,
by appending the negative total to a longest minimal list.
Thus $D-1$ lies between the two box parameters. Applying the
lower bound of~\cite[Theorem~1.1]{KOW} to $D$ would recover
$\tau(d)\ge d^{d/2}2^{-d-o(d)}$, which~\cite{Han} obtains even
for $\tau_{\pm1}$. Theorem~\ref{thm:box} uses neither preprint.

The upper scale also follows from the Euclidean estimate
of~\cite[Theorem~1.2]{Euclid} by volume comparison, as in
\cite[Remark~3.5]{KOW} for lattice points. Center the steps and
divide by $2\sqrt d$ to put them in the Euclidean unit ball.
Restoring scale and the mean puts the prefixes in a ball of
radius $O(d)$. The unit grid cubes meeting this ball lie in its
$\sqrt d$-neighborhood, of volume at most $(C\sqrt d)^d$.

\subsection{How many terms must subadditivity test?}\label{sec:arity}

For an integer $N\ge1$, put $I=[-N,N]^d\cap\mathbb Z^d$.
For $0\ne r\in I$, consider
a function $f:I\to\mathbb R$ with $f(r)=1$. A test of length $k$
is the inequality
\[
 f(x_1+\cdots+x_k)\le \sum_{i=1}^k f(x_i),
 \qquad x_i\in I,\quad x_1+\cdots+x_k\in I ,
\]
with repetitions allowed. One asks how long the tests must be
to imply $\sum_i f(x_i)\ge1$ on every list with sum $r$.
This is the validity question in~\cite{DFG}. The tests through
length $\tau(d)$ suffice. Indeed, scale by $1/N$ to find a
sublist of between $2$ and $\tau(d)$ terms with sum in $I$
after scaling back. Replacing it by its sum cannot increase
the total cost and shortens the list. Iterate down to $r$.

\begin{corollary}\label{cor:arity}
For every sufficiently large $d$, some $N,r,f$ pass all tests
of lengths up to $(c\sqrt d)^d$ but fail on a longer list
with sum $r$. This holds even with $f(-Ne_j)=0$ for all $j$ and
$f(x)+f(r-x)=1$ whenever $x,r-x\in I$.
\end{corollary}

\begin{proof}
Use the primitive relation in the proof of Theorem~\ref{thm:box}.
Every nonzero nonnegative integral relation on its sign columns
has length at least $t$, even with unrestricted repetitions.
This is where we need more than minimality under taking sublists.
Set $N=t$, $r=(t/2)\one$ and
$S=\{t v_i:i<t\}\subset I$. Its entries in each coordinate
are $-t$ or $t-1$. No sum of $2$ through $t-2$ elements of $S$,
\emph{even with repetitions}, lies in $I$. Indeed \eqn{parity}
would give a nonzero nonnegative integral relation of length
at most $t-1$, adjoining $u_t$ if necessary.
Nor can $r$ minus a sum of $q$ such elements lie in $I$ for
$1\le q\le t-3$. Subtract the chosen multiplicities from the
original ones. The resulting integer coefficients have sum
$k=t-1-q$ and \eqn{parity} still applies, including its parity
conclusion. Thus the $q$ original sign vectors subtracted
have sum $\one$ or zero, again impossible.

We adapt the construction in~\cite{DFG}. The exclusion with
repetitions lets us give $0$ and all of $S$ cost zero. Give
$r$ cost one and all other elements cost $1/2$. Call this
function $g$. It satisfies the complementary identities since
$r-S$ misses $I$. In a test of length at most $t-2$, discard zero
terms. Two terms of cost $1/2$, or one of cost one, pay for any
sum. Terms from $S$ alone cannot violate the test by the first
exclusion. With one term of cost $1/2$, a violation would require
sum $r$, contrary to the second exclusion. Meanwhile the original
$t-1$ terms sum to $r$ at cost zero.

Finally put $a_j=g(-Ne_j)$ and
$f(x)=(g(x)+a\cdot x/N)/(1+a\cdot r/N)$.
The denominator is positive. The linear terms cancel in every
test, the complement identities persist, and $f(-Ne_j)=0$.
The same list still violates the required inequality, since
its total cost is $1-1/(1+a\cdot r/N)$. Decreasing the absolute
constant $c$ gives $(c\sqrt d)^d\le t-2$.
\end{proof}

\clearpage
\section*{Formalization and finite checks}
\paragraph{Formalization.}
The companion archive \texttt{SharpSteinitz-lean4-e2e-v201.tar.gz}
contains Lean~4 proofs of all twelve numbered results, including
Theorems~\ref{thm:intervals} and~\ref{thm:box} and Corollary~\ref{cor:arity}.
For both lower bounds in Section~\ref{sec:box}, the \texttt{Walsh} modules
and \texttt{SignKernel} prove the sign-matrix estimate we use from
Alon and V\~u~\cite[Proposition~3.4.3]{AV}. The construction gives a
kernel coordinate ratio of at least $(\sqrt d/64)^d$ for every $d\ge2$.
The finite checks in \texttt{verify.py} are independent of the Lean proofs.

\paragraph{Finite checks.}
The script \texttt{verify.py} runs 140 diagnostic suites. Selected
tests appear below. Many use exact arithmetic. Some prices and
curvature estimates use floating-point tolerances.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.03}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Suite & Finite check & Location\\
\midrule
\texttt{check\_obstructions} & Half-sets of Hadamard columns & Corollary~\ref{cor:sharp}\\
\texttt{check\_feasibility} & Sperner parity on triangles & Lemma~\ref{lem:game}\\
\texttt{check\_common\_time\_meshes} & Hat composition and prior weights & \eqn{hats}, \eqn{samples}\\
\texttt{check\_conditioned\_nodal\_payoff} & Scalar nodal minimization & \eqn{node}, \eqn{penalty}\\
\addlinespace
\texttt{check\_local\_diagonal\_prices} & Price variation and competitor & \eqn{tangent}--\eqn{lawchange}, \eqn{liftcost}\\
\texttt{check\_walk} & All 27 coupling triples & \S\ref{sec:coupling}\\
\texttt{check\_projected\_hessian} & Difference of restricted inverses & \eqn{derivative}\\
\texttt{check\_profile\_transfer} & Ratios of profile increments & \eqn{transfer}--\eqn{transfererror}\\
\texttt{check\_priority\_bisection} & Midpoint separation and discards & \S\ref{sec:discard}\\
\texttt{check\_capped\_design\_trimming} & Reoptimization in two directions & \eqn{design}\\
\texttt{check\_independent\_coefficient\_design} & $X=YZ+E$, $ZR=I$, $ER=0$ & \eqn{factor}\\
\addlinespace
\texttt{check\_augmented\_output\_allowance} & Correction on the later blocks & \eqn{projectprior}\\
\texttt{check\_two\_class\_extractions} & Simulated sizes after trimming & \S\ref{sec:scales}\\
\texttt{check\_window\_ranks\_and\_meshes} & Offsets and reduced windows & \S\ref{sec:windows}\\
\texttt{check\_empirical\_repair} & Inversion at a cut & \eqn{empirical}--\eqn{half}\\
\texttt{check\_clipped\_assignment\_profiles} & Sign of the omitted term & \eqn{clipping}\\
\texttt{check\_grid\_replacement} & Interpolation inside a cell & \eqn{difference}--\eqn{cell}\\
\addlinespace
\texttt{check\_flat\_control\_identity} & One subtraction on a scalar chain & \eqn{nodeidentity}--\eqn{subtract}\\
\texttt{check\_stopped\_drop\_identity} & Cancellation at stopping times & \eqn{summation}\\
\texttt{check\_side\_disclosure\_lists} & Jump intervals, one mark per band & \S\ref{sec:jump}\\
\texttt{check\_subtree\_projection\_return} & Dual radii and exponent margins & \eqn{suffix}, \eqn{tree}\\
\texttt{check\_schedule\_cost\_decay} & Class costs at seven indices & \eqn{classes}, \eqn{interface}--\eqn{boundary}\\
\texttt{check\_cyclic\_intervals} & Splits and subset multiplicities & \eqn{intervals}, \eqn{integerobstruction}\\
\texttt{check\_box\_subsets} & Parity and repeated summands & \eqn{parity}, Corollary~\ref{cor:arity}\\
\bottomrule
\end{tabular*}
\end{center}

Some suites test related constructions. These examples do not run
the full game or certify the limiting argument, the induction over
arbitrary depth or the asymptotic bounds.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}